\newif\ifsubmit 

\newif\ifeprint
\newif\ifconference
\newif\ifproceedings

\submittrue
\eprinttrue
\conferencefalse
\proceedingsfalse

\ifproceedings
\documentclass[runningheads]{llncs}
\fi
 
\ifconference
\documentclass{llncs}
\fi

\ifeprint
\documentclass[11pt]{article} 
\fi

\usepackage[utf8]{inputenc}

\ifproceedings
\usepackage[T1]{fontenc}
\fi

\ifeprint
\usepackage[pdftex,left=1in,top=1in,bottom=1in,right=1in]{geometry}
\usepackage{amsthm}
\fi

\usepackage{amsmath,amssymb,dsfont,mathrsfs}

\usepackage{braket}
\usepackage{physics}
\usepackage{mathtools}

\usepackage{xcolor}
\usepackage[framemethod=tikz]{mdframed}
\usepackage{graphicx}
\usepackage{caption}
\usepackage{bm}

\usepackage{verbatim} 
\usepackage{enumitem}

\usepackage[colorlinks=true,citecolor=blue,linkcolor=blue]{hyperref}
\usepackage[nameinlink, noabbrev, capitalize]{cleveref}

\hypersetup{
    colorlinks,
    linkcolor={red!50!black},
    citecolor={blue!50!black},
    urlcolor={blue!80!black}
}

\ifeprint
\usepackage{tocloft}

\fi

\definecolor{darkgreen}{rgb}{0,0.5,0}
\definecolor{darkblue}{rgb}{0,0,0.6}

\allowdisplaybreaks

\usepackage{tabularx}
\DeclareMathAlphabet{\mathpzc}{OT1}{pzc}{m}{it}

\newcommand{\varr}[1]{\mathrm{{#1}}} 
\newcommand{\algo}[1]{\mathsf{#1}} 

\newcommand{\F}{\mathds{F}}

\newcommand{\E}{\mathds{E}}

\newcommand{\sk}{\varr{sk}}

\newcommand{\setup}{\algo{Setup}}
\newcommand{\ver}{\algo{Ver}}

\ifeprint
\newtheorem{theorem}{Theorem}
 
 \newtheorem{claim}{Claim}
 \newtheorem{lemma}{Lemma}
 
 \newtheorem{corollary}{Corollary}
 
 \newtheorem{definition}{Definition}

\fi

\usepackage{booktabs,microtype,needspace}
\ifeprint
\hypersetup{pdftitle={Reusable Non-Interactive Classical Verification of QMA with a Single Witness Copy from LWE},pdfauthor={Alper Cakan}}
\fi

\newcommand{\hd}[1]{\paragraph{#1.}}
\newcommand{\T}{\top}
\renewcommand{\F}{\mathds{F}_2}
\renewcommand{\tr}{\operatorname{Tr}}
\newcommand{\HH}{\mathcal H}
\newcommand{\Cal}{\mathsf{Cal}}
\newcommand{\cache}{\algo{Cache}}
\renewcommand{\op}{\mathrm{op}}
\renewcommand{\norm}[1]{\left\lVert #1\right\rVert}
\renewcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\diff}{\mathop{\Delta}\nolimits}
\newcommand{\id}{\mathbf 1}

\newcommand{\CCZ}{\mathsf{CCZ}}
\newcommand{\CZ}{\mathsf{CZ}}
\newcommand{\pp}{\varr{pp}}
\newcommand{\flag}{\mathcal F}

\newcommand{\nextsec}[1]{\section{#1}}

\newcommand{\ospdec}{\mathsf{Dec}_{\mathrm{OSP}}}
\newcommand{\prep}{\mathsf{Prep}}
\newcommand{\bits}{\mathsf{bin}}
\newcommand{\distc}[1]{\left\|#1\right\|_{\mathbb{R}/\mathbb{Z}}}
\newcommand{\lgc}[1]{\left\lceil\log_2(#1)\right\rceil}

\newtheorem{assumption}{Assumption}
\renewcommand{\nextsec}[1]{\Needspace{9\baselineskip}\section{#1}}
\title{Reusable Non-Interactive Classical Verification\\ of $\mathsf{QMA}$ with a Single Witness Copy from LWE}
\date{}
\ifproceedings
\author{Alper Cakan\inst{1}\orcidID{0000-0003-3567-1704}}
\authorrunning{A. Cakan}
\institute{Carnegie Mellon University, Pittsburgh PA, USA \email{alpercakan98@gmail.com}}
\fi
\ifeprint
\author{Alper Cakan\thanks{Carnegie Mellon University. \texttt{alpercakan98@gmail.com}.}}
\fi

\begin{document}
\maketitle

\ifeprint
\vspace{-0.5em}
\begingroup
\setlength{\fboxsep}{6pt}%
\setlength{\fboxrule}{0.45pt}%
\noindent\makebox[\linewidth][c]{%
  \fcolorbox{black!42}{black!3}{%
    \parbox{\dimexpr\linewidth-4em-2\fboxsep-2\fboxrule\relax}{%
      \centering\small\textbf{Work-in-progress draft}\par
      The results were obtained through interaction with ChatGPT 6.2 and 6.3 Astra.\par
      ChatGPT and Claude were also used for drafting the text.}}}%
\par\endgroup

\begin{abstract}
We construct a reusable non-interactive protocol for classical verification of $\mathsf{QMA}$ in which the honest prover needs only one copy of the witness. We assume the subexponential quantum hardness of Learning with Errors (LWE) with polynomial modulus. Datta, Shmueli and Solomon (2026) obtained reusable verification under the same assumption using polynomially many witness copies. The single-copy protocol of \c{C}akan (2026) relies on indistinguishability obfuscation.

Our prover sends a single classical message after setup. The protocol has exponentially small completeness error, and its computational soundness error remains negligible even under polynomially many coherent verification queries with the same key.

We also quantify how the prover's success depends on the witness it receives. If the original $\mathsf{QMA}$ verifier has soundness error $s$ and accepts this witness with probability $p\ge s$, our prover uses $k$ independent copies to convince the classical verifier with probability at least $1-((1-p)/(1-s))^k$, up to an arbitrarily small inverse-polynomial loss.
\begin{itemize}[leftmargin=1.55em]
\item If $1-p$ is negligible, our prover succeeds with overwhelming probability using one copy.
\item At $p=2/3$ and $s=1/3$, the one-copy guarantee approaches $1/2$. To reduce the rejection probability to at most $2^{-r}$, our prover needs only $r+1$ copies.
\end{itemize}
\noindent We prove matching lower bounds for polynomial-query black-box amplification with negligible soundness error. In particular, the copy count $r+1$ is exact in this model.
\end{abstract}
\vfill
\begingroup
\par
\endgroup

\clearpage
\begingroup
\normalsize
\setlength{\cftbeforesecskip}{4pt}
\setlength{\cftbeforepartskip}{9pt}
\tableofcontents
\endgroup
\clearpage
\section{Introduction}\label{sec:introduction}

A quantum witness for a $\mathsf{QMA}$ statement need not come with a description of how to prepare it. A prover who has obtained one copy may therefore be unable to produce a second one. For the usual quantum verifier, this poses no problem. The verifier receives the witness and runs its verification circuit once. The in-place amplification theorem of Marriott and Watrous~\cite{MW05} even allows the verifier to reduce both completeness and soundness errors without increasing the witness length. As with the definition of $\mathsf{QMA}$ itself, this theorem guarantees the existence of an accepted witness on each YES instance.

We study the case in which verification is entirely classical. Here the prover must use the witness to produce a classical proof. The distinction is consequential. For example, one approach to classical verification encodes the computation in a history state and asks the prover to measure it in a basis chosen by the verifier. A single measurement may detect an incorrect computation with only inverse-polynomial probability. Repeating the check on fresh history states would require the prover to prepare each of them from a fresh copy of the witness. Amplifying the original quantum circuit leaves this problem unresolved.

We require that the prover send just one classical message after setup and that the verifier be able to reuse its key. The verifier publishes a proving key, retains a private verification key, and can subsequently check proofs of any statements within the public size bounds. The prover learns the outcomes of verification and may choose each new statement and proof as a function of the preceding outcomes. We allow a cheating prover to query the verification procedure even in superposition. Thus the same secret information that hides the verifier's choices in one execution must remain useful throughout the life of the key.

Datta, Shmueli and Solomon~\cite{DSS26} achieve this form of reusability under the subexponential quantum hardness of learning with errors (LWE). Their honest prover uses polynomially many independent copies of the witness. The single-copy protocol of \c{C}akan~\cite[Section~17]{CakQ} uses indistinguishability obfuscation to keep the verifier's corrections secret as the prover performs successive checks on a single history state.

We show that the subexponential quantum hardness of LWE with polynomial modulus suffices for reusable verification with one witness copy. For every YES instance, there is a witness for which the honest prover can produce an accepted classical proof with all but exponentially small probability using a single copy. The same verification key remains secure against polynomially many coherent queries.

\subsection{Completeness for a given witness}\label{sec:witness-example}

The usual completeness condition allows us to choose a witness for each YES instance. In applications the prover may have only one copy of a particular witness and no way to prepare another. We describe the resulting guarantee using two parameters of the original quantum verifier $V$.
\begin{itemize}
\item Let $p$ be the probability that $V$ accepts the supplied witness on the given YES instance.
\item Let $s$ be a soundness bound for $V$. On every NO instance, $V$ accepts every state with probability at most $s$.
\end{itemize}
The value of $p$ depends on the state supplied to the prover. The bound $s$ is part of the public specification of the verification problem. Our prover uses $s$ and need not know $p$. Its guarantee holds for every supplied witness, pure or mixed.

The distinction between these two parameters is important even for a single copy. Suppose that $s=1/3$. If $1-p$ is negligible, our honest prover can convince the classical verifier with overwhelming probability using one copy of the witness. If we know only that $p\ge 2/3$, the acceptance probability we can guarantee for every such witness approaches $1/2$. In both cases an efficient prover can convince the classical verifier to accept a false statement only with negligible probability.

\paragraph{Two witnesses with the same original acceptance probability.}
Consider a verifier whose acceptance operator on a two-qubit witness is
\[
          A=\operatorname{diag}(1,2/3,1/3,0)
\]
in the computational basis. Compare an execution of the original verifier with an ideal spectral test that accepts precisely the eigenspaces of $A$ with eigenvalue greater than $1/2$.
\begin{center}
\small
\renewcommand{\arraystretch}{1.26}
\begin{tabular}{@{}lcc@{}}
\toprule
Supplied witness & Original verifier & Ideal spectral test\\
\midrule
$\ket{01}$ & $2/3$ & $1$\\
$(\ket{00}+\ket{10})/\sqrt{2}$ & $2/3$ & $1/2$\\
\bottomrule
\end{tabular}
\end{center}
The first state lies entirely in the accepting subspace of the spectral test. The second has half its weight in that subspace, although its original acceptance probability is also $(1+1/3)/2=2/3$. Thus $p$ alone does not determine how often the spectral test accepts. It can still give a guarantee that holds for \emph{every} state with that value of $p$.

This example concerns a specific spectral test. Our lower bound applies to every polynomial-query black-box amplifier with negligible soundness error. For each such amplifier we construct a quantum verifier and a witness with $p=2/3$ on which the amplifier accepts with probability at most $1/2$ plus a negligible term. With $k$ independent copies, the analogous upper bound on worst-case acceptance is $1-2^{-k}$ plus a negligible term. For each fixed positive integer $d$, our protocol comes within $\lambda^{-d}$ of these bounds, where $\lambda$ is the security parameter.

\subsection{Our results}

Let $c$ be the completeness threshold of $V$ and suppose that $c-s$ is at least inverse polynomial. We first state the dependence on $p$ and $s$. We then explain why, in two important cases, the completeness error can be much smaller than the additive loss in this statement.

\paragraph{Main result (informal).}
Assume the subexponential quantum hardness of decision LWE with polynomial modulus. For every polynomially bounded number of copies $k\ge1$ and every fixed positive integer $d$, we construct a reusable non-interactive protocol for classical verification of $\mathsf{QMA}$. Let $\lambda$ denote the security parameter and $\epsilon=\lambda^{-d}$. After setup the prover sends one classical message. For all sufficiently large $\lambda$ the protocol has the following guarantees.
\begin{itemize}
\item \emph{Completeness for a given witness.} Suppose $V$ accepts the supplied witness on a YES instance with probability $p\ge s$. Our honest prover convinces the classical verifier with probability at least
\[
 \begin{array}{ll}
 \displaystyle \frac{p-s}{1-s}-\epsilon
     &\text{using one copy of the witness},\\[7pt]
 \displaystyle 1-\left(\frac{1-p}{1-s}\right)^k-\epsilon
     &\text{using }k\text{ independent copies of the witness}.
 \end{array}
\]
These bounds hold for every key pair in the support of setup. The probability is over the randomness and measurement outcomes of our honest prover.
\item \emph{Computational soundness.} For each efficient quantum adversary, the probability over setup and the adversary's execution that it produces an accepted proof of a NO statement is at most $2^{-\lambda}$. This holds even if the adversary chooses the statement after making polynomially many coherent verification queries under the same key. The number of queries need not be specified at setup.
\end{itemize}

For example, let $s=1/3$. At $p=2/3$ the one-copy guarantee is $1/2-\epsilon$, and at $p=9/10$ it is $17/20-\epsilon$. In either case, the soundness error of the classical protocol is at most $2^{-\lambda}$. The example in Section~\ref{sec:witness-example} shows why a lower bound based only on $p$ can underestimate the acceptance probability on a particular state.

\paragraph{When one copy gives negligible error.}
Let $A$ be the acceptance operator of $V$ on the given statement and let $\sigma$ be the density operator of the supplied witness. Then $p=\tr(A\sigma)$. Theorem~\ref{thm:main} and Corollary~\ref{cor:mainlwe} give a stronger spectral guarantee. For any cutoff $s<t<c$ separated from both endpoints by at least an inverse polynomial, the honest acceptance probability with one copy is at least
\[
      \tr\big(\sigma\,\id_{[t,1]}(A)\big)-2^{-\lambda}.
\]
Here $\id_{[t,1]}(A)$ projects onto the span of eigenvectors of $A$ with eigenvalue at least $t$. On every YES instance there exists an eigenvector of eigenvalue at least $c$. One copy of that state gives rejection probability at most $2^{-\lambda}$.

Let $u$ be the weight of the supplied witness on eigenvalues below $t$. Since $p\le tu+1-u$, the rejection probability is at most
\[
               u+2^{-\lambda}\le\frac{1-p}{1-t}+2^{-\lambda}.
\]
In particular, $1-t\ge c-t$ is at least inverse polynomial, so negligible original rejection implies negligible rejection of the classical proof. This conclusion uses the spectral estimate directly.

\paragraph{Precision with independent copies.}
Write $q_s(p)=(1-p)/(1-s)$ for $p\ge s$. With $k$ independent copies of the supplied witness, Theorem~\ref{thm:kc} bounds the rejection probability by
\begin{equation}\label{eq:introUpper}
                  (1+\delta)q_s(p)^k+2^{-\lambda}.
\end{equation}
Taking $\delta=\epsilon/2$ gives the informal result above, since $q_s(p)\le1$ and $2^{-\lambda}\le\epsilon/2$ eventually. The protocol depends on the desired precision through the cutoff of the spectral filter, which becomes more expensive to implement as the cutoff approaches $s$. Corollary~\ref{cor:original-parameters} gives the parameters and two examples. The stronger multiplicative estimate in~\eqref{eq:introUpper} is useful when $q_s(p)^k$ is already negligible.

\paragraph{A matching black-box lower bound.}
Consider any amplification procedure that receives $k$ copies of a witness and can make polynomially many queries to the original quantum verification circuit and its inverse. If this procedure accepts every NO instance with at most negligible probability, then for every $p\in[s,1]$ we can choose a YES instance and a pure witness that the original verifier accepts with probability $p$ and the amplifier rejects with probability at least
\begin{equation}\label{eq:introLower}
                   (1-\mathrm{negl}(n))q_s(p)^k,
\end{equation}
where $n$ denotes the witness length. Theorem~\ref{thm:mark} gives the finite bound in terms of the number of queries. It is unconditional.

The expressions in~\eqref{eq:introUpper} and~\eqref{eq:introLower} describe the same dependence on $p$, $s$ and $k$. The upper bound first amplifies the original quantum verifier by a black-box procedure and then applies our classical verification protocol to the resulting circuit. The lower bound concerns the amplification step. A protocol that exploits a classical description of the original verifier can use information unavailable in the oracle model.

\paragraph{Two instantiations of the protocol.}
Theorem~\ref{thm:compiler} uses two cryptographic primitives to hide the checks on a single history state. We use a puncturable pseudorandom function to generate private instructions for each statement and \emph{programmable oblivious state preparation (OSP) with decoder switching} to hide the measurement bases. A program that chooses a basis can contain the private information needed to decode an earlier measurement. In the security proof we can switch between two such decoders while keeping the public key fixed. At each permitted address, the two decoders must agree in the prescribed basis on every reply, including those an honest prover never sends.
\begin{itemize}
\item \emph{From the four-cell construction of Datta, Shmueli and Solomon.} We show that their programmable OSP~\cite{DSS26} admits decoder switching. Together with their puncturable pseudorandom function, this gives both primitives under their LWE assumption (Theorem~\ref{thm:direct}).
\item \emph{From an approximately additive weak pseudorandom function.} We construct both primitives using approximate additivity in the input (Lemmas~\ref{lem:tape} and~\ref{lem:prep}). Corollary~\ref{cor:lwe} shows that noisy inner products under decision LWE satisfy the required bounds on the additive error and the distinguishing advantage.
\end{itemize}
Both constructions yield the single-copy protocol under the subexponential quantum hardness of LWE with polynomial modulus.

\subsection{The exact number of copies}

We now require the rejection bound to hold for \emph{every} witness with $p\ge c$. At $c=2/3$ and $s=1/3$, the worst case in~\eqref{eq:introUpper} occurs at $p=2/3$. Together with~\eqref{eq:introLower}, this shows that a superlogarithmic number of copies is necessary and sufficient for negligible rejection in the black-box model with negligible soundness error. Our protocol achieves this guarantee with one message. For the smaller class of witnesses that the quantum verifier rejects with negligible probability, a single copy suffices. Corollary~\ref{cor:negligible-copies} states both conclusions.

There is a subtlety when the target error is specified exactly. For rejection at most $2^{-r}$ the two estimates leave open whether $r$ copies suffice. The upper bound with $k=r$ lies slightly above the target, and the lower bound lies slightly below it. We show that \emph{exactly $r+1$ copies are needed} for polynomial-query black-box amplification with negligible soundness error. Our protocol achieves this count.

More generally, let $0<s<c<1$ be fixed rational thresholds and let $r$ be a positive, polynomially bounded, efficiently computable integer. The exact minimum in this model is
\[
                k_{\min}=\left\lfloor\frac{r}{\log_2((1-s)/(1-c))}\right\rfloor+1.
\]
Corollary~\ref{cor:exact-algebraic-copies} proves this formula whenever $(1-c)/(1-s)$ is algebraic. For general fixed interior thresholds, Theorem~\ref{thm:criterion} gives a necessary and sufficient condition for a copy count to suffice.

\paragraph{How close we can get with one copy.}
At $p=2/3$ and $s=1/3$, our honest prover can achieve acceptance at least $1/2-1/n^d$ for any fixed positive integer $d$, taking $\lambda=n$. Increasing $d$ increases the cost of amplification. No single polynomial-query black-box amplifier with negligible soundness error can guarantee $1/2-\mathrm{negl}(n)$ on every such witness. In fact, for every such amplifier making at most $T$ queries, we exhibit a verifier and a pure witness with $p=2/3$ on which the amplifier accepts with probability at most
\[
                       \frac12-\frac{1}{4(n+T)} .
\]
Corollary~\ref{cor:loss} gives the general bound.

For fixed $0<s<p<1$, Corollary~\ref{cor:queries} gives the precise tradeoff. Let $T$ be a polynomial query budget and let $\epsilon$ tend to zero with $1/\epsilon$ polynomially bounded. A one-copy black-box amplifier with negligible soundness error can guarantee acceptance at least $(p-s)/(1-s)-\epsilon$ up to negligible error on every witness that the original verifier accepts with probability at least $p$ if and only if $T\epsilon=\omega(\log n)$. Here $n$ is the witness length and $T$ counts calls to the quantum verifier and its inverse. For example, $\lceil n(\log n)^2\rceil$ queries suffice for loss $1/n$, whereas $O(n\log n)$ queries do not.

\subsection{Relation to prior work}

\paragraph{Classical verification of quantum computation.}
Mahadev~\cite{Mah18} gave an interactive protocol for classical verification of quantum computation under LWE. Alagic, Childs, Grilo and Hung~\cite{ACGH20} and Chia, Chung and Yamakawa~\cite{CCY20} gave two-message protocols in the quantum random oracle model. Chen, Cheng and Yu~\cite{CCY26} obtained non-interactive classical verification of $\mathsf{BQP}$ in the plain model.

Kalai, Khurana and Raizes~\cite{KKR26} gave an interactive protocol for classical verification of $\mathsf{QMA}$ using one witness copy. If the original verifier accepts the witness with overwhelming probability, their protocol leaves it negligibly disturbed. Our prover must preserve coherence between checks while preparing its message. We impose no condition on the residual state.

\paragraph{Non-interactive verification of $\mathsf{QMA}$.}
We compare the assumptions of four reusable constructions and the number of copies their honest provers use.

\begin{center}
\small
\renewcommand{\arraystretch}{1.16}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}Xl@{}}
\toprule
Protocol & Assumptions & Witness copies\\
\midrule
Datta, Shmueli and Solomon~\cite{DSS26} & Subexponential LWE & Polynomially many\\
\c{C}akan~\cite[Corollary~12]{CakQ} & Subexponentially secure dual-mode commitments to qubits and indistinguishability obfuscation & One\\
This work via~\cite{DSS26}, Theorem~\ref{thm:direct} & Subexponential LWE & One\\
This work, Theorem~\ref{thm:main} & Approximately additive weak PRF (Assumption~\ref{ass:weak}) & One\\
\bottomrule
\end{tabularx}
\end{center}

Datta, Shmueli and Solomon~\cite[Theorem~10.1]{DSS26} prove a uniform completeness guarantee. For every key pair in the support of setup and every witness that the original verifier accepts with probability at least $2/3$, their prover succeeds with probability at least $1-2^{-\lambda}$ given polynomially many independent copies. They bound the soundness error by $2^{-\lambda}$ even for provers of size at most $2^\lambda$ making up to $2^\lambda$ coherent verification queries. With one copy we achieve exponentially small completeness error for some witness on each YES instance. For a given witness the guarantee depends on its original acceptance probability.

We build on the history-state construction and hidden cubic measurements of~\cite{CakQ}. We replace the tagged evaluation procedure there with a masked table of low-degree monomials and programmable OSP. This lets the prover undo a measurement while preserving coherence among all outcomes that pass the test (Section~\ref{sec:overview}).

Datta, Shmueli and Solomon~\cite{DSS26} introduced the form of programmable OSP used in their verification protocol and showed how to incorporate compact decoding information into later programs. Shmueli and Solomon~\cite{SS26} use this technique to choose measurements on disjoint blocks adaptively. Our soundness proof must compare two setups even when many later programs already contain the private decoding information for an earlier preparation. We formulate the decoder switching property that permits this comparison and verify it directly for the construction of~\cite{DSS26}.

Shmueli's publicly verifiable non-interactive zero-knowledge proof for $\mathsf{QMA}$~\cite{Shm26} uses one copy of a witness accepted with overwhelming probability. The common reference string is classical, while the proof and verification are quantum.

\paragraph{Cryptographic ingredients.}
Our constructions build on the work of Bartusek and Khurana~\cite{BK25} on oblivious state preparation. The implementation in~\cite{DSS26} uses dual-mode techniques developed by Brakerski~\cite{Bra18} and Gupte and Vaikuntanathan~\cite[Section~6]{GV24}. Our alternative construction uses approximate additivity on the inputs of a weak pseudorandom function, a property related to those studied in~\cite{AMPR19,Ala20,LST25}. We allow randomized evaluation and require a bound on the additive error for every choice of evaluation coins in the support. The number of examples available under a single key enters the proof explicitly.

Barhoush, Morimae, Nishimaki and Yamakawa~\cite{BMNY26} studied the limitations of reductions from falsifiable assumptions in non-interactive classical verification. Our proof incurs exponential losses when comparing distributions of keys and when passing from a fixed false statement to an adaptively chosen one. The quantitative security in Assumption~\ref{ass:weak} accounts for both losses.

\paragraph{Quantum sampling.}
Chung, Lee, Lin and Wu~\cite{CLLW22} gave an interactive protocol for classical verification of quantum sampling with inverse-polynomial error. The concurrent and independent works of Chung, Cojocaru, Lee, Lin and Malavolta~\cite{CCLLM26} and of Kalai, Khurana and Raizes~\cite{KKR26b} gave interactive protocols with negligible computational soundness error for a prescribed sampler.

Shmueli and Solomon~\cite{SS26} and \c{C}akan~\cite{CakS} both obtained non-interactive verification with negligible statistical error for a single use. Shmueli and Solomon achieve this under subexponential LWE alone. They also give a compiler for reusable verification with computational security under additional assumptions. For the history-state construction in Section~\ref{sec:history}, we synthesize real gates following Datta, Shmueli and Solomon~\cite[Lemma~3.2]{DSS26}, who use oblivious amplitude amplification~\cite{BCCKS15}. The rotation construction in~\cite[Section~5.2]{CakS} gives an alternative.

\paragraph{Witness amplification.}
We analyze in-place amplification~\cite{MW05} by phase estimation~\cite{NWZ09} on each eigenspace of the acceptance operator. For the converse, we combine the quantum search lower bound~\cite{BBBV97} with an average over the relative phase of two witness components. Averaging over tensor powers of pure states gives a lower bound even for identical pure copies.

\paragraph{Use of AI.} The results of this work were obtained through interaction with ChatGPT 6.2 and 6.3 Astra. ChatGPT and Claude were also used for drafting the text.

\clearpage
\section{Technical overview}\label{sec:overview}

We begin with a single check of a history state. Two features of the construction are most easily understood by comparing what happens to an honest prover with what we can infer about a dishonest one. An honest prover must preserve the superposition of all measurement outcomes that pass the check. In the soundness proof we need to associate a definite classical outcome with a prover who might never have prepared a history state. The same collection of masked measurement results serves both purposes.

\subsection{From a history state to a sequence of projections}

Fix a verification circuit and a cutoff $t$ as in Section~\ref{sec:claim}. We first apply an in-place spectral filter that separates eigenvalues at most $s$ from eigenvalues at least $t$. We then encode the filtered computation as a history state. The map from the original witness register to the history register is an isometry, so the prover can perform this encoding on an unknown input, including an input entangled with an external reference.

The history construction gives a family of projectors $P_0,\ldots,P_{B-1}$. Each $P_j$ is the projector onto the outcomes of a product measurement that satisfy a particular predicate. The two properties we need are
\begin{enumerate}
\item on the history of a witness supported on eigenvalues at least $t$, every check rejects with exponentially small probability, and
\item on a NO instance, the average rejection operator satisfies
\[
             \HH=\frac1B\sum_{j=0}^{B-1}(I-P_j)\succeq 2gI
\]
for an inverse-polynomial $g$.
\end{enumerate}
Section~\ref{sec:history} gives the compilation and proves these properties. A feature of the choice of gates and clock is that the predicate for each check can be expressed by equations of degree at most five over $\F$.

Consider a single product measurement. Write a state in the measurement basis as $\sum_h\alpha_h\ket h$ and let $S$ be the set of outcomes that pass. Measuring $h$ and retaining only successful outcomes gives the unnormalized state
\[
                    \sum_{h\in S}|\alpha_h|^2\ket h\!\bra h.
\]
To continue with the next check, we need the unnormalized vector
\[
                    \sum_{h\in S}\alpha_h\ket h.
\]
The two procedures have the same acceptance probability. They can give entirely different answers to the next check, whose basis may be incompatible with the first. It is therefore essential to analyze the operation on the state for each classical transcript.

In our protocol, the verifier keeps track of a Pauli operator $D$, called the \emph{frame}. A logical state $\ket\psi$ is represented by $D\ket\psi$ in the prover's register. For each accepting transcript $\omega$ of one ideal check, the operation $K_\omega$ on this register satisfies
\begin{equation}\label{eq:introKraus}
             K_\omega D=\kappa_\omega D_\omega P_j,\qquad
             \sum_\omega|\kappa_\omega|^2=1.
\end{equation}
The verifier can compute the new frame $D_\omega$ from its private information and the transcript. The scalar $\kappa_\omega$ is independent of $\ket\psi$. The prover continues immediately with the next check, without receiving the frame or a verdict. The final message contains the classical records of all the checks.

Equation~\eqref{eq:introKraus} explains why this procedure uses only one witness. Summing over all accepting transcripts of $R$ checks, we find that the probability of passing them all on an initial history $\ket\psi$ is
\[
                    \|P_{j_R}\cdots P_{j_1}\ket\psi\|^2 .
\]
The projectors need not commute. Expanding $I-P_{j_R}\cdots P_{j_1}$ as a telescoping sum bounds the distance from the original vector by $\sum_i\|(I-P_{j_i})\ket\psi\|$. Thus exponential accuracy on each individual check suffices for any polynomial number of checks. Section~\ref{sec:protocol} extends this calculation to arbitrary input states and accounts for imperfect preparations and circuit synthesis.

\subsection{Checking a hidden predicate without revealing the outcome}

The prover cannot implement the projector $P_j$ directly because the verifier keeps $j$ secret. Instead, the prover performs a fixed circuit that uses a sequence of single qubits prepared in secret bases. Programmable oblivious state preparation lets the verifier specify each basis as a function of the statement and preceding classical messages. The prover obtains the qubit and a classical reply. The verifier can use the reply to predict the outcome of measuring that qubit in the prescribed basis.

\paragraph{Coherent measurement.}
Following~\cite{CakQ}, we express a hidden product measurement by a phase polynomial of degree at most three followed by Hadamards. Auxiliary variables allow the public circuit to be the same for all choices of the measurement. For a fixed record $r$ of the forward computation, the normalized operation is an isometry $V_r$. The prover retains its output register in superposition. The verifier computes equations on the computational basis string $h$ of that register. If $Q$ projects onto the solutions of these equations and $P=DP_jD^\dagger$, then
\[
                        V_r^\dagger QV_r=P.
\]
In particular $QV_r=V_rP$, since the squared norm of $(QV_r-V_rP)\ket\psi$ is $\langle\psi|(P-P^2)|\psi\rangle$. It remains to apply the diagonal test $Q$ coherently and to reverse the isometry.

\paragraph{Separating public multiplication from private linear equations.}
The prover reversibly computes the vector $X$ of square-free monomials of $h$ of degrees one through five. A coordinate $X_U$ stands for the product of the bits indexed by $U$. The equations for $Q$ are now linear equations $lX=c$ whose coefficients are known to the verifier. The identities $X_U X_V=X_{U\cup V}$ used to construct the monomials are public. Checking these identities is necessary in the soundness proof, since a dishonest prover may supply unrelated values for the different coordinates.

The elementary operation for reporting an entry $x$ of a table is a controlled bit flip from $x$ into a fresh qubit, followed by measurement of that qubit in the standard basis. If the qubit is $\ket e$, the measurement gives $x+e$. If the qubit is $H\ket e$, the report is uniform and the effect on $x$ is a phase $(-1)^{ex}$ up to a scalar. The same public operation therefore lets the verifier choose privately whether to read the entry or to account for a phase. We call this operation a \emph{tap}.

\paragraph{A single private equation.}
The following example illustrates the two constraints on the masking. The values that the verifier reads must be distributed identically for all passing inputs. In addition, the prover must be able to erase the randomness used to mask those values.

The prover prepares a uniform superposition over masks $v$ and taps both $v$ and $v+X$. A secret bit $a$ determines which vector the verifier reads, so the verifier obtains $q=v+aX$. For a row $lX=c$, the prover independently prepares a uniform mask $R$ of even parity and taps $R_j$ and $R_j+v_j$ at every coordinate. By selecting the entry indexed by $l_j$, the verifier obtains $T_j=R_j+l_jv_j$. It checks
\[
                  \bigoplus_j T_j=lq+ac.
\]
Indeed, the left-hand side is $lv=lq+a(lX)$. When $a=1$, equality is exactly the desired row constraint. For every passing $X$, the vector $q$ is uniform and, given $q$, the vector $T$ is uniform among strings of parity $lq+ac$. This law is independent of $X$.

For a fixed record $(q,T)$, the masks satisfy $v=q+aX$ and $R_j=T_j+l_jv_j$. They are affine functions of $X$. Measuring the mask registers in the Fourier basis therefore leaves a phase whose exponent is affine in $X$. This second property is what makes it possible to recover the original superposition.

\paragraph{Products and phase correction.}
To check a public identity $X_U X_V=X_W$, the prover uses two independent masks and the verifier selects one of two vectors in each pair, using secret bits $a,b$. Section~\ref{sec:table} gives a test whose discrepancy on a consistent set of masked entries is
\[
                           ab(X_U X_V+X_W).
\]
The verifier ensures that at least one trial uses $(a,b)=(1,1)$. On the surviving subspace we can consequently replace every product $X_U X_V$ arising in the phase calculation by $X_W$. This substitution would be unjustified before verifying the product equations. With it, the exponent of the remaining phase has degree at most five in $h$.

The verifier knows the coefficients of this polynomial, but giving them to the prover would reveal private information. We use hidden controlled phases to cancel its monomials. Splitting the variables of each monomial into two sets of nearly equal size introduces corrections supported on the two smaller sets. Three layers reduce the maximum degree from five to three, then to two and finally to one.

The remaining linear phase shifts the input of the cubic phase polynomial when the prover reverses the readout. For a general cubic polynomial, this shift could introduce a quadratic phase on the data. The particular representation used here ensures that the terms in the derivative involving data variables are at most linear before the affine change of variables. The remaining terms depend only on auxiliary variables. A change of variables in their Fourier sum separates the scalar $\kappa_\omega$ from the Pauli correction on the data. This yields~\eqref{eq:introKraus} in Lemma~\ref{lem:coherence}.

\subsection{Soundness for a sequence of checks}

Equation~\eqref{eq:introKraus} describes the honest implementation. A dishonest prover can submit an arbitrary classical string. Even if we can explain each of its answers by some quantum state, the history gap only bounds the average rejection probability when the same state determines the answers for all possible checks. We explain how to obtain a bound of this form while retaining the event that all earlier checks passed.

\paragraph{Fixing a statement.}
For the moment fix a NO statement $y^*$ before setup and modify the verification oracle to reject every proof of $y^*$. The oracle answers all queries at other statements as usual. We still evaluate the prover's final output using the original key. Suppressing the answer at one statement permits us to change its secret instructions without having to simulate the effect of every change on earlier queries at that statement. We return to the actual verification oracle below.

The verifier derives its instructions from a pseudorandom function of the statement. Puncturing the key at $y^*$ allows us to replace the instructions for that statement with fresh random bits while retaining the means to compute all other instructions. The instructions determine the hidden measurements, the challenges for the masked tables and the corrections. The manner in which these instructions are embedded in public keys is important. We first describe what the proof achieves by changing them and then explain how the cryptographic construction justifies those changes.

\paragraph{A classical table for the last check.}
For $i=0,\ldots,R$, consider an experiment that checks the first $i$ rounds. It uses genuine measurement instructions in every round but replaces the instructions for the taps and phase corrections after round $i$ by constants at $y^*$. Let $p_i$ be the probability of obtaining a well-formed proof that passes the first $i$ checks in this experiment.

In the experiment for $p_i$, the verifier can stop after checking the selected entries of the $i$-th table. It has no use for the outgoing frame. We can therefore replace the instructions for the phase corrections in that round by constants. Next we change each tap so that its qubit is prepared in the standard basis. The verifier reads only the entries originally assigned that basis, so these changes preserve the decoded bits it needs. Subject to the cryptographic error, we now have the key distribution of the experiment for $p_{i-1}$ and can decode \emph{all} the entries of the $i$-th table. In particular, the entire table can be fixed before sampling the challenges for that round. This reasoning concerns the distribution of the prover's classical reply and makes no assumption about the measurements it performed.

Consider the two entries $q_0,q_1$ of a trial. An honest table has $q_0+q_1=X$. If the entries of a trial pass all four possible challenges, adding the four product checks and comparing the two versions of the row checks shows that the difference $q_0+q_1$ satisfies every product identity and every private equation. Additional comparisons between trials ensure that a prover cannot exploit inconsistent differences across many trials. Lemma~\ref{lem:table} shows that we may take a most frequent difference and recover its singleton coordinates as a candidate readout $h_*$. Except with exponentially small probability, whenever the table passes, this readout satisfies the hidden predicate. We need only this implication, since allowing more ways to pass can only increase the upper bound on the cheating probability.

\paragraph{A common matrix for the different measurements.}
Let $\beta$ denote the event that the proof is well formed and passes through round $i-1$. The incoming frame $D$ is a function of the earlier records and the verifier's private data. For a fixed possible frame $D_0$, define the event
\[
                        \flag=\{\beta=1,\ D=D_0\}.
\]
We analyze the joint probability of $\flag$ and a successful current check. Conditioning on $\flag$ could amplify an additive error by the reciprocal of an arbitrarily small probability.

The analysis of the cubic measurement in~\cite{CakQ} starts with parities of the decoded outcome. To see the relevant invariance, write $F$ for the phase polynomial and $d$ for a direction. For an honest measurement, conjugating the phase by a shift of $d$ introduces the derivative
\[
                         F(w+d)+F(w).
\]
In the soundness proof we compare the expected signs of the reported parity, multiplied by the indicator of $\flag$, for two phase polynomials with the same derivative. Their difference is invariant under translation by $d$. We can implement this difference using only gates whose corrections do not enter the parity under consideration. This permits us to change the corresponding instructions without changing the expectation by more than the security error.

By introducing auxiliary variables and checking a randomly chosen collection of monomial identities, we can compare these expectations across the different product measurements. The result, in Sections~\ref{sec:eparity}--\ref{sec:equad}, is a common real symmetric matrix $W$ for the specified frame. Its trace approximates the probability mass of the event $\flag$ together with a successful auxiliary check. The probability mass of a history violation on the same event is approximately
\[
                        \tr(WD_0\HH D_0^{\T}).
\]
The use of a common matrix is essential here. It allows us to average the checks inside the trace.

\paragraph{Using the history gap.}
If $W$ were positive semidefinite, the operator inequality $\HH\succeq gI$ would immediately give a lower bound of $g\tr W$ on the last display. The comparisons above give no such general positivity guarantee. Instead, we prove approximate nonnegativity of $v^\T Wv$ for vectors $v$ whose entries are scaled sums of terms in $\{-1,0,1\}$. A small Boolean circuit must be able to compute each summand from its index and the coordinate of the vector. We then approximate $(\HH-gI)^{1/2}$ by a polynomial in the history Hamiltonian. Section~\ref{sec:etransfer} shows that the resulting rows, after the frame correction, have the required descriptions. Summing their quadratic forms gives the lower bound on the mass of violations up to a controlled additive error.

Summing over the possible frames now gives
\[
                         p_i\le(1-g)p_{i-1}+\epsilon
\]
where $\epsilon$ includes the error in the cryptographic comparisons, in extracting the table, and in the matrix estimate. Each summand in this inequality is an unconditioned probability or an absolute error bound. Iteration gives $p_R\le(1-g)^R+R\epsilon$. We can make both terms exponentially small in the statement length and the security parameter.

\subsection{Programming later checks and reusing the key}

The preceding analysis requires changes to the program that specifies which basis to use in a preparation. In our protocol the program for a later qubit may need to determine a Pauli correction from the classical records of earlier qubits. Consequently, the public key for this later preparation may already depend on the private decoding information for a preparation we wish to change.

\paragraph{A comparison involving two keys.}
Consider a sequence of two preparations. Write $P_1$ for the public key of the first and $d_1$ for the private information needed to interpret a reply. To generate $P_2$ the verifier embeds $d_1$ in the program specifying the second basis. If a reduction is given only $P_1$ and oracle access to the first decoder, it need not know how to write this program. We use a sequence of comparisons of two kinds.
\begin{enumerate}
\item In a computational comparison the reduction receives both $P_1$ and the current record $d_1$. It can generate $P_2$ itself. Indistinguishability thus applies to the distribution of the complete public key.
\item In a decoder switch the public key $P_1$ stays fixed. The two private records may be distinguishable as strings, but they give exactly the same answers at the addresses and in the bases that the later program is allowed to use. The resulting two programs for the second preparation agree on these addresses. We therefore apply the security property of the \emph{second} preparation to compare the two distributions of $P_2$.
\end{enumerate}
Equality of the answers in the second step must hold for every reply, including one that could never occur honestly. An adversary can write any string into a proof and can query the verifier on a superposition of such strings.

Lemma~\ref{lem:prop} extends the two-key comparison to an arbitrary sequence. Each decoder switch can lead to a separate comparison for each later program that uses it. With $H$ keys, at most $d_{\rm sw}$ decoder switches per key and local distinguishing error $\xi$, the loss for one initial change is at most $(1+d_{\rm sw})^H\xi$. Each individual reduction has polynomial size. This distinction lets us absorb the number of comparisons into the security parameter of the primitive.

\paragraph{Decoder switching in the four-cell construction.}
Datta, Shmueli and Solomon~\cite{DSS26} arrange four encrypted evaluations in two rows and two columns. The private record specifies one row for decoding in the computational basis and one cell of each row for decoding in the Hadamard basis. Before changing a cell, we switch to a decoder that uses only unaffected cells. We show that the reduction can supply the entire record for this decoder and that the switch preserves the decoded bit even on malformed replies. Two switches per cell suffice, for a total of eight (Theorem~\ref{thm:direct}).

\paragraph{Decoder switching from an approximately additive weak PRF.}
We use approximate additivity to evaluate a private program, with separate randomness at different vertices of a branching program to control the error along every path. Following Datta, Shmueli and Solomon~\cite{DSS26}, we recover a computational-basis outcome from the image of a linear map and a Hadamard-basis outcome from a Fourier measurement. Here two copies of the branching program for decryption define the map. We switch the computational-basis decoder to one copy while changing the program in the other. A suitable choice of the hash in the image certificate ensures that both decoders agree on every permitted reply in this basis. Six switches suffice for this construction (Lemma~\ref{lem:swaps}).

\paragraph{Returning to the real oracle.}
Suppose a procedure with access to the modified oracle can produce an accepted proof at $y^*$ with probability at most $p_{\rm dis}$. The same bound holds for the probability of observing an accepted query at $y^*$ if we stop the procedure just before any one of its queries and measure the query register. This observation bounds the change in the final state when we restore that call to the real oracle. A hybrid over $Q$ calls followed by a sum over the $b$-bit statement labels gives a total success probability at most
\[
                         2^b(2Q+1)^2 p_{\rm dis}.
\]
We choose the error for a fixed statement as a function of $b$ and $\lambda$. The resulting estimate holds for every polynomial $Q$, with no need to specify a query bound at setup.

\subsection{The strict bound on the number of copies}

We conclude the overview by explaining the extra copy needed to reach error $2^{-r}$ at the standard thresholds. First, the probability mass below a threshold $t>s$ is at most $(1-p)/(1-t)$ for a state of mean acceptance $p$. Apply an in-place filter to each of the $k$ registers and accept if any filter accepts. The mass of the subspace on which every register lies below $t$ is at most $((1-p)/(1-t))^k$. Choosing $t-s$ sufficiently small gives the multiplicative factor in~\eqref{eq:introUpper}. We apply our history-state construction once to the whole circuit that computes this disjunction.

For the converse, fix $s<p<1$ and begin with a verifier that accepts every state with probability $s$. Modify it to accept one hidden basis vector $\ket z$ with certainty. A quantum search hybrid gives a choice of $z$ for which a polynomial-query amplifier on $\ket{0^n}^{\otimes k}$ still has negligible acceptance. Now consider the states
\[
            \sqrt b\ket{0^n}+e^{\mathrm i\theta}\sqrt{1-b}\ket z,
               \qquad b=\frac{1-p}{1-s}.
\]
The modified verifier accepts each of these witnesses with probability $p$. Averaging the tensor powers over a common phase $\theta$ removes interference between terms containing different numbers of copies of $\ket z$. The term on $\ket{0^n}^{\otimes k}$ has weight $b^k$ and is rejected with overwhelming probability. This proves~\eqref{eq:introLower}.

For the exact count we must increase this weight slightly. We raise the acceptance of the unmarked subspace from $s$ to $s+\Delta$ and adjust $b$ to keep $p$ fixed. The unmarked verifier is now outside the NO promise, so soundness no longer directly bounds the acceptance of the amplifier. However, if $\Delta$ is sufficiently small compared with the inverse of the query budget, interpolation from nearby NO verifiers shows that the amplifier still accepts the unmarked input with negligible probability. The increase in $b^k$ is an inverse-polynomial fraction of its original value and dominates this loss. Thus at $p=2/3$ and $s=1/3$ the worst-case rejection is strictly larger than $2^{-k}$, even when this quantity is exponentially small.

\paragraph{Organization.}
Sections~\ref{sec:claim} and~\ref{sec:interfaces} state the model, the main theorem and the two cryptographic requirements. Part~I gives the protocol and proves completeness. Part~II proves soundness under key reuse and a simulation property for an honest setup. Part~III constructs the cryptographic primitives. Part~IV proves the bounds on witness copies and verifier queries independently of the details of the history-state construction.

\section{Model and main theorem}\label{sec:claim}

\subsection{Statements, witnesses and access to verification}

We fix a uniform family of quantum verification circuits. The security parameter $\lambda$ determines public polynomial bounds on the statement length and the circuit size. Each statement has a canonical encoding $y\in\{0,1\}^b$, which we call its \emph{label}. The encoding includes a length field so that we can use the same value of $b$ for all statements within the public bounds.

\hd{The quantum verifier}
Let $U_y$ be the unitary verification circuit for label $y$, let $J_{\rm in}$ be the isometry that appends the work qubits initialized to zero, and let $P_{\rm out}$ project onto acceptance. The acceptance operator on the witness register is
\[
                    A_y=J_{\rm in}^\dagger U_y^\dagger P_{\rm out} U_y J_{\rm in}.
\]
We include the final decision computation in $U_y$ and measure one output bit in the computational basis. Any efficiently implementable decision measurement can be put in this form by purifying the measurement and recording its outcome in the output bit. Gates have bounded arity and efficiently computable descriptions. Given a gate description, we can approximate its entries to $b'$ bits in time polynomial in $b'$ and the description length.

Let $c$ and $s$ be efficiently computable thresholds with $0\le s<c\le1$ and $c-s$ at least inverse polynomial. On YES instances $\|A_y\|_{\op}\ge c$, and on NO instances $\|A_y\|_{\op}\le s$. We write $\sigma$ for the density operator of the supplied witness, which may be pure or mixed. The original quantum verifier accepts it with probability $p_y(\sigma)=\tr(A_y\sigma)$. When the instance and state are clear, we abbreviate this probability to $p$. Our completeness bound will depend on the weight of $\sigma$ on eigenvectors of $A_y$ whose eigenvalues exceed the soundness threshold by a specified margin. To this end, fix an efficiently specified cutoff $s<t<c$ such that both $t-s$ and $c-t$ are at least inverse polynomial, and write $\Pi_y=\id_{[t,1]}(A_y)$. We use $\id_E$ for the indicator of an event or for a spectral projector, as determined by its argument.

\hd{The classical verifier}
All honest algorithms are uniform and run in polynomial time. We allow a nonuniform quantum adversary of polynomial size with polynomially many qubits of advice independent of the setup coins. We may purify its intermediate measurements. Unless we specify some coins as fixed, probabilities include the randomness of all parties.

\begin{definition}[Reusable private verification]\label{def:nicv}
A non-interactive protocol for classical verification consists of the following three algorithms.
\begin{itemize}
\item A randomized classical setup algorithm $\setup(1^\lambda)$ generates a public proving key $\pp$ and a private verification key $\sk$. We leave the verifier family, public size bounds and threshold parameters implicit. Setup is independent of the statement.
\item The quantum prover $\mathsf{Prove}(\pp,y,\sigma)$ receives one witness register in state $\sigma$ and outputs a classical string $\pi$. The prover sends $(y,\pi)$ without any further interaction with the verifier.
\item The deterministic classical algorithm $\ver(\sk,y,\pi)$ outputs one bit. The verifier retains the same key across invocations and keeps no other state.
\end{itemize}
We use fixed padded lengths for all fields. The verifier rejects invalid labels and incorrect outer proof encodings. Each internal decoder has a specified output on every string of the prescribed length. The resulting decision function is total, so its coherent implementation is the unitary
\[
 O_{\sk}\ket{y,\pi,d}=\ket{y,\pi,d\oplus\ver(\sk,y,\pi)} .
\]

\emph{Completeness.} For each key pair in the support of setup, define the honest acceptance probability on the supplied state by
\[
  C_{\pp,\sk}(y,\sigma)=
       \Pr_{\pi\gets\mathsf{Prove}(\pp,y,\sigma)}
             [\ver(\sk,y,\pi)=1].
\]
The quantum verifier acts on the state $\sigma$ and accepts with probability $p_y(\sigma)$. In our protocol only the prover receives $\sigma$. For fixed keys and statement, $C_{\pp,\sk}(y,\sigma)$ is the probability, over the coins and measurement outcomes of our honest prover, that its output passes classical verification.

\emph{Soundness.} Sample the keys by running setup and give the adversary $\mathcal A$ the proving key $\pp$ and coherent access to $O_{\sk}$. The adversary outputs a classical pair $(y,\pi)$. Writing $\mathcal N$ for the set of NO labels, we define its winning probability by
\[
   \Pr_{\substack{(\pp,\sk)\gets\setup(1^\lambda)\\
       (y,\pi)\gets\mathcal A^{O_{\sk}}(\pp)}}\!
       \left[ y\in\mathcal N \ \wedge\ \ver(\sk,y,\pi)=1\right] .
\]
The adversary can query the oracle on any string, including the pair it eventually outputs. In particular, it may choose its final statement after observing the verification outcomes of other proofs. On statements outside the promise, the verifier still returns a decision, with no requirement on its value.
\end{definition}

The qualifier \emph{private} refers to the verification key. Reuse concerns this key alone. A prover may consume its witness in producing a proof, and subsequent proofs can use fresh witnesses. The distinction between the two probabilities in Definition~\ref{def:nicv} will matter in the proof. Completeness holds for each supported key pair, whereas soundness is measured over the random choice of keys.

\paragraph{Conventions.}
We write $[a]=\{1,\ldots,a\}$ and use $\widetilde O$ to suppress logarithmic factors. Logarithms are to base two unless indicated otherwise. We allow padding of lengths and dimensions. A nonnegative function is negligible if it is eventually smaller than every inverse polynomial. All computational comparisons allow nonuniform quantum circuits with advice independent of the fresh coins of the comparison. In particular, we can hardwire fixed auxiliary strings of polynomial length. Bounds apply uniformly over circuits of each prescribed polynomial size, and the threshold beyond which a bound holds may depend on that polynomial.

We use multilinear representatives of polynomials over $\F$, where addition of bits is exclusive OR. The superscript $\T$ denotes transpose. On $m$ qubits, $X^pZ^q$ acts coordinatewise for $p,q\in\F^m$. We track each Pauli operator up to a global phase, which leaves at most $4^m$ possible \emph{Pauli frames}. In frame $D$, the physical state representing a logical state $\sigma$ is $D\sigma D^\dagger$. The verifier keeps the frame private. In gate expressions $H$ denotes the Hadamard gate. In counts of keys it denotes the number of helpers, which we define in Section~\ref{sec:interfaces}.

\subsection{Approximately additive weak pseudorandom functions}

We state the main theorem under an assumption on a randomized weak pseudorandom function (PRF). The algebraic condition concerns addition of \emph{inputs}, as in the input-homomorphic primitives studied in~\cite{AMPR19}. We allow a bounded error in the corresponding sum of outputs. The construction uses a worst-case bound on this error, even though the security requirement concerns only a prescribed number of random samples under each key. We write $n$ for the dimension of the input to the weak PRF. It may differ from the security parameter $\lambda$ of the protocol.

\begin{definition}[Approximately additive weak PRF]\label{def:weak}
Fix constants $\alpha>1$, $d\ge 0$ and $c_0>0$, and let $q=2^\ell=\Theta(n^{c_0})$. A key generation algorithm samples $k$, and the randomized evaluation algorithm $F_k$ takes an input in $\mathbb Z_q^n$ and returns a value in $\mathbb Z_q$. Both algorithms run in polynomial time. Each evaluation uses fresh independent coins, even at repeated inputs. We require the following two properties.
\begin{enumerate}
\item \emph{Approximate additivity.} For every key in the support of key generation, every pair of inputs $a,a'$ and every choice of random tapes for the three evaluations,
\[
 \|F_k(a)+F_k(a')-F_k(a+a')\|_q\le E=O(n^d),\qquad
 \|z\|_q=\min_{j\in\mathbb Z}|z-jq|.
\]
\item \emph{Pseudorandomness on random inputs.} Set $M=\lceil\alpha n\rceil$. Draw $a_1,\ldots,a_M$ uniformly from $\mathbb Z_q^n$ and $z_1,\ldots,z_M$ uniformly from $\mathbb Z_q$, all independently of each other and of a single key $k$. The lists
\[
             (a_i,F_k(a_i))_{i=1}^M
             \qquad\text{and}\qquad
             (a_i,z_i)_{i=1}^M
\]
are subexponentially indistinguishable. That is, for some fixed $\gamma>0$ and every polynomial size bound, all quantum distinguishing circuits of that size have advantage at most $2^{-n^\gamma}$ for all sufficiently large $n$. This includes nonuniform circuits with polynomial-size quantum advice independent of the fresh coins.
\end{enumerate}
\end{definition}

We use this quantitative meaning of subexponential indistinguishability throughout. The distinguisher receives the list of $M$ examples and has no access to an evaluation oracle. All lengths are efficiently computable, and we may restrict $n$ to powers of two. The constants in our constructions can depend on the hardness exponent $\gamma$.

\begin{assumption}[Approximately additive weak PRF]\label{ass:weak}
There exists a family satisfying Definition~\ref{def:weak} with
\begin{equation}\label{eq:threshold}
                    c_0(1-1/\alpha)>d+5/2.
\end{equation}
\end{assumption}
Since the inequality is strict, we may decrease $\alpha$ slightly to a rational number while preserving~\eqref{eq:threshold}. The security guarantee for the shorter list follows by retaining an initial segment of the original list. Section~\ref{sec:lwe} verifies the assumption for noisy inner products under decision LWE.

\subsection{Single-copy verification}

\begin{theorem}[Reusable classical verification from one witness copy]\label{thm:main}
Under Assumption~\ref{ass:weak}, every $\mathsf{QMA}$ verifier family as above admits a reusable non-interactive protocol for classical verification in the plain model with the syntax of Definition~\ref{def:nicv}. For any cutoff $t$ as specified above, setup takes the public circuit bounds and the cutoff independently of the statement. The protocol has the following guarantees.
\begin{enumerate}
\item \emph{Completeness.} For all sufficiently large $\lambda$, every key pair in the support of setup, every valid label $y$ and every supplied witness state $\sigma$ satisfy
\[
 C_{\pp,\sk}(y,\sigma) \ \ge\ \tr(\sigma\Pi_y)-2^{-\lambda}
             \ \ge\ \frac{p_y(\sigma)-t}{1-t}-2^{-\lambda}.
\]
\item \emph{Soundness under key reuse.} For every polynomial-size quantum adversary, the winning probability in Definition~\ref{def:nicv} is at most $2^{-\lambda}$ for all sufficiently large $\lambda$. Setup is independent of the number of verification queries.
\end{enumerate}
\end{theorem}

\paragraph{Consequences for a single witness.}
For each YES label $y$, the promise $\|A_y\|_{\op}\ge c$ ensures that there exists a state supported on eigenvalues at least $c$. Any such state lies entirely in the range of $\Pi_y$, and the first inequality gives $C_{\pp,\sk}(y,\sigma)\ge1-2^{-\lambda}$ with one copy.

Now fix the state $\sigma$ given to the prover and write $p=p_y(\sigma)$. The spectral theorem gives $A_y\preceq tI+(1-t)\Pi_y$. Taking the trace against $\sigma$ and rearranging proves the second inequality. Equivalently,
\[
           1-C_{\pp,\sk}(y,\sigma)\le\frac{1-p}{1-t}+2^{-\lambda}.
\]
Since $1-t\ge c-t$ is at least inverse polynomial, negligible original rejection probability implies negligible rejection probability for the classical proof.

For general $s$ and $p\ge s$, we can approach the limiting value $(p-s)/(1-s)$ as closely as any inverse polynomial. Fix a positive integer $d$ and let $\epsilon=\lambda^{-d}$. Choose $t=s+g$ with
\[
              g=\min\{(c-s)/2,(1-s)\epsilon/4\}.
\]
This choice is independent of $p$ and ensures that both $t-s$ and $c-t$ are at least inverse polynomial. Since $1-p\le1-s$ and $1-t\ge (1-s)/2$, we have
\[
          \frac{p-s}{1-s}-\frac{p-t}{1-t}
          =\frac{(1-p)(t-s)}{(1-s)(1-t)}
          \le\frac{2g}{1-s}\le\frac{\epsilon}{2}.
\]
For all sufficiently large $\lambda$, the term $2^{-\lambda}$ is at most $\epsilon/2$. It follows that
\begin{equation}\label{eq:forgivenp}
                    C_{\pp,\sk}(y,\sigma)\ge\frac{p-s}{1-s}-\epsilon .
\end{equation}
The accuracy $\epsilon$ controls the choice of cutoff for the honest prover. The probability that a cheating prover succeeds on a NO instance is bounded separately by $2^{-\lambda}$ in Theorem~\ref{thm:main}.

\begin{corollary}[Decision LWE]\label{cor:mainlwe}
The conclusions of Theorem~\ref{thm:main} hold under either of the following assumptions.
\begin{enumerate}
\item The decision LWE distributions of Section~\ref{sec:lwe} are subexponentially indistinguishable in the sense of Definition~\ref{def:weak} for dimensions $n$ that are powers of two, modulus $n^{32}$, $\lceil9n/8\rceil$ samples and discrete Gaussian errors of width $n$.
\item The decision LWE assumption of Datta, Shmueli and Solomon~\cite[Assumption~3.6]{DSS26} holds.
\end{enumerate}
\end{corollary}

Section~\ref{sec:lwe} proves the first part by verifying Assumption~\ref{ass:weak} for noisy inner products. The second part follows by restricting the LWE samples of Datta, Shmueli and Solomon to the number required in the first part. Section~\ref{sec:switch} gives a second proof under their assumption, using their programmable preparation protocol directly.

\section{Programmable preparation and composition}\label{sec:interfaces}

We separate the verification protocol from the cryptographic constructions that implement it. The verifier derives a private string of instructions for each statement from a single key. These instructions specify how the prover should prepare the qubits used in a history check. A complication is that the basis of a later qubit may depend on the outcomes of earlier operations. We therefore need to specify which information about an earlier preparation can be included in the program for a later one, and how the security proof can change this information once it has been copied.

\subsection{Private instructions and the local decoder}

The first primitive assigns a string of private instructions, called a \emph{tape}, to each label. Puncturing the key at one label lets the reduction replace its tape by an independent uniform string while retaining the ability to compute every other tape.

\begin{definition}[Puncturable tapes]\label{def:tape}
For polynomially bounded label and tape lengths $b$ and $w$, a randomized classical algorithm generates a key $a$ for a function $T_a\colon\{0,1\}^b\to\{0,1\}^w$. Given $a$ and a label $y^*$, a puncturing algorithm produces a key $a^*$ that includes $y^*$ and all public parameters. Key generation and puncturing run in classical polynomial time, and both keys admit deterministic classical polynomial-time evaluation on their respective domains. We require the following properties.
\begin{enumerate}
\item \emph{Correctness away from the puncture.} For every pair $(a,a^*)$ in the support of key generation and puncturing, $T_{a^*}(y)=T_a(y)$ simultaneously for all $y\ne y^*$.
\item \emph{Pseudorandomness at the puncture.} For every $y^*$ fixed independently of the fresh keys and every allowed quantum test $\mathcal D$,
\[
 \left|\Pr[\mathcal D(a^*,T_a(y^*))=1]-\Pr[\mathcal D(a^*,U_w)=1]\right|
 \le \xi_{\rm p},
\]
where $U_w$ is an independent uniform $w$-bit string. In each experiment the probability includes key generation, the choice of public parameters and puncturing.
\end{enumerate}
\end{definition}

The second primitive is \emph{programmable oblivious state preparation with decoder switching}. We refer to one instance of it as a \emph{helper}. An address $x$ describes the context in which the prover invokes a helper. It can include the statement label and records of earlier operations. A private Boolean program $f$ specifies the measurement basis at this address. We call the bit $b=f(x)$ the \emph{mode}, with $b=0$ denoting the computational basis and $b=1$ the Hadamard basis.

The prover uses a public key to obtain a qubit and a classical reply. The verifier predicts the result of measuring the qubit in the prescribed basis. For use in a later program we separate the computation of this prediction into three parts. A public computation reduces the key and address to a short string called the \emph{cache}. A private computation reconstructs the mode from the instructions and earlier decoded bits. Finally, a \emph{local decoder} uses the cache, the mode and a compact private record to predict the measurement outcome from the reply.

\begin{definition}[Programmable OSP with decoder switching]\label{def:prep}
Fix a public padded circuit layout for a private Boolean program $f$ on classical addresses. The primitive consists of four efficient algorithms.
\begin{itemize}
\item The randomized classical algorithm $\setup(f)$ uses fresh coins to generate a public key $P$ and a compact private record $d$.
\item The public quantum algorithm $\prep(P,x)$ takes no quantum input and returns a classical reply $r$ together with a single qubit.
\item The public deterministic classical algorithm $\cache(P,x)$ computes a cache $z$.
\item The deterministic classical decoder returns the bit
\[
             e=\ospdec(d,z,b,r),\qquad b=f(x).
\]
The mode is supplied separately from the record $d$. All fields have fixed padded lengths, and the decoder is defined on every reply of the prescribed length.
\end{itemize}

We require three properties.
\begin{enumerate}
\item \emph{Prediction.} For every key pair $(P,d)$ in the support of setup and each fixed address $x$, let $\sigma_r$ denote the state of the output qubit conditioned on the honest reply $r$. With $e$ computed from that reply as above,
\[
  \mathbb E_r\big[1-\langle e|H^b\sigma_r H^b|e\rangle\big]\le\nu ,
\]
where $H$ denotes the Hadamard gate. The expression on the left is the probability that measuring the prepared qubit in the prescribed basis gives a bit different from the prediction $e$. The expectation is only over a fresh execution of the preparation algorithm at $x$.

\item \emph{Comparison of programs.} Let $f_0,f_1$ be two programs with the same padded layout that agree on a set $U$ of \emph{permitted} addresses. Before setup, fix efficient circuits that decide membership in $U$ and compute the common mode on $U$. Auxiliary data for the comparison must be independent of the fresh setup coins.

There is a sequence $\mathcal L_0,\ldots,\mathcal L_m$ of efficiently samplable distributions on pairs $(P,d)$, with $m$ polynomially bounded. Its endpoints are the distributions of $\setup(f_0)$ and $\setup(f_1)$, respectively. Each pair of consecutive distributions satisfies one of the following conditions.
\begin{enumerate}
\item \emph{Computational or statistical comparison.} For every allowed test $\mathcal D$, including tests with the fixed auxiliary data, the distinguishing advantage is at most $\xi_i$, meaning that
\[
 \left|\Pr_{\mathcal L_{i-1}}[\mathcal D(P,d)=1]
       -\Pr_{\mathcal L_i}[\mathcal D(P,d)=1]\right|\le \xi_i .
\]
Here the test receives the entire pair, including the private record used at this step. In particular, the test can generate later keys with this record embedded in their programs.
\item \emph{Decoder switching.} There is an efficient joint sampler for $(P,d^-,d^+)$ with marginals $(P,d^-)\sim\mathcal L_{i-1}$ and $(P,d^+)\sim\mathcal L_i$. For every triple in its support, the two decoders agree simultaneously for every $x\in U$ and every reply $r$. Specifically, setting $z=\cache(P,x)$ and $b=f_0(x)=f_1(x)$ gives
\[
            \ospdec(d^-,z,b,r)=\ospdec(d^+,z,b,r).
\]
Equality is required even on replies that have zero probability under honest preparation. We impose no equality requirement in the opposite mode.
\end{enumerate}
The sum of the bounds $\xi_i$ over comparisons of the first kind is at most $\xi$. There are at most $d_{\rm sw}$ decoder switches, where $d_{\rm sw}$ is a constant independent of the layout and the requested precision.

\item \emph{Compact local decoding.} The lengths of the reply, cache and record, and the cost of evaluating the decoder, are bounded by polynomials in the local parameters alone. These bounds are independent of the size of $f$ and the length of $x$, whereas the public evaluation may depend on both. All intermediate distributions use the same public cache algorithm and the same padded field lengths. A single padded circuit implements every intermediate decoder, with a field specifying which decoder to use.
\end{enumerate}
\end{definition}

\paragraph{The role of the two comparisons.}
Suppose a second program computes its mode from a reply to the first helper. Its description includes the first private record $d_1$. A reduction that generates the second key has to write the bits of $d_1$ into this description. Even an oracle that answers every permitted query to the first decoder need not provide these bits.

In a comparison of the first kind, the test receives the active record $d_1$ together with the first public key $P_1$. It can therefore generate the public key $P_2$ of the second helper and run the prover on $(P_1,P_2)$. The record remains private throughout this execution. The distinguishing bound applies to this entire computation.

In a decoder switch the two records may be distinguishable as strings. The coupling guarantees that they yield the same bit for every reply in the common mode at every permitted address. Consider the two versions of the second program obtained by embedding one or the other record. Whenever the second program invokes the first decoder only at permitted addresses and in the common mode, both versions compute the same bit. We can now apply the comparison property to the \emph{second} helper to bound the effect on the distribution of $P_2$. This reasoning relies on pointwise equality even for fabricated replies, since a dishonest prover may supply arbitrary strings. Section~\ref{sec:replay} specifies how the verifier recomputes caches from the public keys and proves the corresponding statement for any number of later programs.

\subsection{Precision and composition}

For every polynomially bounded positive integer $p$, we require polynomial choices of the parameters for which $\nu,\xi,\xi_{\mathrm p}\le 2^{-p}$ for each polynomial bound on circuit size and all sufficiently large $\lambda$. We first fix the logical layout of the protocol and the precision $p$. We then choose the local lengths for the two primitives. The polynomial exponents controlling these lengths must be independent of the degree of the polynomial bounding the size of a padded program. This order matters because a later program can contain a record for every helper on which it depends. The compactness requirement lets us bound the sizes of all these records before determining the sizes of the programs that contain them.

\begin{theorem}[Composition]\label{thm:compiler}
Suppose the primitives of Definitions~\ref{def:tape} and~\ref{def:prep} are available at the precisions specified above. For every $\mathsf{QMA}$ verifier family and cutoff of Section~\ref{sec:claim}, there is a reusable non-interactive protocol for classical verification satisfying both bounds in Theorem~\ref{thm:main}. The honest prover uses one copy of the supplied witness. The only cryptographic ingredients of the protocol and its security proof are the algorithms and comparisons in these two definitions.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:main} assuming Theorem~\ref{thm:compiler}]
Under Assumption~\ref{ass:weak}, Lemma~\ref{lem:tape} gives puncturable tapes and Lemma~\ref{lem:prep} gives programmable OSP with decoder switching. We use independent coins to generate their keys. The choices in Section~\ref{sec:restore} fix the required precision from the logical layout before we choose the local cryptographic dimensions. Theorem~\ref{thm:compiler} therefore applies.
\end{proof}

We devote the next two parts of the paper to the proof of Theorem~\ref{thm:compiler}. Sections~\ref{sec:history}--\ref{sec:protocol} construct the protocol and prove completeness for every supported setup. Sections~\ref{sec:replay}--\ref{sec:restore} prove soundness, first for a fixed false statement with its verification bit suppressed and then for an adaptively chosen statement with access to the full verification oracle.

\clearpage
\part{Verification with a single witness}
\section{From a verification circuit to history checks}\label{sec:history}

The prover will prepare a single history state and subject it to a sequence of checks. We design the checks to meet two requirements. First, when the supplied state is supported on eigenvalues of $A_y$ at least $t$, each check should disturb its history by at most an exponentially small amount. This allows the prover to perform all the checks on the same state. Second, the verifier should be able to specify each check by a product basis and a list of polynomial equations of constant degree in the measurement outcomes. This restriction will allow us to keep the choice of check private.

We begin by amplifying the original verifier in place. We then compile the amplified verifier into gates with product eigenbases and construct the history checks from these gates.

\subsection{Filtering the supplied state}

The prover may receive a superposition of witnesses with different acceptance probabilities. We therefore analyze amplification on each eigenspace of the acceptance effect $A_y$. This is also the property we will need when we apply the filter separately to several witness registers in Theorem~\ref{thm:kc}.

\begin{lemma}[In-place spectral filter]\label{lem:filter}
Let $0\le s<t\le1$ have inverse-polynomial separation and let $0<\epsilon<1/2$ have polynomially bounded $\log(1/\epsilon)$. For efficiently specified parameters there is a uniform unitary verification circuit with initialized work qubits and the same witness register as $U_y$. Its acceptance effect is $f(A_y)$, where $0\le f\le1$, $f(a)\le\epsilon$ on $[0,s]$ and $f(a)\ge1-\epsilon$ on $[t,1]$. It makes
\[
              O\!\left(\frac{\log(1/\epsilon)}{t-s}\right)
\]
controlled calls to $U_y$ or its inverse. All its other operations can be chosen without knowing the matrix entries of $U_y$.
\end{lemma}
\begin{proof}
We use the phase estimation method of Nagaj, Wocjan and Zhang~\cite{NWZ09}. Let $P=J_{\rm in}J_{\rm in}^\dagger$ project onto inputs with the work qubits initialized, and let $Q=U_y^\dagger P_{\rm out}U_y$ project onto the accepting subspace before the circuit is run. We estimate the phase of the product of reflections $W=(2P-I)(2Q-I)$.

\hd{Invariant subspaces}
If $v=J_{\rm in}\ket{\psi}$ for a unit eigenvector $\ket{\psi}$ of $A_y$ of eigenvalue $a$, then $PQv=av$ and $\norm{Qv}^2=a$. For $0<a<1$ put
\[
           w=\frac{Qv-av}{\sqrt{a(1-a)}}.
\]
Then $w$ is a unit vector in the kernel of $P$. The relation $Q^2=Q$ implies that the plane spanned by $v,w$ is invariant under both projectors. In the ordered basis $(v,w)$ their matrices are
\[
  P=\begin{pmatrix}1&0\\0&0\end{pmatrix},\qquad
  Q=\begin{pmatrix}a&\sqrt{a(1-a)}\\\sqrt{a(1-a)}&1-a\end{pmatrix}.
\]
Orthogonal eigenvectors give orthogonal planes, since all cross inner products reduce to $\langle v,v'\rangle$ and $\langle v,Qv'\rangle=a'\langle v,v'\rangle$. On this plane $W$ has eigenphases $\phi=\pm2\arccos\sqrt a$. At $a=0$ and $a=1$ the line spanned by $v$ is already invariant, with phase $\pi$ and $0$, respectively. In every case $a=(1+\cos\phi)/2$.

The reflection $2P-I$ only requires a test of whether the work register is zero. We implement $2Q-I$ by applying $U_y$, reflecting about the accepting subspace of the decision qubit and applying $U_y^\dagger$. Each controlled application of $W$ therefore requires only a constant number of controlled calls to the verifier and its inverse.

\hd{Accuracy of one estimate}
Let $D$ be a power of two. On an eigenstate of $W$ with phase $\phi$, we prepare a uniform superposition of clock values $j\in\{0,\ldots,D-1\}$, apply $W^j$ controlled by the clock and take the inverse Fourier transform of the clock. The amplitude of clock value $z$ is
\[
       D^{-1}\sum_{j=0}^{D-1}\exp\!\big(2\pi i j(\phi/(2\pi)-z/D)\big).
\]
Let $r$ be the distance from $z$ to $D\phi/(2\pi)$ on the circle of circumference $D$. For $r>0$, the geometric sum and the bound $\sin(\pi r/D)\ge 2r/D$ give an upper bound of $1/(4r^2)$ on the squared modulus. At most two clock values have distance in $[j,j+1)$ for each integer $j$. Hence the probability of distance at least eight is at most $\sum_{j\ge8}2/(4j^2)<1/4$. At smaller distances, $(1+\cos(2\pi z/D))/2$ approximates $a$ to within $8\pi/D$.

We choose a dyadic $\Delta$ with $(t-s)/4\le\Delta\le t-s$. To do so, we refine rational enclosures of $t-s$ until a positive lower endpoint is at least half the upper endpoint, then round the lower endpoint down to a power of two. The promised gap ensures that polynomial precision suffices. Let $D$ be the least power of two at least $256/\Delta$. We approximate the grid values $(1+\cos(2\pi z/D))/2$ and the midpoint $(s+t)/2$ to within $\Delta/8$ each, using the same approximation for $z$ and $-z$ modulo $D$. The comparison bit is one when the approximate grid value is at least the approximate midpoint. On the event $r<8$, the total error is at most $3\Delta/8$. Since $a\le s$ and $a\ge t$ each place $a$ at distance at least $\Delta/2$ from the midpoint, this comparison errs with probability at most $1/4$ in either case.

\hd{Repetition on one witness}
On a phase eigenstate, each run leaves the eigenstate unchanged and uses a fresh clock. Thus the comparison bits have a product distribution if measured. We keep all work registers and compute the majority reversibly, so the circuit requires no intermediate measurements. For an odd number $r_0$ of runs, Hoeffding's inequality~\cite{Hoe63} bounds the error by $\exp(-r_0/8)$ whenever $a\le s$ or $a\ge t$.

The two phase signs give identical decision probabilities by the symmetry of the comparison table. Moreover, the invariant subspaces remain orthogonal throughout the computation, so no cross terms contribute to the final acceptance probability. The induced effect on the original witness register is consequently $f(A_y)$ for a function $f$ with the claimed bounds, provided we take $r_0$ to be the smallest odd integer at least $8\ln(1/\epsilon)$.

A controlled power indexed by the clock uses at most $D-1$ walk steps by the binary expansion of the index. The inverse transform on the dyadic clock is a product of Hadamards, controlled phase rotations and a wire reversal. Its angles and the rational comparison table are efficiently computable. The total cost follows from $D=O(1/(t-s))$. 
\end{proof}

\subsection{A real gate set with product eigenbases}

The propagation check for a gate will measure the gate's eigenvalue. To make this possible in a product basis, we compile the filter into real involutions whose eigenvalues are simple functions of the local measurement outcomes. We allow the prover to supply one supplementary qubit with the witness. All other new wires are work qubits whose initialization will be checked.

\begin{lemma}[Compiling the verifier]\label{lem:real-compiler}
Set $\epsilon_{\rm amp}=2^{-12\lambda}$. There is a uniform real circuit of polynomial size such that every gate is an involution diagonal in a product of $X$ and $Z$ bases. Its eigenvalue is $(-1)^e$ for a polynomial $e$ of degree at most three in the outcome bits. For a fixed efficiently preparable supplementary qubit, the circuit accepts every unit vector of $\operatorname{im}\Pi_y$ with probability at least $1-\epsilon_{\rm amp}$. On a NO instance it accepts every initialized input with probability at most $1/2$, allowing an arbitrary joint state of the supplementary qubit and the witness.
\end{lemma}
\begin{proof}
We apply Lemma~\ref{lem:filter} with error $\epsilon_{\rm amp}/4$ and decompose the resulting circuit into efficiently specified gates of constant arity.

\hd{A real simulation}
We replace each complex gate $D+iE$, where $D$ and $E$ are real, by the real orthogonal gate $D\otimes I+E\otimes XZ$. All replacements use the same supplementary qubit. The vector $(\ket0-i\ket1)/\sqrt2$ is a $+i$ eigenvector of $XZ$. When the honest prover supplies this state, the real circuit implements the original circuit on the other wires. On the orthogonal line $XZ$ acts by $-i$, so the circuit implements the complex conjugate. The work input and decision projector are real. If the original effect is $D_0$, the two diagonal blocks of the new effect in this basis of the supplementary qubit are $D_0$ and $\overline{D_0}$, and the off-diagonal blocks vanish. Both blocks have the same norm. Thus the original soundness bound holds even when the supplementary qubit is entangled with the witness. We can therefore leave this qubit unconstrained in the initialization test.

\hd{Synthesis of the real gates}
We use the real case of~\cite[Lemma~3.2]{DSS26} together with oblivious amplitude amplification~\cite{BCCKS15}. An alternative is the rotation construction of~\cite[Section~5.2]{CakS}. We give the details to specify which auxiliary wires must be initialized and how the approximation errors accumulate.

For a real orthogonal gate $U$ on $a'$ wires, expand $U=\sum_P u_P P$ in the orthogonal basis of real matrices $P=X^pZ^q$. Here $u_P=2^{-a'}\tr(P^\T U)$ has absolute value at most one. Choose a constant $j$ with $z=\sin(\pi/(2\cdot3^j))\le 4^{-a'}/2$. We assign $P,-P$ the respective weights $\max\{zu_P,0\},\max\{-zu_P,0\}$ and divide the leftover weight equally between $I,-I$. Their weighted average is $zU$.

We partition the unit interval according to these weights and approximate the cumulative sums by multiples of $2^{-b'}$ to within $O(2^{-b'})$. Clipping the approximations to $[0,1]$, taking running maxima and setting the final endpoint to one preserves this error bound. The resulting dyadic intervals specify a circuit $V_0$. It applies Hadamards on $b'$ fresh address wires, applies the signed matrix specified by the address, and applies Hadamards to the address wires again. Reversible comparisons compute and erase the flags that select each interval. A $Z$ gate on a flag supplies a conditional sign, and controlled bit flips and $\CZ$ implement the controlled Paulis.

With $\iota$ adjoining zero address wires, this circuit $V_0$ satisfies $\|\iota^\T V_0\iota-zU\|_{\op}=O(2^{-b'})$ because the number of intervals is constant.

To increase the amplitude on the zero address, define
\[
 R_0=I-2\iota\iota^\T,\qquad V_{i+1}=-V_iR_0V_i^\T R_0V_i .
\]
The reflection $R_0$ is a sign change conditioned on a zero address, and $XZXZ$ implements the global minus sign. Expanding the recurrence shows that the zero-address block $B=\iota^\T V_i\iota$ is mapped to $3B-4BB^\T B$. In particular, $\sin(\theta)U$ is mapped to $\sin(3\theta)U$. For two contractions $B,C$, telescoping the three factors gives $\|BB^\T B-CC^\T C\|_{\op}\le3\|B-C\|_{\op}$, so this map is $15$-Lipschitz. Our choice of $z$ now gives $\|\iota^\T V_j\iota-U\|_{\op}=O(15^j2^{-b'})$.

For any unit vector $v$, orthogonality of $V_j$ and $U$ gives
\[
 \norm{V_j\iota v-\iota Uv}^2
 =2-2\operatorname{Re}\langle Uv,\iota^\T V_j\iota v\rangle
 \le 2\|\iota^\T V_j\iota-U\|_{\op}.
\]
Since $j$ is constant, $b'=O(1+\log(1/\epsilon))$ suffices for isometry error $\epsilon$, also in the presence of a reference system. Each gate receives fresh address wires, initialized by the history input test. Only the scratch wires used for the reversible comparisons must return exactly to zero.

\hd{Product eigenbases}
We eliminate single-qubit Hadamards using the identity
\[
 H\otimes H=\mathsf{SWAP}\,\CZ\,G_{XX}\,\CZ,\qquad
 G_{XX}=(H\otimes H)\CZ(H\otimes H).
\]
Indeed the amplitude from $ab$ to $cd$ on the right is $(-1)^{ab+(a+d)(b+c)+cd}/2=(-1)^{ac+bd}/2$. We pair each Hadamard with a Hadamard on an otherwise unused wire whose final value is ignored. We decompose the swap into three controlled bit flips. The gate $G_{XX}$ has an $X,X$ eigenbasis, and $\CZ$ has a $Z,Z$ eigenbasis. A controlled flip with at most two controls uses $Z$ on its controls and $X$ on the target. The sign exponent of every gate is therefore a polynomial of degree at most three in product-basis outcomes. Unused wires can always be read in $Z$.

\hd{Total error}
We choose the approximation precisions so that the sum of the isometry errors on initialized inputs is less than $\epsilon_{\rm amp}/8$. We include the same Hadamards on the unused partner wires in the ideal comparison circuit. Since every address register is still zero at first use, telescoping the gate replacements bounds the difference between the final state vectors by the sum of the isometry errors. The corresponding decision probabilities differ by at most twice this sum. The compiled circuit therefore accepts every unit vector in the original high subspace together with the designated supplementary qubit with probability at least $1-\epsilon_{\rm amp}$. On NO labels its acceptance is at most $1/2$ on every initialized input. The padding lengths are public and uniform within the circuit bounds. The classical algorithm for the label supplies the padded gate list, including identity gates, of length $T=B-1$ for a power of two $B\ge2$.

\end{proof}

\subsection{History checks of degree at most five}

We use Kitaev's circuit history construction~\cite{Kitaev02}. Ma and Natarajan~\cite{MN26} study the power of measurements in two bases for $\mathsf{QMA}$. Here we also need to control the degree of each equation that the verifier evaluates on the measurement outcomes. We describe the equations and derive a gap bound for the resulting distribution of checks.

Write $G_j$ for gate $j$ and $U_j=G_j\cdots G_1$, with $U_0=I$. Let $\ket{\mathrm{init}_y(\psi)}$ denote the original witness together with the designated supplementary qubit and the initialized work registers. The corresponding history state is the image of $\ket\psi$ under the isometry
\[
 J_y\ket{\psi}=B^{-1/2}\sum_{j=0}^{T}\ket{1^j0^{T-j}}U_j\ket{\mathrm{init}_y(\psi)}.
\]
To prepare the history, the prover starts with a uniform binary clock using $\log_2 B$ Hadamards and applies gate $G_i$ controlled by the clock being at least $i$, in increasing order. It then computes the unary encoding reversibly and erases the old clock by inverse decoding. We write $m$ for the total number of clock and data wires. The gates are real involutions with product $X/Z$ eigenbases. In these bases the eigenvalue of $G_j$ is $(-1)^{e_j(z)}$ with $\deg e_j\le3$. The following $B$ checks have pass projectors $P_j$.

\begin{itemize}
\item \emph{Boundary and clock check.} Check zero measures every wire in the $Z$ basis. If $c_i$ is the outcome on clock wire $i$, we require $(1+c_i)c_{i+1}=0$ for $1\le i<T$. These equations exclude every occurrence of $01$. For each prescribed work bit of value $b$ with outcome $z$, we require $(1+c_1)(z+b)=0$. For the decision bit with outcome $z_{\rm out}$, we require $c_T(1+z_{\rm out})=0$. On a legal clock these last two tests apply at times zero and $T$, respectively.
\item \emph{Propagation checks.} For $1\le j\le T$, check $j$ measures clock wire $j$ in $X$, the other clock wires in $Z$ and the data in the eigenbasis of $G_j$. With sentinels $c_0=1,c_{T+1}=0$ and central outcome $z_j$, it requires
\[
                 c_{j-1}(1+c_{j+1})(z_j+e_j(z_{\rm data}))=0 .
\]
\end{itemize}

\begin{lemma}[History gap and honest rejection]\label{lem:history}
For NO inputs the explicit operator $\HH=B^{-1}\sum_j(I-P_j)$ satisfies $\HH\succeq 2gI$ for $g=1/(64B^3)$. For every unit vector in the high subspace, each $P_j$ changes its history vector in norm by at most $\sqrt{\epsilon_{\rm amp}/B}$.
\end{lemma}
\begin{proof}
We call a clock word legal if it has the form $1^i0^{T-i}$. Among legal words the condition $c_{j-1}=1$, $c_{j+1}=0$ holds exactly at times $j-1$ and $j$. The sign check measures the $+1$ space of $X_j\otimes G_j$ there. Thus the legal subspace is invariant, and by Hermiticity so is its complement. Every vector in the complement fails check zero with certainty, so its energy per unit squared norm is at least $1/B$. It remains to bound the energy on the legal subspace.

Write a vector in this subspace as $\sum_j\ket{1^j0^{T-j}}U_jv_j$. Let $P$ denote the projector enforcing the compiled initialization, with no constraint on the witness or the supplementary qubit, and $Q=U_T^\dagger P_{\rm out}U_T$. For an enabled edge, the rejection projector on the two adjacent clock words, tensored with the data, is
\[
 \frac12\begin{pmatrix}I&-G_j\\-G_j&I\end{pmatrix}.
\]
Its quadratic form on $(U_{j-1}v_{j-1},U_jv_j)$ is $\|v_{j-1}-v_j\|^2/2$ by the identity $G_j U_{j-1}=U_j$. The energy multiplied by $B$ is
\[
   E=\norm{(I-P)v_0}^2+\norm{(I-Q)v_T}^2+
                   \tfrac12\sum_{j=1}^T\norm{v_j-v_{j-1}}^2 .
\]
Indeed the two boundary events in check zero occur on different clock words. The input and output failures are therefore orthogonal, even though they are tested in the same check.

Small energy forces all the vectors $v_j$ to be close to the same initialized vector $w=Pv_0$. Indeed, by the triangle inequality and weighted Cauchy--Schwarz,
\[
 \norm{v_j-w}\le \norm{(I-P)v_0}+\sum_{i=1}^j\norm{v_i-v_{i-1}}
 \le\sqrt{(1+2j)E}\le\sqrt{2BE}.
\] On a NO instance the soundness bound gives $\norm{(I-Q)w}\ge\norm w/\sqrt2$. Comparing with $v_T$ gives $\norm w\le\sqrt2(\sqrt E+\sqrt{2BE})$. Consequently
\[
 \sum_{j=0}^{T}\norm{v_j}^2
   \le B\big(\sqrt{2E}+(2+\sqrt2)\sqrt{BE}\big)^2
   \le 32B^2 E .
\]
Dividing the energy by $B$ proves the stated gap. On an honest history of an input in $\operatorname{im}\Pi_y$ the transported vectors are constant, initialized and of norm $1/\sqrt B$. Only the last-time test can fail. Its rejection is at most $\epsilon_{\rm amp}/B$, proving the norm estimate.

\end{proof}

\hd{Representing the rejection projectors}
The soundness proof in Section~\ref{sec:energy} uses a signed sum representation of each entry of $\HH$. Let $F$ be the set of wires measured in $X$. For computational words $x,x'$ the matrix entry of the rejection projector is zero unless they agree outside $F$. If they agree it equals
\[
 2^{-|F|}\sum_{z_F\in\F^{|F|}}
       (-1)^{(x_F+x'_F)\cdot z_F}\,
       \id_{\text{check fails on }(z_F,x_{\overline F})}.
\]
The summand has a polynomial-size Boolean description. Common dyadic denominators are obtained by summing over dummy bits. Adding $\log_2 B$ bits for the check index gives the signed representation of $\HH$ used there.

The unary clock lets each propagation equation depend on only two neighboring clock bits in addition to the measurement outcomes for the central wire and the gate. Thus each equation has degree at most five. The secret affine substitution in the next section preserves this bound. We keep the equations separate throughout the protocol, since multiplying their indicators could raise the degree.

\section{Coherent evaluation of a hidden history check}\label{sec:measure}

Fix a check $j$ and let $\theta\in\F^m$ specify its product basis, where zero denotes $Z$ and one denotes $X$. If the prover measured in this basis, the verifier could decide whether the check passed from a classical string. Such a measurement, however, would destroy the coherence between distinct passing outcomes. Subsequent checks may depend on this coherence.

Instead, the prover will compute a readout in superposition. A classical record $r$ will accompany the readout, and the verifier will use $r$ to determine which strings pass the check. In Lemma~\ref{lem:readout} we show that projecting onto these strings has exactly the effect of applying $P_j$ before computing the readout, once we account for a Pauli correction. Sections~\ref{sec:table} and~\ref{sec:phase} implement the projection and erase the readout.

We follow the forward and backward calculations of \c{C}akan~\cite{CakQ}. We work over $\F$ for bits, exponents of signs and coefficients of Boolean polynomials, using $x^2=x$ to obtain multilinear representatives. In describing an individual branch we suppress its global phase and keep track of the modulus of its amplitude.

\subsection{Preparing and reading a helper qubit}

Recall the programmable preparation of Definition~\ref{def:prep}. At a given classical address, the public preparation algorithm produces a reply and a qubit. The private program specifies a basis bit $b$ at this address, and the private decoder predicts a bit $s'$ from the reply, the basis and the public cache. Throughout the next three sections we fix a supported key and analyze the \emph{ideal} preparation. This procedure draws a reply from the honest distribution and returns the qubit $H^b\ket{s'}$, where $H$ is the Hadamard gate. Each call uses fresh coins. Lemma~\ref{lem:ideal-distance} bounds the total error from this idealization.

A Bell measurement lets the prover measure a signal in the private basis without receiving a description of that basis. Write $(d_Z,d_X)$ for the two bits reporting eigenvalues $(-1)^{d_Z},(-1)^{d_X}$ of $Z\otimes Z,X\otimes X$. The verifier decodes $\mu=s'+d_Z$ for $b=0$ and $\mu=s'+d_X$ for $b=1$. Put $\ket{\eta}=H^b\ket{s'}$. The effect induced on the signal by a fixed Bell result is
\begin{align*}
 &\langle\eta|\tfrac14(I+(-1)^{d_Z}Z\otimes Z)
             (I+(-1)^{d_X}X\otimes X)\ket{\eta}_{\rm helper}\\
 &\hspace{25mm}=\tfrac14(I+(-1)^\mu H^b ZH^b)
 =\tfrac12 H^b\ket{\mu}\!\langle\mu|H^b ,
\end{align*}
where the partial matrix element is taken on the helper wire. Indeed, $ZX$ has zero expectation on the helper, and of $X,Z$ only the observable in basis $b$ has nonzero expectation. Each decoded value $\mu$ therefore gives two equally likely Bell outcomes. After discarding the measured wires, the branch acts on the signal by the bra $2^{-1/2}\langle\mu|H^b$, up to a phase determined by the classical record. This identity also determines the subnormalized state of any reference entangled with the signal. In particular, the unused Bell bit is uniform and independent of both the decoded measurement and the reference.

\subsection{A hidden cubic gate}

The next circuit applies a controlled-controlled-$Z$ gate according to a private bit $\sigma$. Its classical record will specify a Pauli correction to the verifier. Since this correction is diagonal, the prover can perform an entire sequence of such gates before the verifier accounts for any of the corrections.

\begin{lemma}[Hidden cubic gate]\label{lem:cubic-gate}
Suppose six ideal helpers use basis $\sigma\in\F$ for the first three calls and $1-\sigma$ for the last three. There is a public circuit whose twelve-bit Bell record is uniform conditional on the six replies. For each record, the corresponding branch operator is $2^{-6}Z^e\CCZ^\sigma$ up to a global phase, where the verifier can compute $e$ from the bases, predictions and record. This identity holds with any reference register.
\end{lemma}
\begin{proof}
On a computational basis input $v=(v_1,v_2,v_3)$, the prover keeps $v$ in place and prepares two additional three-qubit registers in the state
\[
 2^{-3/2}\sum_{z\in\F^3}(-1)^{v\cdot\chi(z)}\ket{z}\ket{z+v},
 \qquad \chi(z)=(z_2z_3,z_1z_3,z_1z_2).
\]
This preparation uses Hadamards, controlled bit flips and ordinary public cubic phases. The prover makes a Bell measurement on each new wire and its corresponding helper, in the order of the two registers. It reports all six preparation replies and all twelve Bell bits. The verifier arranges the six decoded bits into the standard and Hadamard triples $t_Z,t_X$.

When $\sigma=0$ the standard outcomes fix $z=t_Z$, and when $\sigma=1$ they fix $z+v=t_Z$. Thus $z=t_Z+\sigma v$ and the register measured in the Hadamard basis contains $t_Z+v$ in either case. The phase exponent of the amplitude is
\[
 v\cdot\chi(t_Z+\sigma v)+t_X\cdot(t_Z+v)
 =\sigma v_1v_2v_3 + (\chi(t_Z)+t_X)\cdot v+t_X\cdot t_Z.
\]
For $\sigma=1$, expanding $v\cdot\chi(t_Z+v)$ gives each term with two factors from $v$ twice and the cubic term three times. For $\sigma=0$ the identity follows directly. The initial amplitude has modulus $2^{-3/2}$, and the three Hadamard inner products together contribute a further factor of $2^{-3/2}$. The six unused Bell bits contribute a further factor of $2^{-3}$. The modulus of the total amplitude is therefore $2^{-6}$, independently of $v$. Thus the twelve raw bits are jointly uniform given the helper replies, and the conditional gate, up to overall phase, is $Z^e\CCZ^\sigma$ with
\[
                            e=t_X+\chi(t_Z).
\]
The calculation on computational basis inputs gives the branch operator on every input by linearity, including on a subsystem of a larger state.

\end{proof}

\subsection{The forward isometry}

We now specify the phase polynomial for the check and then describe how the prover evaluates a masked version of it. We use the same public set of wires for every basis $\theta$. The variables $u\in\F^m$ index the incoming data, including the clock. In addition, we use a string $x$ of length $a=\max\{m,3L+1\}$, a spare bit $x_0$, and a string $z_c$ of $k$ calibration bits. The parameter $L$ bounds the number of bits needed in the signed representations of Section~\ref{sec:energy}.

For any bit string $v$, let $\operatorname{mon}(v)$ list all linear and square-free quadratic monomials in a fixed public order. We introduce one label bit $\ell$ for each monomial of $(u,x,z_c)$. The string
\[
  w=(u,x_0,x,z_c,\ell)=(u,v)
\]
has length $N$, and $v$ now denotes all $N-m$ auxiliary wires. Write $\ell_R$ for the labels of the monomials supported on $z_c$. The prover prepares all the auxiliary wires in $\ket{+}^{\otimes(N-m)}$. The intended phase polynomial is
\[
 F(w)=\sum_{i:\theta_i=0}u_ix_i+\ell_R\cdot\operatorname{mon}(z_c).
\]
The first sum transfers each requested $Z$ outcome to a separate wire. The second term supplies consistency checks on the calibration bits. Only some of the available label bits occur in $F$. The soundness proof uses the remaining ones to compare measurements on a common set of wires.

\hd{Masking the phase}
The private instructions are deterministic functions of a block of bits. We describe their distribution for a uniform block. We sample an invertible affine map $w\mapsto\Phi w+b_0$ that fixes the data coordinates and an independent uniform linear mask $a_0\in\F^N$, with
\[
 \Phi=\begin{pmatrix} I&0\\ C_0&B_0\end{pmatrix},
 \qquad b_0=(0,b_v).
\]
The entries of $C_0,b_v$ are uniform. A uniform square binary matrix of order $d$ is invertible with probability $\prod_{i=1}^d(1-2^{-i})\ge1/4$, by exposing independent columns and using $\prod_{i=2}^d(1-2^{-i})\ge 1-\sum_{i=2}^d2^{-i}$. We sample $3(k+2)$ candidates for $B_0$ and use the first invertible one. If all attempts fail we use the identity map. This procedure consumes a fixed number of bits and changes the uniform affine distribution by statistical distance at most $(3/4)^{3(k+2)}\le 2^{-k-2}$.

\hd{Decomposition into cubic gates}
Let $A_1,\ldots,A_S$ enumerate the three-row binary matrices whose rows each have weight one or two, in a fixed public order, with repetitions of rows allowed. Thus $S=(N+\binom N2)^3$. The private instructions specify a uniformly random solution $(\sigma_j)_{j=1}^S$ of
\begin{equation}\label{eq:algdecomp}
  \sum_{j=1}^S \sigma_j\prod_{i=1}^3(A_jw)_i
    = F(\Phi w+b_0)+F(b_0)+a_0\cdot w .
\end{equation}
Both sides have zero constant term. Repeated singleton rows suffice to produce every multilinear monomial of degree one or two, and singleton rows also produce all cubic monomials. Equating their coefficients therefore gives a consistent linear system. Gaussian elimination with a fixed pivot rule and uniform free bits samples the required solution.

The prover processes all $S$ positions in the same order for every check. At position $j$ it computes $A_jw$ into three fresh wires, applies the circuit of Lemma~\ref{lem:cubic-gate} with hidden control $\sigma_j$, and uncomputes the three wires. The correction $Z^{e_j}$ contributes the sign $(-1)^{e_j\cdot A_jw}$ to basis word $w$. Let $r$ denote the forward record of preparation replies and Bell bits over all positions. Define
\[
     o(r)=a_0+\sum_{j=1}^S A_j^\T e_j,\qquad
     F'(w)=F(\Phi w+b_0).
\]
For a Boolean polynomial $G$, write $U_G\ket{w}=(-1)^{G(w)}\ket{w}$. Equation~\eqref{eq:algdecomp} shows that the conditional operation given $r$ is $Z^{o(r)}U_{F'}$ up to the global sign $(-1)^{F(b_0)}$ and the branch phases from Lemma~\ref{lem:cubic-gate}. The probability of $r$ is independent of the data. The prover now applies Hadamards on all $N$ wires and retains the resulting readout $h$ in superposition. The normalized isometry for this branch is
\[
 V_r\ket{\psi}=H^{\otimes N}Z^{o(r)}U_{F'}
       \big(\ket{\psi}\ket{+}^{\otimes(N-m)}\big).
\]

\subsection{The predicate on the readout}

At the beginning of a check, the physical state may differ from the logical history by a Pauli operator $D=X^pZ^q$ known to the verifier. We call $D$ the incoming frame. The next lemma identifies a predicate on $h$ that implements the check in this frame. In particular, the second identity describes the surviving quantum state, which is needed to continue the computation.

\begin{lemma}[Coherent readout]\label{lem:readout}
For fixed forward record $r$ of positive probability, there is a computational-basis projector $Q$ on the $N$ readout wires, described by simultaneous equations of degree at most five in $h$. It satisfies
\[
 V_r^\dagger QV_r=DP_jD^\dagger,\qquad QV_r=V_rDP_jD^\dagger .
\]
The equations are computable in classical polynomial time from the history check, the frame, the forward instructions and the decoded record.
\end{lemma}
\begin{proof}
For a basis string $h$ the verifier computes
\[
        \widehat w=\Phi^{-\T}(h+o(r))
             =(\widehat u,\widehat x_0,\widehat x,\widehat z_c,\widehat\ell).
\]
To see what this decodes, let $\psi_u$ be the possibly vector-valued amplitude at $u$ before this check. Up to a common normalization the Fourier amplitude at $h$ equals
\[
 \sum_w(-1)^{(h+o(r))\cdot w+F(\Phi w+b_0)}\psi_u
 =(-1)^{\widehat w\cdot b_0}
   \sum_{w'}(-1)^{\widehat w\cdot w'+F(w')}\psi_{u'} .
\]
Indeed $w'=\Phi w+b_0$ preserves the data coordinate. The scalar sign disappears on measurement, so the decoded readout and any reference have the law of the intended cubic measurement.

In the unmasked calculation, consider first the Hadamards on the labels $\ell_R$. For each $z_c$ their values become $\operatorname{mon}(z_c)$, so the check $\widehat\ell_{ij}=\widehat\ell_i\widehat\ell_j$ for all calibration pairs $i<j$ succeeds with certainty. For $\theta_i=0$, the phase $(-1)^{u_ix_i}$ changes the auxiliary $\ket+$ to $Z^{u_i}\ket+$. Its Hadamard readout is $u_i$, so the verifier uses $\widehat x_i$. The corresponding data outcome is ignored. For $\theta_i=1$, the verifier uses $\widehat u_i$, the direct Hadamard outcome. These rules describe the measurement statistics, including the joint law with a reference. The prover itself performs no measurement of $h$.

To account for $D$, the verifier subtracts $p_i$ from each standard outcome and $q_i$ from each Hadamard outcome. It evaluates the equations of check $j$ on the corrected string and imposes the calibration equalities. Let $Q$ be the projector diagonal in $h$ onto these passing strings. For every fixed forward record of positive probability we have
\begin{equation}\label{eq:algproj}
      V_r^\dagger Q V_r = D P_j D^\dagger,
      \qquad QV_r=V_r D P_j D^\dagger .
\end{equation}
The first identity follows from the measurement calculation on all inputs. For the second, put $P=DP_jD^\dagger$. Since $V_r$ is an isometry and $Q$ is a projector, the first identity gives
\[
 (QV_r-V_rP)^\dagger(QV_r-V_rP)=P-P^2=0 .
\]
Thus every branch of the projection on the readout has the required coherent action.

Finally, both $\widehat w$ and the corrected outcomes are affine in $h$. Each calibration equation has degree two, and each propagation equation multiplies a polynomial of degree at most three by two clock controls. Every equation in the list therefore has degree at most five, and its coefficients can be computed in polynomial time.
\end{proof}

\section{Testing the readout with a masked table of monomials}\label{sec:table}

At this point the prover holds a superposition of readouts $h$, and only the verifier knows the equations defining $Q$. We want the verifier to learn whether these equations hold while preserving the superposition of solutions. We first express the equations as linear constraints on a larger table and then describe how the prover can report masked entries of the table. The masks serve two purposes. They make the distribution of a passing record independent of the particular solution, and they allow the verifier to account for the relative phases introduced by the measurements.

We analyze the test in two steps. Here we characterize the basis strings on which the honest prover passes. In Section~\ref{sec:phase} we determine the operation on a superposition of such strings.

\subsection{Public products and private equations}

For each nonempty $U\subseteq[N]$ of size at most five, the table contains one coordinate $X_U$. The honest prover computes the table reversibly into a fresh register, with
\[
      X_U=\prod_{j\in U} h_j,\qquad
      d_X=\sum_{r=1}^{\min(5,N)}\binom Nr
\]
denoting the entries and the total length, respectively. We impose two kinds of constraints.
\begin{itemize}
\item \emph{Public products.} For each index $W$ with $|W|\ge 2$, fix a public decomposition $W=U\sqcup V$ into two nonempty sets. We require $X_W=X_U X_V$. Since $U$ and $V$ are both smaller than $W$, induction on $|W|$ shows that these constraints determine the entire table from its singleton entries.
\item \emph{Private equations.} We expand each equation defining $Q$ in multilinear form and replace each nonconstant monomial by the corresponding table coordinate. The resulting equation is a row
\[
                              lX=c,\qquad l\in\F^{1\times d_X},\quad c\in\F .
\]
The verifier computes $l,c$ from the label, the incoming frame, the forward keys and the forward record. Each expansion takes polynomial time because the degree is at most five. We pad the list to a public length with the equation $0=0$.
\end{itemize}
In particular, the private equations are determined before the verifier uses any of the challenges for this table.

\subsection{Reporting a bit using a helper qubit}

We call the following operation a \emph{tap} of a bit $t'$. The prover computes $t'$ reversibly into a scratch wire, uses the wire to control a bit flip on a fresh helper, measures the helper in the standard basis to obtain $d$, and uncomputes the scratch wire. The prover reports the helper reply and $d$. The private basis of the helper determines the effect on the source register.

If the basis is zero, then $d=s'+t'$ and the verifier recovers $t'$ by adding its prediction $s'$. We call this a \emph{selected} tap. Conditioning on the record projects the source register onto strings with the decoded value of $t'$. If the basis is one, the amplitude of outcome $d$ is
\[
           \langle d|X^{t'}H\ket{s'}=2^{-1/2}(-1)^{s'd+s't'}.
\]
We call this an \emph{omitted} tap. It gives a uniform report bit and contributes a phase $(-1)^{s't'}$, up to a sign depending only on the classical record.

Both operations are diagonal on the source register. To tap a vector, the prover uses a separate helper for each bit. All the taps of a given check use the same prefix of the proof, ending immediately before the first tap. In particular, the choice of basis for any one tap is independent of the replies to the other taps.

\subsection{The masked trials}

Each check consists of $K$ trials with private challenges $(a_i,b_i)\in\F^2$. The verifier derives these pairs from a separate field of the statement tape. Under a uniform tape the pairs are initially independent and uniform, and independent of the choice of history check. If $(1,1)$ does not occur, the verifier replaces the last pair by $(1,1)$. This rule ensures that the private equations are tested even for the least favorable choice of the tape.

The prover makes every tap described below, including both alternatives whenever the verifier selects one of two entries. The public order of operations is fixed. The prover generates its own independent masks in superposition by applying Hadamards to fresh zero wires, and retains the mask registers until the Fourier measurements of Section~\ref{sec:phase}. Thus no private instruction is needed to prepare the masks.

\hd{Masking the table}
Within a trial we suppress the trial index and write $a,b$ for the challenges. The prover prepares two independent uniform masks $v,w\in\F^{d_X}$ and taps the four vectors
\[
              q_\alpha=v+\alpha X,\qquad
              p_\beta=w+\beta X,\qquad \alpha,\beta\in\F .
\]
The verifier selects $q=q_a$ and $p=p_b$. These two vectors are uniform for every fixed $X$. The verifier checks their consistency within and across trials as follows.
\begin{itemize}
\item Within a trial, the prover taps $v+w$. The verifier selects this vector exactly when $a=b$ and then requires it to equal $q+p$.
\item For each pair of trials $i<j$, the prover taps $v_i+v_j$, with the subscripts here denoting trials. The verifier selects the vector exactly when $a_i=a_j$ and then requires it to equal $q_i+q_j$, where $q_i$ and $q_j$ are the selected vectors of the two trials.
\end{itemize}
In an honest execution the two copies of $X$ cancel in every selected comparison. The role of these comparisons against a dishonest prover will become clear in Lemma~\ref{lem:table}.

\hd{Testing a public product}
For each public product $X_W=X_UX_V$ in each trial, the prover prepares a fresh uniform mask bit $r_0$ and taps both alternatives in each of the following families,
\[
 M_\alpha=r_0+(v_U+\alpha X_U)w_V,\qquad
 N_\beta=r_0+\beta(v_U X_V+v_W).
\]
The verifier selects $M_a,N_b$ and checks
\begin{equation}\label{eq:algproduct}
                         M_a+N_b=q_U p_V+b q_W .
\end{equation}
To see how the product enters this test, substitute $v=q+aX$ and $w=p+bX$. The mask $r_0$ cancels, leaving
\[
 \begin{aligned}
 M_a+N_b
 &=q_U(p_V+bX_V)+b((q_U+aX_U)X_V+q_W+aX_W)\\
 &=q_U p_V+bq_W+ab(X_UX_V+X_W).
 \end{aligned}
\]
Thus a trial with $a=b=1$ tests every public product, while the other challenges give identities on the honest expressions.

\hd{Testing a private row}
For each row $lX=c$ in each trial, the prover prepares an independent uniform even-parity mask $R_0\in\F^{d_X}$. It prepares $d_X-1$ independent uniform bits and computes their sum into the last wire. For every coordinate $j$ the prover taps both $(R_0)_j$ and $(R_0)_j+v_j$. The verifier selects the entry indexed by $l_j$, obtaining a vector $T_0$ with $(T_0)_j=(R_0)_j+l_j v_j$. It then checks
\begin{equation}\label{eq:alglinear}
                         \bigoplus_j(T_0)_j=lq+ac .
\end{equation}
The left side equals $lv=lq+a(lX)$ by the parity of $R_0$. For $a=1$ the comparison therefore imposes precisely the desired equation. The selection of entries in this test depends only on $l$.

Once all taps are complete, the prover uncomputes the last bit of each parity mask, retaining only the independent mask bits.

\begin{lemma}[Support of the selected tests]\label{lem:support}
Fix the forward record, the resulting equations, the replies to the helper preparations for the taps and any allowed challenge list. In the ideal execution on a computational basis readout $h$ with its monomial table, the selected tests pass for every choice of masks if $Q$ accepts $h$ and for no choice of masks otherwise.
\end{lemma}
\begin{proof}
The trial with challenge $(1,1)$ tests every public product by~\eqref{eq:algproduct} and every private equation by~\eqref{eq:alglinear}. Since the table is computed from $h$, the private equations evaluate exactly the predicate in Lemma~\ref{lem:readout}. Thus if $Q$ rejects $h$, some test in this trial fails regardless of the masks.

Conversely, if $Q$ accepts $h$, then the identities above give~\eqref{eq:algproduct} and~\eqref{eq:alglinear} for every challenge. The comparisons within and across trials hold by construction. Each omitted tap contributes only a phase and a uniform bit, so it does not affect the values of the selected entries.
\end{proof}

For an arbitrary proof, the verifier still tests only the selected entries. In particular, we cannot assume that all entries in the proof arise from a common table. Lemma~\ref{lem:table} addresses this issue in the soundness analysis.\par

\section{Removing the phase and returning to the history}\label{sec:phase}

\subsection{The phase induced by the masked test}

Lemma~\ref{lem:support} identifies the basis strings that can pass the masked test. To determine its action on a superposition, we also need the relative amplitudes of distinct passing strings conditional on the same classical record. We will show that the record assigns equal weight to all passing strings, and that the relative phases are given by a polynomial of degree at most five.

\begin{lemma}[Phase after the masked test]\label{lem:mask-phase}
Fix a forward record, the replies of the ideal helpers used for the taps, and their predicted bits. For each accepting record of the masked test, the branch operator on the readout after erasing the masks and uncomputing the table has the form
\[
      \kappa\,U_{E}Q,\qquad
      E(h)=e_0+\sum_U e_U\prod_{j\in U}h_j,\qquad |U|\le5 .
\]
The coefficients are efficiently computable from the private instructions and the record. The weights $|\kappa|^2$, indexed by accepting records, form a probability distribution independent of the input state.
\end{lemma}
\begin{proof}
\emph{The selected entries.}
We condition on the given forward record and helper replies. Fix a passing string $h$ and consider the distribution of the selected entries on this input.
\begin{enumerate}
\item In each trial, the vectors $q,p$ are independent and uniform because $v,w$ are independent and uniform. Once all the $q,p$ are fixed, the selected comparisons $v+w$ and $v_i+v_j$ are determined.
\item Given $q,p$, each selected product bit $M_a$ is independently uniform because of its fresh mask $r_0$. The other selected bit $N_b$ is determined by~\eqref{eq:algproduct}.
\item Given $q,p$, each row vector $T_0$ is uniform among vectors of parity $lq+ac$. Indeed, translation by $(l_jv_j)_j$ is a bijection from the even-parity vectors onto this parity class. The choices for different rows are independent.
\end{enumerate}
These distributions are the same for every passing $h$. Conversely, once we fix the selected entries, the mask bits associated with a given passing string are uniquely determined by
\begin{equation}\label{eq:algrecover}
 \begin{aligned}
        v&=q+aX,       & w&=p+bX,\\
        r_0&=M_a+q_Uw_V,&(R_0)_j&=(T_0)_j+l_jv_j.
 \end{aligned}
\end{equation}
For fixed selected entries these expressions are affine functions of the \emph{formal} coordinates of $X$. In particular, the apparently quadratic expression $q_Uw_V$ has one fixed factor. We only need this description on the passing subspace.

\hd{The omitted entries}
On this subspace we can also express every omitted entry as an affine function of $X$. For the vector taps we obtain the unselected vectors by adding $X$ to $q,p$, respectively. An omitted within-trial comparison equals $q+p+(a+b)X$ and an omitted cross-trial comparison equals $q_i+q_j+(a_i+a_j)X$. The unselected entry for a private row at $j$ differs from the selected one by $v_j$. For the public products we have
\begin{align*}
 M_{1-a}+M_a&= X_U w_V=p_V X_U+b X_W,\\
 N_{1-b}+N_b&=v_U X_V+v_W=q_U X_V+q_W .
\end{align*}
The first identity uses $X_UX_V=X_W$ to replace a quadratic term by a single coordinate. In the second identity the two occurrences of $aX_W$ cancel. The verifier will use these affine expressions to compute the phase corrections.

\hd{Erasing the masks}
Let $d_{\rm coin}$ be the total number of independent mask bits and let $\gamma(h)$ be the unique string of these bits specified by~\eqref{eq:algrecover}. Measuring the masks in the standard basis would reveal $\gamma(h)$, which may distinguish passing strings. The prover measures them in the Hadamard basis instead and reports the resulting string $f_0$. For fixed $h$, this measurement contributes the amplitude
$2^{-d_{\rm coin}/2}(-1)^{f_0\cdot\gamma(h)}$.
If $\mathcal O$ denotes the individual omitted taps, write $t_j(h)$ for their values under the substitutions above and $s'_j$ for their predictions. Up to a report-dependent global sign, the entire residual phase is
\begin{equation}\label{eq:algdegree}
         (-1)^{f_0\cdot\gamma(h)+\sum_{j\in\mathcal O}s'_j t_j(h)}
          =(-1)^{e_0+\sum_U e_U X_U}.
\end{equation}
The verifier can compute all the coefficients on the right from the private instructions and the record. Upon uncomputing $X$, the sign on a passing string is therefore a polynomial phase of degree at most five in $h$. A string that fails the test contributes zero amplitude to this branch by Lemma~\ref{lem:support}.

\hd{Normalization}
The vectors $q,p$, the first selected product bits and the free coordinates of the selected parity vectors supply exactly $d_{\rm coin}$ independent bits. All other selected entries are determined by these bits. Fixing the selected record thus contributes a factor $2^{-d_{\rm coin}/2}$ in amplitude. Fixing the omitted reports and the Fourier outcomes contributes a further factor $2^{-(|\mathcal O|+d_{\rm coin})/2}$. Consequently,
\[
                  |\kappa|=2^{-d_{\rm coin}-|\mathcal O|/2}.
\]
Distinct passing strings retain orthogonal readout wires, so their squared norms add for each record, even when the input is entangled with a reference. There are $2^{2d_{\rm coin}+|\mathcal O|}$ admissible records, giving total weight one. This prescription defines a distribution even if the passing subspace is zero, since every specified parity class is nonempty.
\end{proof}

\subsection{Lowering the degree without revealing the coefficients}

The classical verifier knows the coefficients of the residual phase, whereas the prover holds the register on which the correction must act. We use a pair of helpers to remove each monomial of degree $d\ge2$ at the cost of introducing terms of degree at most $\lceil d/2\rceil$. A linear phase can be absorbed into the Pauli frame.

\begin{lemma}[Phase correction]\label{lem:lower}
Starting with the phase of Lemma~\ref{lem:mask-phase}, three layers of public operations using ideal helpers leave a linear phase $Z^\phi$ up to a constant sign. All supports used in a layer are fixed by $N$ and the layer number. The verifier computes $\phi$ from the preceding records, the predicted bits and the new Bell outcomes. Conditional on the preceding records and the current helper replies, the Bell outcomes in each layer are uniform and independent of the input.
\end{lemma}
\begin{proof}

Fix a monomial of degree $d\ge2$ with private coefficient $f$. The prover uses a public partition of its support into two parts of sizes $\lfloor d/2\rfloor,\lceil d/2\rceil$ and computes the two products $u',v'$ reversibly into fresh wires. To apply the compensating phase $(-1)^{fu'v'}$, it prepares
\[
                   2^{-1/2}\sum_{z\in\F}(-1)^{zv'}\ket z\ket{z+u'}.
\]
The prover makes a Bell measurement on each wire and its helper. The two helpers have bases $f,1-f$, respectively. For decoded bits $t_Z,t_X$ the standard part sets $z=t_Z+fu'$, and the wire measured in the Hadamard basis has value $t_Z+u'$. The exponent of the resulting sign is
\[
          zv'+t_X(t_Z+u')=fu'v'+t_Zv'+t_Xu'+t_Xt_Z .
\]
The initial superposition and the Hadamard inner product give modulus $1/2$, and conditioning on the two unused Bell bits reduces this to $1/4$. Every four-bit record therefore has probability $1/16$ independent of the input. After the prover uncomputes the two products, the term $fu'v'$ cancels the original monomial. The remaining terms are $t_Zv'+t_Xu'$ and the constant $t_Xt_Z$.

In each layer the prover processes every support on a public list, including supports with zero coefficient. Each support has its own helper pair, and all coefficients are fixed before the first preparation in the layer. To compute the next phase polynomial, the verifier adds the residual terms modulo two to the linear part of the current polynomial. The first layer processes degrees two through five, leaving degree at most three. The second processes degrees two and three, leaving degree at most two. The last processes the quadratic terms. Thus, starting from~\eqref{eq:algdegree}, the verifier can compute the final linear coefficient vector $\phi\in\F^N$ from the three successive records. Only the programmed helper bases depend on the private coefficients.
\end{proof}

\subsection{Erasing the coherent readout}

If the readout carried no residual phase, the prover could reverse its computation by undoing the Hadamards and applying the cubic phases again, up to the corrections from the fresh Bell outcomes. The residual $Z^\phi$ becomes a displacement $X^\phi$ after the Hadamards. The key point is that the change in the cubic phase under this displacement has a particularly simple dependence on the data.

\begin{lemma}[Erasing the coherent readout]\label{lem:unread}
Fix a forward record $r$ and a residual phase $Z^\phi$. Given a fresh backward gate record $r'$ on the same cubic keys, the procedure below applied to $Z^\phi V_r$ has a branch for each auxiliary measurement outcome $z$. Its operator is a scalar times the Pauli $D_{\rm res}$ in~\eqref{eq:algback}. The squared moduli of these scalars sum to one and can be sampled without the data input.
\end{lemma}
\begin{proof}

The prover undoes the final Hadamards, repeats the cubic evaluation of Section~\ref{sec:measure} with fresh preparations at the same keys and addresses, and measures all auxiliary wires in the Hadamard basis. Let $r'$ denote the new gate record and $z$ the auxiliary outcome. We work pointwise in $r,\phi,r'$, allowing $\phi$ to depend on $r$.

Write $o(r)+o(r')=(o_u,o_v)$ and $\diff_\phi F'(w)=F'(w+\phi)+F'(w)$. Conjugating $Z^\phi$ by the intervening Hadamards and commuting the shift to the left leaves
\[
  Z^{o(r')}U_{F'}X^\phi Z^{o(r)}U_{F'}
          =\pm X^\phi Z^{(o_u,o_v)}U_{\diff_\phi F'} .
\]
Put $\pi_i=(1-\theta_i)(\Phi\phi)_{x_i}$. In the unmasked coordinates, writing $\delta=\Phi\phi$, each term $u_ix_i$ changes by
\[
 (u_i+\delta_{u_i})(x_i+\delta_{x_i})+u_ix_i
 =\delta_{x_i}u_i+\delta_{u_i}x_i+\delta_{u_i}\delta_{x_i}.
\]
Only the first term depends on the data, and the calibration polynomial uses no data variables. Consequently there is a polynomial $\vartheta$ on the auxiliary coordinates with
\[
           \diff_\phi F'(u,v)
             =\pi\cdot u+\vartheta(C_0u+B_0v+b_v).
\]
Set $n_v=N-m$ and $\alpha=B_0^{-\T}(z+o_v)$. For each data word $u$, the Fourier measurement of the auxiliary wires contributes, up to the common sign $(-1)^{z\cdot\phi_v}$,
\[
 \begin{aligned}
 &2^{-n_v}\sum_v(-1)^{(z+o_v)\cdot v+\vartheta(C_0u+B_0v+b_v)}\\
 &\qquad=(-1)^{\alpha\cdot(C_0u+b_v)}
      \,2^{-n_v}\sum_{v'}(-1)^{\alpha\cdot v'+\vartheta(v')}.
 \end{aligned}
\]
This is the substitution $v'=C_0u+B_0v+b_v$. The sum on the right does not depend on $u$, so the residual operator on data is a scalar multiple of
\begin{equation}\label{eq:algback}
                  D_{\rm res}=X^{\phi_u}Z^{o_u+\pi+C_0^\T B_0^{-\T}(z+o_v)}.
\end{equation}
The squared scalar moduli sum to one over $z$ by Fourier orthogonality and the bijection $z\mapsto\alpha$. Since this distribution is independent of $u$, we can sample it by running the same calculation on $u=0$.

\end{proof}

\subsection{The operation on an accepting branch}

\begin{lemma}[Accepted operation]\label{lem:coherence}
For ideal helpers and a fixed prefix in frame $D$, each accepted record $\omega$ acts on the data as
\[
                   \kappa_\omega D' P_j D^\dagger,
       \qquad D'=D_{\rm res}D
\]
up to global phase. The new frame and the modulus of the scalar depend only on the keys and record. The weights $|\kappa_\omega|^2$ can be chosen to give a normalized distribution independent of the input.
\end{lemma}
\begin{proof}
The forward operation gives $V_r$ with a state-independent record distribution. By Lemmas~\ref{lem:mask-phase} and~\ref{lem:lower} the selected tests and phase corrections leave a scalar times $Z^\phi QV_r$. Use~\eqref{eq:algproj} to replace $QV_r$ by $V_rDP_jD^\dagger$. By Lemma~\ref{lem:unread}, the backward operation on $Z^\phi V_r$ gives~\eqref{eq:algback}, proving the formula even with an external reference.

To see the normalization, generate the record in the same order as the prover. Draw the forward helper replies from their honest distributions and the Bell bits uniformly. Next draw the tap replies, the selected entries, the omitted reports and the Fourier outcomes as in Lemma~\ref{lem:mask-phase}. For each correction layer and then for the backward pass, draw fresh helper replies at the prescribed addresses and uniform Bell bits. Finally draw $z$ according to the Fourier distribution in Lemma~\ref{lem:unread}. Every conditional distribution in this procedure has total mass one, and their product gives $|\kappa_\omega|^2$. If the pass projector is zero, the accepted operation vanishes for every record and the same formal sampling procedure still defines a normalized distribution.
\end{proof}

\section{Protocol and completeness}\label{sec:protocol}

The preceding sections describe a single check. We now specify how the verifier can arrange for $R$ such checks without sending any messages after setup. The prover uses a public key to prepare the helpers. The basis of each helper can depend on the statement and on the classical records of earlier operations. This dependence enables the verifier to track a Pauli frame through successive checks.

\subsection{Key generation and addresses}

Setup takes the public bounds on the label length, the amplified circuit and its history, together with the cutoff and the parameters $R,L,k,K$ of Sections~\ref{sec:energy} and~\ref{sec:restore}. The verifier runs setup once, before any statements have been chosen. A private program computes the instructions for a label $y$ only when given an address containing $y$, so setup never needs to enumerate the labels.

\hd{The tape for a statement}
The verifier samples a puncturable function key as in Definition~\ref{def:tape}. The function value at $y$ supplies a tape with a separate block for each of the $R$ checks. Within a block the verifier allocates disjoint fields for three computations.
\begin{enumerate}
 \item The first $\log_2 B$ bits specify a check index $j\in\{0,\ldots,B-1\}$. The public verification circuit and $y$ determine the basis and equations for check $j$.
 \item The second field determines the affine change of coordinates, the linear mask and the free variables of the system~\eqref{eq:algdecomp}. The coefficient matrix of the system is fixed, so the number and locations of the free variables are public.
 \item The last field specifies $K$ pairs of challenges. If necessary the verifier replaces the last pair by $(1,1)$ as in Section~\ref{sec:table}.
\end{enumerate}
These computations are deterministic given the tape. When we describe the check index as uniform or the fields as independent, we refer to the experiment in Section~\ref{sec:extract} where the tape is uniform. The completeness analysis holds for every tape.

\hd{Private programs}
The verifier generates the helper keys with independent setup coins in the order of their dependencies. There is a key for each of the six positions of every cubic gate, for each individual tap and for each of the two positions of every phase correction gate. Within a check the forward and backward passes use the same cubic gate keys at the same addresses, with fresh preparation coins on each pass. All other calls in a single proof use separate keys.

The address of a helper contains the label and the raw records specified below, together with the public caches needed to interpret those records. Given this address, the corresponding private program computes the basis bit as follows.
\begin{enumerate}
 \item \emph{Cubic gates.} The address consists of $y$ alone. The program computes the control bit in~\eqref{eq:algdecomp}. It outputs this bit for each of the first three positions and its complement for each of the last three. Both passes use the same rule.
 \item \emph{Taps.} The address includes the completed records of all earlier checks and the forward record $r$ of the current check. The program reconstructs the incoming frame by applying~\eqref{eq:algback} to the earlier checks, then computes the current equations and their private row coefficients. It outputs zero for the selected entry of each family and one for every other entry. For each comparison between vectors, it outputs zero exactly when the verifier requires that comparison.
 \item \emph{Correction gates.} The address also includes the full tap record, the Fourier outcomes for the masks and the records of earlier correction layers in the same check. The program reconstructs the required predictions, performs the substitutions in~\eqref{eq:algrecover}--\eqref{eq:algdegree} and updates the resulting polynomial using the earlier layers. It outputs the coefficient of the designated monomial in the first position and its complement in the second.
\end{enumerate}

\hd{Caches and key material}
The address reserves one cache slot for each earlier address on which the computation depends, including indirect dependencies. The forward and backward calls at each cubic gate consequently share six caches. A slot contains only the public cache of its address. The program obtains the remaining inputs to its computation from its private tape key and the decoding records of the relevant earlier helpers. Section~\ref{sec:replay} describes how to reconstruct the earlier decoded bits without expanding the earlier programs inside the current one.

For each layout the verifier uses a padded universal circuit. It reserves space for the two representations of the tape used in Section~\ref{sec:extract}, the instructions specific to the target label and each possible active decoder in Section~\ref{sec:replay}. In the actual setup the verifier uses the original tape key and the honest decoders, disables all instructions specific to the target and fills unused fields with zeros.

The public proving key consists of the layout and the public helper keys. The private verification key contains the tape key, the private decoding records and a copy of the public data needed to recompute the caches.

\hd{Counting the keys}Let $d_l$ denote the padded number of private rows per check. Write $E_d=\sum_{r=2}^{\min(d,N)}\binom Nr$, so $E_5=d_X-N$. There are
\[
 K\big(5d_X+4E_5+2d_ld_X\big)+\binom K2d_X
\]
individual taps per check. Each trial contributes $5d_X$ taps for the four vector readings and their comparison, four taps per product and two per coordinate of each row. Each pair of trials requires a further $d_X$ taps. The three correction layers use $2(E_5+E_3+E_2)$ keys per check and the cubic gates use $6S$. Adding these counts and multiplying by $R$ gives the number $H$ of helper keys. Since each cubic gate key is used twice, the total number of preparation calls is $K_{\rm prep}=H+6SR$. Both counts depend only on the public layout.

\subsection{Generating and verifying a proof}

\paragraph{Encoding the proof.}
A record at round $i$ has the ordered fields
\[
            (r_i,\ \mathcal T_i,\ f_{0,i},\
              \mathcal B_{i,1},\mathcal B_{i,2},\mathcal B_{i,3},\
              r'_i,\ z_i).
\]
The forward and backward records $r_i,r'_i$ each contain six preparation replies and twelve raw Bell bits per cubic gate. The table record $\mathcal T_i$ contains the preparation reply and measured bit for every tap, including those the verifier will omit. The field $f_{0,i}$ contains one Fourier outcome bit for each independent mask bit. For each support in layer $j$, the record $\mathcal B_{i,j}$ contains two helper replies and four raw Bell bits. Finally, $z_i$ gives the $N-m$ outcomes of the auxiliary measurement. The public layout determines all field lengths and orders the indices lexicographically. The prover sends only these raw fields. The verifier computes the caches itself.

\hd{Honest prover}
Given $y$ and one copy of $\sigma$, the prover prepares $J_y\sigma J_y^\dagger$ once. It performs the following operations in each of $R$ rounds, retaining the data wires from one round to the next.
\begin{enumerate}
 \item The prover appends $N-m$ auxiliary wires in the plus state and performs the forward phase evaluation followed by Hadamards. It records $r_i$ and keeps the readout $h$ coherent.
 \item The prover computes the monomial table and performs the masked trials, recording all helper replies and tap bits in $\mathcal T_i$. It measures the independent masks in the Hadamard basis to obtain $f_{0,i}$ and uncomputes the monomial table.
 \item The prover performs the three layers of phase correction, recording the replies and Bell bits of each layer. It then undoes the Hadamards, repeats the cubic evaluation to obtain $r'_i$ and measures the auxiliary wires in the Hadamard basis to obtain $z_i$.
\end{enumerate}
Before every call the prover computes the required caches from the public key and the records generated so far. It performs all rounds without learning whether any check passed. Its single classical message is the concatenation of the $R$ records.

\hd{Classical verifier}
The verifier rejects an invalid label or a proof with an incorrect outer encoding or length. It replaces each malformed internal field by its prescribed default. Starting with $D=I$ and a failure bit set to zero, it processes the records in order.
\begin{enumerate}
 \item The verifier derives the private instructions for this round from the tape, recomputes the required caches and obtains the predictions from the corresponding decoders.
 \item It decodes the selected tap entries and tests the equalities within and across trials, the product equations~\eqref{eq:algproduct} and the private equations~\eqref{eq:alglinear}. If any test fails it sets the failure bit to one.
 \item It computes $\phi$ using all the required predictions, including those for omitted taps. It then computes $D_{\rm res}$ by~\eqref{eq:algback} and updates $D\leftarrow D_{\rm res}D$, ignoring the global phase.
\end{enumerate}
The verifier accepts exactly when the failure bit is zero at the end of the last round.

These instructions specify a total deterministic procedure on arbitrary proof strings. In particular, the verifier performs the symbolic substitutions in~\eqref{eq:algrecover}--\eqref{eq:algdegree} even on a record that cannot arise in an honest execution. It continues after a failed check, and no later computation can erase a failure. The frame and all intermediate records can be computed from the key and the current proof. The verifier discards them after the decision and retains the same key.

\subsection{Completeness for every supplied state}

Fix a supported key pair and a valid label $y$. We first analyze the \emph{ideal execution}, in which every helper supplies its predicted pure state and the remaining prover operations are exact. We then bound the error of replacing these operations by the actual ones. Throughout this analysis, the check indices are fixed by the key and label.

\begin{lemma}[Acceptance for fixed checks]\label{lem:ideal-history}
Fix a supported key pair, a valid label $y$ and the resulting sequence of check indices. Let $W_y=P_{j_R}\cdots P_{j_1}J_y$. In the ideal execution the acceptance effect is $W_y^\dagger W_y$. On the high subspace of $A_y$ the ideal rejection probability is at most $2R\sqrt{\epsilon_{\rm amp}/B}$.
\end{lemma}
\begin{proof}
Consider a pure input $\ket\psi$. On an accepting path $\omega=(\omega_1,\ldots,\omega_R)$, the output frame of each check cancels the inverse frame at the beginning of the next. Applying Lemma~\ref{lem:coherence} successively gives the unnormalized final state
\[
      \left(\prod_{i=1}^R\kappa_{\omega_i\mid\omega_{<i}}\right)
          D_\omega W_y\ket\psi .
\]
The notation $\omega_i\mid\omega_{<i}$ records the dependence of the helper addresses on the preceding raw records. For each fixed prefix, the squared moduli of the scalars in the next round sum to one over the compatible passing records. This holds also for a prefix of probability zero, using the formal distribution in Lemma~\ref{lem:coherence}. Since $D_\omega$ is unitary, summing the squared norms backwards from the leaves gives the acceptance probability
\begin{equation}\label{eq:alghonest}
                 \norm{P_{j_R}\cdots P_{j_1}J_y\ket{\psi}}^2 .
\end{equation}
A path with any earlier failure contributes nothing to this sum. The formula for the acceptance effect follows by linearity.

Suppose that $\ket{\psi}$ lies in the range of $\Pi_y$. For contractions $P_{j_i}$ we have the telescoping identity
\[
 P_{j_R}\cdots P_{j_1}-I
       =\sum_{i=1}^R P_{j_R}\cdots P_{j_{i+1}}(P_{j_i}-I).
\]
Applying it to the original history vector and using Lemma~\ref{lem:history} changes the vector by at most $R\sqrt{\epsilon_{\rm amp}/B}$. The loss in squared norm in~\eqref{eq:alghonest} is at most twice that amount.

\end{proof}

\begin{lemma}[Replacing the preparations]\label{lem:ideal-distance}
For any fixed supported setup and any input, the trace distance of the actual and ideal final states, including the classical proof and any external reference, is at most
\[
                 K_{\rm prep}\sqrt{\nu}+\epsilon_{\rm synth}.
\]
Here $\epsilon_{\rm synth}$ is the sum of the trace-distance errors for implementing the remaining prover operations. We use trace distance equal to one half the trace norm.
\end{lemma}
\begin{proof}
Consider one helper call at a fixed address. The two executions draw the reply $d$ from the same distribution. Write $\sigma_d$ for the actual conditional state of the qubit and $\ket{\eta_d}$ for its ideal state. By the trace distance bound for a pure target, concavity of the square root and Definition~\ref{def:prep}, the distance between the joint states of the reply and qubit is at most
\[
 \sum_d \Pr[d]\sqrt{1-\langle\eta_d|\sigma_d|\eta_d\rangle}
       \le \sqrt{\nu}.
\]
The same bound holds conditional on any preceding classical record. Indeed, the preparation uses fresh randomness and takes no quantum input, so the joint state of the retained data and any reference factors out of this comparison. This remains true at the second call to a cubic gate key, even though the first call used the same address.

We average over the classical prefix and use contractivity of trace distance under the rest of the computation. Replacing one call at a time therefore costs at most $K_{\rm prep}\sqrt{\nu}$ in total. The same telescoping argument for the remaining operations contributes at most $\epsilon_{\rm synth}$.
\end{proof}

\begin{lemma}[Single-copy completeness]\label{lem:complete}
For every supported setup, valid label $y$ and supplied state $\sigma$,
\[
 C_{\pp,\sk}(y,\sigma)\ \ge\ \tr(\sigma\Pi_y)-\eta-2\sqrt{\eta},
 \qquad
 \eta=2R\sqrt{\epsilon_{\rm amp}/B}+K_{\rm prep}\sqrt\nu+\epsilon_{\rm synth}.
\]
\end{lemma}
\begin{proof}
Lemmas~\ref{lem:ideal-history} and~\ref{lem:ideal-distance} bound the rejection probability of every unit vector in the high subspace by $\eta$. To extend the bound to every supplied state, we must also control the off-diagonal terms connecting the high subspace to its orthogonal complement.

Let $M$ be the actual failure effect on the original witness register and $\Pi=\Pi_y$. Then $0\preceq M\preceq I$ and $\Pi M\Pi\preceq\eta\Pi$. The off-diagonal block has norm at most $\sqrt\eta$ since
\[
       \norm{\Pi M(I-\Pi)}_{\op}
        \le \norm{\Pi M^{1/2}}_{\op}\norm{M^{1/2}(I-\Pi)}_{\op}
        \le\sqrt\eta .
\]
The complementary diagonal block is bounded by $I-\Pi$. In the decomposition
\[
  M=\Pi M\Pi+\Pi M(I-\Pi)+(I-\Pi)M\Pi+(I-\Pi)M(I-\Pi)
\]
the two middle terms have combined operator norm at most $2\sqrt\eta$. Combining the three bounds gives $I-M\succeq\Pi-(\eta+2\sqrt\eta)I$. Taking the trace against $\sigma$ proves the claim. Since the spectral theorem gives $A_y\preceq tI+(1-t)\Pi_y$, the precision choices in Section~\ref{sec:restore} now yield both completeness inequalities of Theorem~\ref{thm:compiler}.
\end{proof}

\clearpage
\addtocontents{toc}{\protect\newpage}
\part{Soundness under key reuse}
\nextsec{Changing a helper key used by later programs}\label{sec:replay}

We now prove soundness under key reuse. The main difficulty is that the public proving key already contains programs for every round of the protocol. To analyze one check, we will change the private instructions for some of its helpers. Even if the verifier never consults a particular helper on the statement under consideration, later programs may contain copies of its private record. A comparison of the public keys of that helper alone would leave the distribution of the later programs unaccounted for.

We first show how to propagate a change through all the programs that depend on a helper. We then fix a false statement and temporarily make the verification oracle reject every proof for that statement. In this experiment, Sections~\ref{sec:extract} and~\ref{sec:flag} use the propagation lemma to recover a candidate measurement outcome from an arbitrary proof. Section~\ref{sec:energy} bounds the probability that this outcome passes a hidden check jointly with all the earlier checks. Finally, Section~\ref{sec:restore} restores the oracle and allows the prover to choose the statement adaptively.

\hd{Reconstructing earlier measurement outcomes}
Following the discussion of compact local decoding in Datta, Shmueli and Solomon~\cite[after Lemma~7.17]{DSS26}, we store in each private program the data needed to reproduce the decoded bits on which it depends. Number the $H$ helper keys in a topological order of their dependencies. A position in this order corresponds to one key, regardless of the number of times the protocol invokes it or the number of repetitions internal to the primitive. We refer to the positions following $i$ as the suffix of $i$.

The public layout specifies the address at each position. It begins with the label and contains the required raw fields of Section~\ref{sec:protocol}. It also contains one cache slot for each earlier address that the computation may need, including those reached through intermediate dependencies. For example, the two uses of a cubic gate key at the same label have separate replies but share a cache slot. We retain every slot throughout the proof, even when a modified program ignores its contents. Restricting an address to a predecessor consists of retaining the raw fields and the cache slots specified by the predecessor's layout.

We call an address \emph{canonical} if recomputing its caches in increasing order gives precisely the values in its cache slots. This condition places no restriction on the raw replies. In particular, a fabricated transcript determines a canonical address once the verifier has normalized its raw fields and computed the caches. Two properties will be useful. First, the restriction of a canonical address to any predecessor is canonical, since it retains all inputs to each cache computation that remains. Second, canonicality at position $i$ can be decided from public keys strictly preceding $i$. The cache for $i$ itself is computed only after its address is available. A prover is free to evaluate the public algorithms on arbitrary strings. The private programs are total circuits, and our comparisons will require agreement only on the designated canonical addresses.

\hd{The private programs}
A private program consists of a fixed controller, fields describing the tape and its instructions, and one compact record for each relevant predecessor. The controller reconstructs earlier modes in order. Whenever it needs a prediction, it evaluates $\ospdec$ on the appropriate record, cache, mode and reply. It retains intermediate results for subsequent uses. This computation neither calls the earlier controllers nor examines their descriptions.

The layout reserves fields for a punctured key, a target label and instructions specific to that label. If a constant instruction replaces a computation at the target, we set every field used exclusively by the discarded computation to zero. A predecessor record can still be needed for other labels.

When we compare two programs at position $i$, we fix the controllers and instruction fields of the suffix independently of the fresh coins at $i$. The generator for the suffix copies the prescribed records verbatim into their slots and generates new keys in order. All controllers that need the mode at $i$ must use the same rule for that mode wherever they consult its record. The rule can have several representations, as will happen when a tape key is punctured. The external test uses the same rule at both endpoints of the comparison.

\begin{lemma}[Propagation]\label{lem:prop}
Fix a position $i$, a target label and two padded programs at $i$ that agree on a set $U_i$ of permitted canonical addresses. Assume the following conditions.
\begin{enumerate}
\item The set $U_i$ contains every canonical address away from the target. At the target, membership may depend on the raw address, the fixed control data and the keys preceding $i$. Both membership and the common mode on $U_i$ are efficiently computable before key $i$ is sampled.
\item On every canonical address, each later controller consults record $i$ only at an address in $U_i$ and in the common mode. We may omit a call to the decoder if replacing its answer by zero leaves the output unchanged. These conditions also hold for fabricated raw prefixes and for intermediate choices among equivalent records of predecessors.
\item The external test can use all public data. It and the controllers access the private records only through calls to the decoder at canonical addresses in the prescribed modes, subject to the restriction to $U_i$ at position $i$. The test may use auxiliary data independent of the fresh coins at the challenged position.
\end{enumerate}
Changing the program at $i$ and regenerating its suffix changes the acceptance probability of the external test by at most $(1+d_{\rm sw})^{H-i}\xi$.
\end{lemma}
\begin{proof}
Fix the earlier keys and the control data. We prove a bound $B_i$ by backward induction on $i$. In the induction hypothesis we allow different programs to carry different prescribed copies of equivalent records of a fixed predecessor. This generality is needed during the replacement of one copy at a time.

\hd{Steps that supply the active record}
In each computational or statistical comparison of Definition~\ref{def:prep}, the reduction receives both the public key at $i$ and its active compact record. It can therefore generate the suffix with fresh coins, inserting this record wherever it is needed, and run the external test. It computes the caches from the public keys actually sampled. For a coherent query it computes the decision reversibly on a fresh wire, adds it to the answer bit and uncomputes the temporary registers. Definition~\ref{def:prep} bounds the sum of the changes in acceptance probability over these steps by $\xi$.

\hd{Decoder switches}
For the other kind of comparison, the coupling of Definition~\ref{def:prep} supplies a common public key and two records. Under this coupling, replacing the record used directly by the external test leaves its observations unchanged. Indeed, the answers agree simultaneously for every permitted address and every reply. The corresponding query unitaries therefore agree on superpositions, including inputs entangled with a reference register.

Keep both records and visit positions $j=i+1,\ldots,H$ in order. At position $j$ replace the copy of record $i$ in the program for $j$, keeping all its other record slots fixed. We skip positions that have no such copy. To compare the old and new programs at $j$, run their controllers on the same canonical address. The coupling ensures agreement on every required call to decoder $i$, and we may omit irrelevant calls on both sides. Induction over the remaining computations of the controllers now gives identical modes, decoded bits and final outputs. This reasoning is valid even if an earlier check failed. Hence the two programs agree on \emph{all} canonical addresses at $j$, and the old program computes their common mode there.

We can now apply the induction hypothesis at $j$. We condition on both records of $i$ and all keys preceding $j$, which can be fixed independently of the fresh coins at $j$. In the suffix of $j$, each controller keeps its prescribed version of record $i$ and receives the active record of $j$. Its accesses to $j$ have canonical addresses by restriction. Its reconstruction of the mode at $j$ gives the common mode by the preceding comparison of the two controllers. These are precisely the conditions needed for the next application of the induction hypothesis. Thus the cost of replacing this copy is at most $B_j$. Regenerating the suffix at each step gives the required distribution at each endpoint. After the last step, all copies have been replaced.

\hd{Accumulated error}
There are at most $d_{\rm sw}$ decoder switches at $i$. Each requires at most one comparison at each position $j>i$. Thus $B_H\le\xi$ and
\[
 B_i\le\xi+d_{\rm sw}\sum_{j>i}B_j\le (1+d_{\rm sw})^{H-i}\xi .
\]
The geometric factor enters through the triangle inequality. To specify an individual reduction it suffices to give an increasing sequence of indices, the chosen step at each index and polynomially many fixed records. That reduction generates a single suffix and runs the external test once, so its running time remains polynomial.
\end{proof}

\nextsec{Verification with one label suppressed}\label{sec:extract}

Fix a NO label $y^*$ before setup. We will first bound the probability of finding an accepting proof for $y^*$ when the oracle always rejects at this label. The prover still sees the entire public key and can use the verifier on all other labels. The restriction at $y^*$ allows us to change a private instruction there whenever the final test of the candidate proof does not need the corresponding decoded bit.

\hd{The selection procedure and its score}
A \emph{selection procedure} is an efficient quantum algorithm that receives the public key and has coherent access to the function
\[
 V_{\ne y^*}(y,\pi)=
 \begin{cases}
 0 & y=y^*,\\
 \ver(\sk,y,\pi) & y\ne y^*.
 \end{cases}
\]
The procedure outputs a candidate proof for $y^*$ or abstains. Its \emph{score} is zero on abstention and otherwise equals the decision of the original verifier on the candidate proof at $y^*$. Only the external test computes the score. The oracle checks the label before invoking any private decoder and uncomputes all temporary registers after writing the answer. On every other label it implements the full verifier of Section~\ref{sec:protocol}, including the rules for invalid outer encodings and malformed internal fields. These rules apply also to queries outside the promise.

\hd{Replacing the tape at the target}
We call $y^*$ the target and write $\tau=(1+d_{\rm sw})^H\xi$, an upper bound on the cost of one application of Lemma~\ref{lem:prop}. Our first step is to replace the tape at the target by independent uniform bits. The same tape key appears in many private programs, so we first change its representation in each of them.

Puncture the tape key at $y^*$ and retain the original tape at that label. Replace the seed in one helper at a time by the punctured seed together with instructions computed from the retained tape. At every label other than $y^*$ the program uses only the punctured seed. At the target, a measurement helper stores just its precomputed basis bit. A tap or phase helper stores only the instructions needed to reconstruct the relevant prefix. These instructions use no future tape blocks. In particular, the private choice of rows is independent of the challenge pairs of the current trials. We set all unused target fields to zero. The compact record contains no tape instructions.

Both representations give the same modes on every canonical prefix. This is immediate for the measurement instructions. For the remaining instructions, the two controllers use the same raw fields, predecessor records and caches, so the equality follows by induction over the earlier decoded bits. We may therefore apply Lemma~\ref{lem:prop} with all canonical addresses permitted, leaving the control fields of the other programs fixed at each step. The external test can switch representations without affecting its score.

Once all the programs use the new representation, discard the original seed. Given the punctured key and a candidate target tape, a reduction computes the specialized instructions before generating any helper keys. It can then generate the keys, answer the queries of the selection procedure and compute the score. Definition~\ref{def:tape} allows us to replace the candidate tape by uniform bits at cost $\xi_{\rm p}$. Including the preceding $H$ changes of representation, the score changes in expectation by at most $H\tau+\xi_{\rm p}$. We incur this cost only once.

\hd{Experiments for successive prefixes}
For $0\le i\le R$, start with the uniform target tape and generate the helper keys using the following target instructions.
\begin{itemize}
\item In every round, keep the original measurement modes, including all correlations among the six positions of each cubic gate.
\item Through round $i$, keep the original tap and phase programs. In each subsequent round, replace the target instruction of every tap and phase helper by the constant basis bit zero and erase the unused target fields. For instance, the two normally complementary positions of a phase gate now both have mode zero.
\end{itemize}
The programs at all other labels remain unchanged. Let $p_i$ be the probability that the procedure returns a candidate with valid outer syntax and that the first $i$ checks pass in this experiment. Thus $p_0$ tests only whether the procedure returns a well-formed candidate, while $p_R$ is the expected score after the tape replacement.

For $i\ge1$, the test of this event runs checks $1,\ldots,i-1$ in full, including their frame updates. In round $i$ it computes the equations, reads the selected taps and tests the equalities. It then stops, before computing the phase correction or the outgoing frame. This gives the correct verdict on the prefix because no subsequent computation can revise a recorded failure. Stopping at this point removes the test's dependence on the phase helpers in round $i$.

\hd{Decoding all taps in round $i$}
We next modify the keys while keeping the test for $p_i$ fixed. In particular, the test continues to decide which entries to read according to the original selection rule. For each of the following applications of Lemma~\ref{lem:prop} we permit every canonical address away from $y^*$.
\begin{enumerate}
\item Replace the target phase instructions by zero, one helper at a time in reverse dependency order. For the helper being changed, we forbid calls to its decoder at $y^*$. Every later program that could use the decoded bit is already constant at the target, and the test stops before it needs this bit.
\item Replace the target tap instructions by zero, one helper at a time. At $y^*$ allow precisely the canonical addresses at which the original selection rule chooses that tap. On these addresses the original mode was already zero. Membership is determined by the tape fields, the preceding keys and the raw prefix. The other taps in the same layer do not consult this tap, and we have already removed the dependence of the later target computations on it.
\end{enumerate}
The restrictions hold for every raw prefix, including fabricated replies. Each change costs at most $\tau$, so the total change in the probability of passing the prefix test is at most $H\tau$.

Call the resulting experiment the \emph{all-$Z$ experiment} for round $i$. The keys now have exactly the distribution used to define $p_{i-1}$, although the test still checks the selected entries in round $i$. We can decode \emph{every} tap of this round by adding its predicted bit in basis zero to its reported bit. For the entries that the test reads, this is exactly the original decoding rule.

The crucial property of this experiment is that we may sample the challenge pairs of round $i$ \emph{after} running the selection procedure and decoding the entire table. Indeed, earlier rounds use only earlier tape blocks. Measurement helpers store their individual basis bits, and from round $i$ onward all tap and phase instructions are constant at the target. At other labels the programs use only the punctured seed. Thus neither key generation nor the suppressed oracle needs the current challenge pairs. The raw records, earlier verdicts, incoming frame, current row coefficients and decoded table are jointly independent of these pairs. This independence holds before testing the entries selected in round $i$.

\nextsec{Extracting a candidate outcome for the history test}\label{sec:flag}

Consider the all-$Z$ experiment for round $i$. In an honest execution, each pair of decoded vectors $q_{j,0},q_{j,1}$ in trial $j$ differs by the same monomial table $X$. An arbitrary proof gives us four vectors $q_{j,0},q_{j,1},p_{j,0},p_{j,1}$ per trial, with no guarantee that the prover used consistent masks. We recover a candidate table by taking the most frequent difference. The next lemma bounds the probability that this candidate is invalid and the verifier nevertheless accepts the prefix.

Here a vector $X$ is \emph{valid} if it satisfies every public product equation and every private row $lX=c$ of the current predicate. The verifier computes the rows from the submitted forward record and the actual incoming frame.

\begin{lemma}[One-sided bound]\label{lem:table}
Let $X_*$ be the most frequent value of $q_{j,0}+q_{j,1}$ across trials $j$, breaking ties lexicographically. The joint probability that the prefix passes and $X_*$ is invalid is at most
\[
             e_K=(3/4)^{K/4}+(3/4)^K .
\]
\end{lemma}
\begin{proof}
By Section~\ref{sec:extract}, we may fix the entire table, raw prefix and coefficient data before drawing the challenge pairs. We need only consider a well-formed candidate for which all earlier checks pass. First analyze independent uniform pairs. The actual rule changes the final pair only if $(1,1)$ never occurs, an event of probability $(3/4)^K$.

\hd{Consistency within a trial}
Suppress the trial index and suppose the trial passes for all four choices of $(a,b)$. Write $\Delta q=q_0+q_1$ and $\Delta p=p_0+p_1$. The comparisons at $(0,0)$ and $(1,1)$ equate the same vector to both $q_0+p_0$ and $q_1+p_1$. Thus $\Delta q=\Delta p$, and we denote this common difference by $X$. Summing~\eqref{eq:algproduct} over the four choices gives
\[
  0=\sum_{a,b}\big((q_a)_U(p_b)_V+b(q_a)_W\big)
   =(\Delta q)_U(\Delta p)_V+(\Delta q)_W.
\]
The left side vanishes because each $M_a$ and $N_b$ occurs twice. It follows that $X_W=X_U X_V$. For a private row, the selected row vector depends only on $l$ and hence is the same at both values of $a$. Adding the two equations in~\eqref{eq:alglinear} gives $l\Delta q=c$. Consequently, any trial whose difference is invalid must fail at least one of the four challenges.

\hd{Consistency across trials}
Suppose $X_*$ is invalid. If it occurs in at least $K/2$ trials, the probability that all those trials pass is at most $(3/4)^{K/2}$ by independence. Otherwise, no difference occurs $K/2$ times. Repeatedly pair two trials with unequal differences until no such pair remains. The unpaired trials all have the same difference, so there are fewer than $K/2$ of them. We have thus formed at least $K/4$ disjoint pairs.

Consider one such pair $j,j'$. When both first challenges are zero, the comparison between the trials requires its reported vector to equal $q_{j,0}+q_{j',0}$. When both are one, the same vector must equal $q_{j,1}+q_{j',1}$. The two sums are distinct because the differences are unequal. At least one of these settings, each of probability $1/4$, therefore forces failure. Since the pairs are disjoint, the probability that all these comparisons pass is at most $(3/4)^{K/4}$. This also bounds the probability in the first case. Averaging over the fixed data and allowing for the change to the final challenge pair gives $e_K$.
\end{proof}

\hd{Retaining the event that earlier checks passed}
Let $h_*$ consist of the singleton coordinates of $X_*$, and let $\beta$ be one if the procedure returned a well-formed candidate and all earlier checks passed, and zero otherwise. When $X_*$ is valid, induction on the product equations gives $X_{*,U}=\prod_{j\in U}(h_*)_j$ for every $U$. The private rows then imply that $(h_*,r)$ passes the measurement predicate of Section~\ref{sec:measure}, including calibration and the correction for the incoming frame $D$. Lemma~\ref{lem:table} gives
\begin{equation}\label{eq:prefix-flag}
 \Pr[\text{successful all-}Z\text{ prefix score}]
 \le e_K+\Pr[\beta=1,\ (h_*,r)\text{ passes after correcting }D].
\end{equation}
We can compute $h_*,\beta,D$ from earlier records and the all-$Z$ readings alone. The current mask, check index and measurement predictions enter only when we evaluate the predicate on the right. This separation will let us vary the measurement instructions while analyzing the joint event in~\eqref{eq:prefix-flag}.

\hd{Arbitrary choices of basis}
For each $v\in\F^{6S}$, set the target modes of the current measurement helpers to the coordinates of $v$ before generating the keys. We allow even vectors whose six-bit tuples fail to encode valid gates. Keep the other instructions of the all-$Z$ experiment and run the selection procedure with the suppressed oracle. Denote by $\mathcal D_v$ the resulting distribution of
\[
             (r,h_*,\beta,D,s'_1,\ldots,s'_{6S}),
\]
where $r$ is the raw forward record and $s'_j$ is the forward prediction on the submitted reply at position $j$. On abstention or invalid outer syntax, set $\beta=0$ and assign fixed defaults to the remaining fields. Otherwise normalize the raw fields and compute the displayed tuple even if an earlier check failed. The tuple omits both the current verdict and any internal indication of reply validity.

In the original all-$Z$ experiment, fix the current check, affine and linear masks, and decomposition. If these choices give mode vector $v$, the conditional law of the displayed tuple is exactly $\mathcal D_v$. To see this, recall that earlier target programs use only earlier data. Later measurement programs obtain their basis bits from independent tape blocks, and all other current and later target programs are constant. At labels other than $y^*$ the programs use only the punctured tape key. Hence the fixed instructions affect the distribution solely through $v$.

\hd{Changing one basis bit}
Suppose $v'$ differs from $v$ only at position $j$. For every efficient bit test $T$ of the displayed tuple that omits $s'_j$ we have
\begin{equation}\label{eq:one-mode}
 \big|\Pr_{\mathcal D_v}[T=1]-\Pr_{\mathcal D_{v'}}[T=1]\big|\le\tau .
\end{equation}
Indeed, we can generate the marginal required by $T$ without consulting the changed key at the target on either the forward or the backward pass. The public syntax test can still examine the raw backward record, since it uses neither a private validity bit for that reply nor the outgoing frame. The other programs have already had every target field that depended on the discarded computation set to zero. We can therefore hold their control fields fixed and apply Lemma~\ref{lem:prop} with no permitted target address at $j$.

The order of the preceding comparisons is essential. The phase programs may use predictions for unselected taps, so we first remove these programs. Only after changing the taps can we extract $h_*$ and replace the prefix test by the upper bound in~\eqref{eq:prefix-flag}. This leaves a test of the marginal in~\eqref{eq:one-mode} that never requests the omitted prediction. The comparison concerns the full distribution, including the flag $\beta$, whose probability may itself vary with $v$.

\section{Contraction of the history test under key reuse}\label{sec:energy}

We turn the upper bound in~\eqref{eq:prefix-flag} into a recurrence for the probability of passing successive checks. A natural approach would be to condition on all the previous checks passing and apply the history gap to the next check. Such a conditioning event may have exponentially small probability, and an efficient procedure for sampling from the conditional law need not exist. We instead carry the indicator of the earlier successes through every comparison.

We adapt the analysis of correlations and energy in~\cite[Sections~9--12]{CakQ} to the distributions $\mathcal D_v$ of Section~\ref{sec:flag}. Both the flag for the earlier checks and the incoming Pauli frame may depend on the public data used to produce the proof. The following lemma gives a bound that remains useful even when the probability of reaching the current check is small.

\begin{lemma}[Contraction with an incoming frame]\label{lem:energy}
Fix a NO label $y^*$, a round of the prefix experiment of Section~\ref{sec:extract} and a polynomially bounded positive integer $E'$. We can choose polynomially bounded parameters so that the all-$Z$ experiment for this round satisfies
\[
 \Pr[\beta=1,\ (h_*,r)\text{ passes after correcting }D]
      \le (1-g)\Pr[\beta=1]+2^{-E'} .
\]
Here $\beta$ indicates that the selection procedure produced a well-formed candidate that passed all previous checks, $D$ is the incoming frame, $r$ is the raw forward record, and $h_*$ is the extracted readout. The history gap $g$ is as in Lemma~\ref{lem:history}. The probability averages over the uniform choice of the current check, and passing requires successful calibration. For each polynomial size bound, the inequality holds simultaneously for all selection procedures of that size for all sufficiently large security parameters.
\end{lemma}

\hd{Proof outline}
A genuine history state would give a single density matrix whose product measurements describe every choice of the hidden check. Here we only have the family of classical distributions $\mathcal D_v$. We first use~\eqref{eq:one-mode} to compare parities of the extracted outcome for different hidden instructions. The spare bit $x_0$ then lets us express many such parities in terms of the same experiment. Its symmetries yield a real symmetric matrix $W$ that accounts for all product measurements, up to small additive errors.

There is a further obstacle. A priori, $W$ need not be positive semidefinite, so the operator inequality for the history Hamiltonian does not immediately yield an energy bound for $W$. We prove that the quadratic form of $W$ is nearly nonnegative on vectors that admit a particular description by small circuits. The rows of a polynomial approximation to the square root of a shifted history Hamiltonian admit such descriptions. Applying the quadratic form bound row by row gives the energy estimate we need.

\subsection{Changing the measurement instruction}\label{sec:ehybrid}

We first analyze the contribution of a fixed incoming frame $D_0=X^{x_{\rm fr}}Z^{z_{\rm fr}}$ on $m$ data wires. We choose its real orthogonal representative, ignoring global signs, and write $\flag=\{\beta=1,D=D_0\}$. All expectations below use the indicator of $\flag$, so they are well defined even when $\Pr[\flag]=0$.

For the last check in the prefix, replace the phase polynomial of Section~\ref{sec:measure} by an arbitrary multilinear polynomial $F$ of degree at most three on the same variables $w=(u,x_0,x,z_c,\ell)\in\F^N$. We call $F$ a \emph{probe}. Varying the probe changes the private instructions while keeping the public layout fixed.

\hd{The probe experiment}
\begin{enumerate}
\item Choose the affine mask $w\mapsto\Phi w+b_0$ uniformly from all invertible affine maps fixing $u$ pointwise. Independently choose a uniform linear mask $a_0\in\F^N$. The masked polynomial is
\[
                 F(\Phi w+b_0)+F(b_0)+a_0\cdot w.
\]
Any constant term of $F$ cancels.
\item Choose a uniformly random solution $(\sigma_j)_{j=1}^S$ of~\eqref{eq:algdecomp} for this polynomial. The entries of the mode vector $v\in\F^{6S}$ at site $j$ are three copies of $\sigma_j$ followed by three copies of $1-\sigma_j$.
\item Draw the raw forward record $r$, the extracted data $h_*,\beta,D$ and all current forward predictions from $\mathcal D_v$. Compute each correction $e_j$ as in Section~\ref{sec:measure}.
\end{enumerate}
Write $\E_F$ and $\Pr_F$ for expectation and probability in this experiment. Define the decoded word and its flagged parity in a direction $d\in\F^N$ by
\[
 \widehat w=\Phi^{-\T}\left(h_*+a_0+\sum_{j=1}^S A_j^\T e_j\right),
 \qquad T_F(d)=\E_F\!\left[\id_{\flag}(-1)^{d\cdot\widehat w}\right].
\]
We take this expectation before testing calibration. The correction $e_j$ depends only on the raw Bell record and on the six predictions at site $j$. We work for now with exactly uniform affine masks to make the symmetries transparent. Claim~\ref{claim:ecor} accounts for the error incurred by the bounded sampler of the protocol.

\begin{claim}[Affine covariance]\label{claim:cov}
Let $w\mapsto Aw+b'$ be invertible and fix the data coordinates $u$ pointwise. For $F'(w)=F(Aw+b')+F(b')+\ell'\cdot w$ and any $d\in\F^N$ we have
\begin{equation}\label{eq:ecov}
  (\id_{\flag},\widehat w)_{F'}
  \ \overset{\rm law}{=}\
  (\id_{\flag},A^\T\widehat w+\ell')_F ,
  \qquad T_{F'}(d)=(-1)^{\ell'\cdot d}T_F(Ad).
\end{equation}
\end{claim}
\begin{proof}
We couple the two experiments by using $(\Phi,b_0,a_0)$ for $F'$ and $(A\Phi,Ab_0+b',a_0+\Phi^\T\ell')$ for $F$. Left composition preserves the uniform law on the affine maps, and the new linear mask remains uniform conditional on the affine mask. Since the two masked polynomials agree identically, we can use the same decomposition and the same sample from $\mathcal D_v$, including the flag. Substituting $A^\T(A\Phi)^{-\T}=\Phi^{-\T}$ in the decoding rule gives $\widehat w_{F'}=A^\T\widehat w_F+\ell'$. Taking the inner product with $d$ proves the parity identity.
\end{proof}

The next comparison is the only step in the analysis of these parities that uses computational hiding. The point is to change only those sites whose corrections have coefficient zero in the parity under consideration.

\begin{claim}[Equal derivatives]\label{claim:deriv}
Write $\diff_dF(w)=F(w+d)+F(w)$. Then
\begin{equation}\label{eq:ederiv}
   \diff_dF=\diff_dF'\quad\Longrightarrow\quad
             |T_F(d)-T_{F'}(d)|\le12S\tau,\qquad \tau=(1+d_{\rm sw})^H\xi .
\end{equation}
\end{claim}
\begin{proof}
Use the same masks for both probes and set $r_0=\Phi^{-1}d$. The sum $J_0$ of the two masked polynomials has zero constant term. Equality of the derivatives implies that $J_0$ is invariant under translation by $r_0$.

We first give a decomposition of $J_0$ supported entirely on sites $j$ for which $A_jr_0=0$. If $r_0=0$, every site is available. Otherwise, choose $i$ with $(r_0)_i=1$. For every $w$ we have $J_0(w)=J_0(w+w_i r_0)$. Each coordinate of the substituted vector is zero or a linear form of weight one or two that annihilates $r_0$. Expanding $J_0$ at this vector expresses it as a sum of products of at most three such forms. We discard zero products and pad shorter products by repeating a factor, using idempotence over $\F$. The list of sites in Section~\ref{sec:measure} contains every required triple. Adding the resulting fixed decomposition to a uniform decomposition for $F$ gives a uniform decomposition for $F'$, since addition by that vector is a bijection between the two solution sets.

The benefit of this coupling is apparent from the expression
\[
 d\cdot\widehat w=r_0\cdot(h_*+a_0)+\sum_j(A_jr_0)\cdot e_j .
\]
At each site that changes, the coefficient of $e_j$ is zero. Change the modes one physical bit at a time. For every intermediate mode vector $v$ the distribution $\mathcal D_v$ is defined, even when one of its six-bit tuples fails to encode a legal gate. We can omit the entire correction at that site. All sites that contribute a correction still encode their original gates. Thus a test computing the flag and the sign requires no prediction at the bit being changed.

The test can hardwire the masks, direction and site choices independently of the challenged helper coins. A bit test that accepts with probability $(1+\id_{\flag}(-1)^{d\cdot\widehat w})/2$ converts~\eqref{eq:one-mode} into a bound of $2\tau$ on the change in the signed expectation per bit. Summing over at most $6S$ changes and averaging proves~\eqref{eq:ederiv}. The comparison uses no verification bit at the suppressed label. Since the bound holds for each fixed choice of the auxiliary data, the reduction itself never has to sample an exactly uniform invertible map.
\end{proof}

\subsection{Transferring a parity to one table}\label{sec:eparity}

We next compare the statistics of different probes after calibration. Let $M(V)$ list the linear and square-free quadratic monomials of $V=(u,x,z_c)$ in the order indexing $\ell$. As in Section~\ref{sec:measure}, the subscript $R$ restricts the list to monomials supported on the calibration variables. We write
\[
   F_R(w)=\ell_R\cdot M_R(z_c),\qquad
   C_f^{\rm unif}(\gamma,t)=
   \E_{f+F_R}\!\left[
     \id_{\flag}\id_{\Cal}
        (-1)^{\gamma\cdot\widehat u+t\cdot\widehat x}\right].
\]
Here $f(u,x)$ has degree at most three, $\gamma\in\F^m$ is a shift of the data, and $t\in\F^a$ is a shift of the auxiliary variables. The event $\Cal$ requires the decoded labels on $R$ to form a consistent monomial list. We will express all these correlations for a given $\gamma$ using a single probe, independent of both $f$ and $t$. Define
\[
       F_{\mathrm{tab},\gamma}(w)=\ell\cdot M(u+x_0\gamma,x,z_c),
       \qquad \sigma_*=\gamma\cdot\widehat u+\widehat x_0 .
\]
We call the probe experiment for $F_{\mathrm{tab},\gamma}$ the \emph{table experiment} for $\gamma$. This table records monomial labels and is distinct from the prover's table of taps in Section~\ref{sec:table}.

The discrete derivative $q=\diff_{(\gamma,t)} f$ has degree at most two because translation preserves the leading homogeneous part. We can therefore write
\[
  q(u,x)=q_0+\mu\cdot M(u,x,z_c),\qquad q_0=q(0,0),
\]
with the entries involving $z_c$ set to zero in $\mu$.

\begin{claim}[A table for each data shift]\label{claim:etab}
For every $f,\gamma,t$, with exact uniform affine masks on both sides,
\begin{equation}\label{eq:etab}
 \left|C_f^{\rm unif}(\gamma,t)
 -\E_{F_{\mathrm{tab},\gamma}}\!\left[
  \id_{\flag}\id_{\Cal}(-1)^{\sigma_*+q_0+\mu\cdot\widehat\ell}
                 \right]\right|
 \le 2^k\,12S\tau+2^{1-\binom k2}.
\end{equation}
\end{claim}
\begin{proof}
Fix a shift $\zeta'$ of the monomial labels supported on $R$. Set
\[
 d=(\gamma,0,t,0,\zeta'),\qquad d'=(\gamma,1,t,0,\zeta').
\]
We first consider $d\ne0$. Choose any coordinate on which $d$ equals one and add that coordinate to $x_0$. Since $f+F_R$ does not involve $x_0$, this shear preserves the polynomial and maps $d$ to $d'$. By~\eqref{eq:ecov} we have $T_{f+F_R}(d)=T_{f+F_R}(d')$. The new direction changes $x_0$, which lets us transfer both the auxiliary shift $t$ and the coefficients $\mu$ into a linear change of variables. Specifically, set
\[
  A'(w)=(u,x_0,x+x_0t,z_c,\ell+x_0\mu),\qquad
  G(w)=F_{\mathrm{tab},\gamma}(A'w)+q_0x_0 .
\]
The direction $d'$ leaves $(u+x_0\gamma,x+x_0t,z_c)$ fixed and shifts the transformed label by $\zeta'+\mu$. Thus
\[
 \diff_{d'}G
  =\zeta'\cdot M_R(z_c)+q(u+x_0\gamma,x+x_0t)
  =\diff_{d'}(f+F_R).
\]
In this display $\zeta'$ is restricted to its supported coordinates in the first inner product. The second equality uses invariance of a derivative under its own direction. By \eqref{eq:ederiv} and \eqref{eq:ecov},
\[
  \left|T_{f+F_R}(d)-
       (-1)^{q_0}T_{F_{\mathrm{tab},\gamma}}(\gamma,1,0,0,\zeta'+\mu)\right|
  \le12S\tau .
\]

Put $d_R=k+\binom k2$. Expand the calibration indicator in its $d_R$ monomial bits by normalized Fourier inversion,
\[
 \id_{\Cal}=\sum_{\zeta'}c_{\zeta'}(-1)^{\zeta'\cdot\widehat\ell},\qquad
 c_{\zeta'}=2^{-d_R}\sum_{z_c\in\F^k}(-1)^{\zeta'\cdot M_R(z_c)} .
\]
The satisfying strings are exactly the $2^k$ distinct lists $M_R(z_c)$, since their linear entries determine $z_c$. Hence $|c_{\zeta'}|\le 2^{-\binom k2}$ and $\sum_{\zeta'}|c_{\zeta'}|\le2^k$. The same coefficients occur in the expansion of the calibration indicator in both experiments. Multiplying the preceding parity comparison by these coefficients and summing over nonzero directions gives an error at most $2^k 12S\tau$.

The only term for which the shear is unavailable has $\gamma=t=\zeta'=0$. Its expectations differ by at most two, so its contribution to the error is at most $2|c_0|$. Combining these estimates gives~\eqref{eq:etab}.
\end{proof}

\subsection{From calibration to consistency of all monomial labels}\label{sec:edefect}

In the table experiment let $y=\widehat\ell$ and let $v(y)=(v_U,v_X,v_R)$ be its linear coordinates. Define the alternating matrix $\Theta(y)$ over $\F$ by $\Theta_{ii}=0$ and
$\Theta_{ij}=\Theta_{ji}=y_{ij}+y_i y_j$ for $i<j$. This matrix records all inconsistencies between the quadratic labels and the products of the linear labels. Calibration checks only the principal block indexed by $R$. We will use the symmetries of the table experiment to show that the probability of passing this partial test with any nonzero entry of $\Theta(y)$ is small.

\begin{claim}[Symmetry including the flag]\label{claim:symmetry}
Fix $\gamma$ and take any invertible affine map
\[
  A(V)=A_0V+b,\qquad A_0=\begin{pmatrix}I&0\\ C&B_0\end{pmatrix},
  \qquad b=(\epsilon\gamma,b_1),\qquad \epsilon\in\F
\]
on the $m+a+k$ variables, splitting off the data block. In the table experiment, the distribution of
$(\id_{\flag},\sigma_*,v(y),\Theta(y))$ is invariant under
\[
    v(y)\longmapsto A(v(y)),\qquad
    \Theta(y)\longmapsto A_0\Theta(y)A_0^\T ,
\]
with the first two fields unchanged.
\end{claim}
\begin{proof}
Define the linear functional $L_y$ on polynomials of degree at most two by
$L_y(1)=1$, $L_y(V_i)=y_i$, and $L_y(V_iV_j)=y_{ij}$ for $i<j$. All products are reduced modulo $V_i^2=V_i$. The rule
$L_{A\cdot y}(p)=L_y(p\circ A)$ defines an affine transformation $A\cdot y=M_Ay+c_A$, with inverse induced by $A^{-1}$. In particular $M(A(V))=M_A M(V)+c_A$. The induced action on the linear labels is $v\mapsto A(v)$. The bilinear form on affine polynomials
\[
  (p,p')\longmapsto L_y(pp')+L_y(p)L_y(p')
\]
vanishes on constants in either input and has matrix $\Theta(y)$ on coordinate functions. Evaluating it on coordinates of $A$ gives the asserted conjugation rule.

To check invariance under this affine transformation, lift the map from $V$ to the larger register $w$. Denote the lifted map by $w\mapsto J_0w+b_2$ and set
\[
 (u,x_0,(x,z_c),\ell)\longmapsto
 \left(u,x_0+\epsilon,\ C(u+x_0\gamma)+B_0(x,z_c)+b_1,\ M_A^{-\T}\ell\right).
\]
The lifted map fixes $u$, is invertible, and acts on $(u+x_0\gamma,x,z_c)$ by $A$. Consequently, substituting this map into the table polynomial gives $F_{\mathrm{tab},\gamma}(w)+(M_A^{-1}c_A)\cdot\ell$. We apply~\eqref{eq:ecov} with the compensating linear term to cancel the extra summand. The decoded label becomes $M_A^{-1}(y+c_A)$. The bit $\sigma_*$ is unchanged, since $J_0$ fixes the direction $(\gamma,1,0,0,0)$ and the compensating term is supported on labels. The coupling also preserves the flag. This proves invariance under the inverse action and hence under the forward action as well.
\end{proof}

\begin{claim}[Probability of an undetected defect]\label{claim:defect}
For every $\gamma$,
\[
    \Pr_{F_{\mathrm{tab},\gamma}}[\flag,\Cal,\Theta(y)\ne0]\le10\cdot2^{-k}.
\]
\end{claim}
\begin{proof}
Choose $C$ uniformly and $B_0$ uniformly among invertible matrices, independently of each other and of the table experiment. Take $b=0$. For a fixed nonzero $\Theta$, the transformed $R$ block vanishes exactly when the last $k$ rows $z_i^\T$ of $A_0$ satisfy $z_i^\T\Theta z_j=0$ for every $i<j$.

First consider independent uniform rows $z_i^\T$. A nonzero off-diagonal entry of $\Theta$ gives an invertible principal submatrix of size two, so $\Pr[\Theta z_i=0]\le1/4$. If $i$ is the first index with $\Theta z_i\ne0$, every subsequent row must satisfy a nontrivial linear equation determined by $z_i$. Separating the case in which all rows lie in the kernel and summing over possible first indices, we obtain the upper bound
\[
 4^{-k}+\sum_{i=1}^k 4^{-(i-1)}2^{-(k-i)}
 \le5\cdot2^{-k}.
\]
The actual last $k$ rows of $A_0$ have the law of these independent rows conditioned on linear independence of their restrictions to the last $a+k$ coordinates. Indeed, every such ordered list admits the same number of invertible completions. The probability of the conditioning event is at least $1-\sum_{i=0}^{k-1}2^{i-a-k}\ge1/2$ because $a\ge1$. Conditioning therefore increases the bound by at most a factor of two. We may now average over the original sample of the table. Claim~\ref{claim:symmetry} preserves the joint law with the flag, and invertibility preserves the event $\Theta\ne0$. Thus the probability of passing calibration with a nonzero defect is at most $10\cdot2^{-k}$, even with the additional requirement that the flag be set.
\end{proof}

\hd{Extracting the coefficients}
For each $\gamma$ define the entries on one displaced diagonal by
\[
  W_{u,u+\gamma}
   =\E_{F_{\mathrm{tab},\gamma}}\!\left[
     \id_{\flag}\id_{\{\Theta(y)=0\}}\id_{\{v_U=u\}}(-1)^{\sigma_*}
      \right].
\]
Each ordered pair $(u,u')$ occurs for exactly one choice of $\gamma$, namely $u+u'$. The table experiments therefore define one matrix $W$ independently of $f$ and $t$.

Write $C_f$ for the same expectation as $C_f^{\rm unif}$ with the bounded affine sampler of Section~\ref{sec:measure}. Write $\Pr_F^{\rm bd}$ for probabilities in this version of the probe experiment. The table experiments defining $W$ continue to use uniform affine masks.

\begin{claim}[One comparison matrix]\label{claim:ecor}
We have $W=W^\T$ and $\sum_{u,u'}|W_{u,u'}|\le 2^m$. For $k\ge4$ the same $W$ satisfies, for every $f,\gamma,t$,
\begin{equation}\label{eq:ecor}
 \left| C_f(\gamma,t)
 -\sum_u W_{u,u+\gamma}\E_{x\leftarrow\F^a}
       (-1)^{\diff_{(\gamma,t)} f(u,x)}\right|
 \le \zeta,\qquad
 \zeta=2^k\,12S\tau+11\cdot2^{-k}.
\end{equation}
\end{claim}
\begin{proof}
By Claim~\ref{claim:symmetry}, translation by $(\gamma,0,0)$ exchanges $u$ and $u+\gamma$ while preserving the flag, the sign and the event of zero defect. Thus $W$ is real symmetric. For each $\gamma$, the events $v_U=u$ are disjoint, so the sum of the absolute values on that displaced diagonal is at most one. Summing over $\gamma$ gives $\sum_{u,u'}|W_{u,u'}|\le2^m$.

Translations by $(0,t',0)$ show that $v_X$ is uniform and independent of $(\id_{\flag},\sigma_*,v_U,\Theta(y))$. In the table expectation of~\eqref{eq:etab}, replacing the calibration indicator by the indicator of zero defect changes the value by at most $10\cdot2^{-k}$ by Claim~\ref{claim:defect}. On the event of zero defect we have $q_0+\mu\cdot y=q(v_U,v_X)$. Averaging over $v_X$ and grouping the remaining terms by $v_U$ now gives the sum in~\eqref{eq:ecor}.

To return to the actual sampler, couple the first successful draw of an invertible matrix to the exactly uniform sample. The expectation of the sign, multiplied by the two indicators, changes by at most twice the failure probability of the sampler, so $|C_f-C_f^{\rm unif}|\le2^{-k-1}$. For $k\ge4$ the exceptional Fourier term obeys $2^{1-\binom k2}\le 2^{-k-1}$. Adding these errors to the preceding bounds gives $\zeta$, uniformly over $f,\gamma,t$.
\end{proof}

\subsection{Product measurements and explicit quadratic forms}\label{sec:equad}

We now use the comparison matrix in two ways. First we recover the probabilities of individual product measurement outcomes, which will allow us to evaluate the history checks. Then we obtain a lower bound on quadratic forms by using probes that encode Boolean circuits.

For a basis string $\theta\in\F^m$, let $f_\theta=\sum_{\theta_i=0}u_ix_i$. In the experiment for $f_\theta+F_R$ with the bounded sampler, write $p_\theta(z)$ for the joint probability of $\flag$, successful calibration and the uncorrected product readout $z$. As in Section~\ref{sec:measure}, $z_i=\widehat x_i$ when $\theta_i=0$ and $z_i=\widehat u_i$ when $\theta_i=1$. Let $\Pi_z^\theta$ denote the product projector for outcome $z$.

\begin{claim}[Product measurements]\label{claim:ebasis}
For all $\theta$ and all $z$,
\begin{equation}\label{eq:ebasis}
                |p_\theta(z)-\tr(W\Pi_z^\theta)|\le\zeta .
\end{equation}
\end{claim}
\begin{proof}
For each parity $\omega\in\F^m$ take
$\gamma_i=\theta_i\omega_i$, $b_i=(1-\theta_i)\omega_i$ and $t=(b,0^{a-m})$. At the positions with $\theta_i=0$ only $x_i$ is shifted, and the other positions contribute no monomial to $f_\theta$. Hence the derivative is $b\cdot u$. The Fourier coefficient $\sum_z(-1)^{\omega\cdot z}p_\theta(z)$ equals $C_{f_\theta}(\gamma,t)$, which by~\eqref{eq:ecor} differs by at most $\zeta$ from
\[
 \sum_u(-1)^{b\cdot u}W_{u,u+\gamma}
 =\tr(WX^\gamma Z^b)
 =\sum_z(-1)^{\omega\cdot z}\tr(W\Pi_z^\theta).
\]
The last equality follows by decomposing the parity observable in the product basis. Fourier inversion expresses each probability as an average of the Fourier coefficients with signs, so the error remains at most $\zeta$.
\end{proof}

We next specify the class of vectors on which we will bound the quadratic form of $W$. A vector in this class can have exponentially many entries and each entry can involve exponentially many summands. We require a small circuit for a single summand given the entry index and a summation index.

\begin{definition}[Explicit vectors and matrices]\label{def:explicit}
A real vector $r$ indexed by $u\in\F^m$ is $L$-explicit if, for some integers $0\le e,b\le L$, its entries have the form
\[
   r(u)=2^{-e}\sum_{\omega\in\F^b}
                      \nu_0(u,\omega)(-1)^{\sigma_0(u,\omega)},
\]
with $\nu_0,\sigma_0$ bits computed jointly by at most $L$ Boolean gates (AND, XOR and NOT). A matrix is explicit in the same sense with two input indices.
\end{definition}

\begin{claim}[Quadratic forms of explicit vectors]\label{claim:epos}
Suppose $a\ge3L+1$. For every $L$-explicit vector $r$,
\begin{equation}\label{eq:epos}
           r^\T Wr\ge-2^{4L+m}\zeta .
\end{equation}
\end{claim}
\begin{proof}
For any polynomial $f(u,x)$ of degree at most three, let $v_f(u)=\E_x(-1)^{f(u,x)}$. We first bound the quadratic form on $v_f$. Average~\eqref{eq:ecor} over independent uniform shifts $\gamma,t$. By character orthogonality, averaging the observed sign gives the indicator that both decoded registers are zero. For each fixed $u$ and uniform $x$, the pair $(u',x')=(u+\gamma,x+t)$ is uniform and independent of $x$. Since the same $W$ serves every shift, the comparison term averages to
\[
 2^{-m}\sum_{u,u'}W_{u,u'}\,
     \E_{x,x'}(-1)^{f(u,x)+f(u',x')}
   = 2^{-m}v_f^\T Wv_f .
\]
Hence
\[
  0\le\Pr_{f+F_R}^{\rm bd}[\flag,\Cal,\widehat u=0,\widehat x=0]
     \le 2^{-m}v_f^\T Wv_f+\zeta.
\]

It remains to represent a scalar multiple of $r$ by a vector of this form. Let the circuit in Definition~\ref{def:explicit} have $G$ gates. Introduce a proposed output $p_i$ for each gate $i$. Its correct output $g_i$, evaluated on the input and the proposed outputs of preceding gates, is a polynomial of degree at most two. Let $p_\nu,p_\sigma$ denote the designated output wires, allowing constants and inputs as well. With one auxiliary bit $q_i$ for each gate and one further bit $z$, define the cubic polynomial
\[
 f_0=p_\sigma+\sum_i q_i(p_i+g_i)+z(1+p_\nu).
\]
Averaging $(-1)^{f_0}$ over $q_i$ enforces $p_i=g_i$, and averaging over $z$ enforces $p_\nu=1$. For each $u,\omega$ there is exactly one assignment to $p$ that satisfies the gate equations. It contributes the prescribed sign when $\nu_0=1$ and contributes zero otherwise. Thus averaging over $\omega,p$ gives $2^{e-G-b}r(u)$. The construction uses $b+2G+1\le3L+1\le a$ auxiliary bits. Removing the constant term of $f_0$ changes at most the global sign, so $v_{f_0}=\pm 2^{e-G-b}r$. Rescaling the bound $v_{f_0}^\T Wv_{f_0}\ge -2^m\zeta$ costs a factor $2^{2(G+b-e)}\le 2^{4L}$, proving~\eqref{eq:epos}.
\end{proof}

\hd{Uniformity of the comparisons}
The averages over shifts and the Fourier expansion of the calibration indicator occur only in the analysis. For a computational comparison, a reduction fixes one direction, one pair of masks, one frame and one change of a physical bit. Each has a polynomial-length description. The bound for the chosen circuit size applies uniformly over these choices. In particular, the reduction need neither enumerate all shifts nor condition on passing a prefix.

\subsection{Transferring the history gap}\label{sec:etransfer}

For a NO label, Lemma~\ref{lem:history} gives $2gI\preceq\HH\preceq I$. Set $\Gamma=\HH-gI$, so $gI\preceq\Gamma\preceq I$. To transfer the history gap to the matrix $W$, we want a lower bound on $\tr(WD_0\Gamma D_0^\T)$. If we could apply Claim~\ref{claim:epos} to every row of $\sqrt{\Gamma}D_0^\T$, the desired estimate would follow by summing the resulting quadratic forms. We therefore approximate the square root by a polynomial whose rows, after multiplication by the frame, have explicit descriptions. Following~\cite[Theorem~10]{CakQ}, choose
\[
       E=E'+3m+3,\qquad J=\lceil E/g\rceil,\qquad
       Y=I-\sum_{j=1}^J b_j(I-\Gamma)^j,\qquad
       b_j=2^{1-2j}\frac1j\binom{2j-2}{j-1}.
\]
The $b_j$ are positive dyadic rationals, since $j^{-1}\binom{2j-2}{j-1}$ is the difference of the adjacent binomial coefficients $\binom{2j-2}{j-1}-\binom{2j-2}{j}$. The binomial expansion $\sqrt{1-z}=1-\sum_{j\ge1}b_jz^j$ for $0\le z<1$ shows $\sum_j b_j\le1$ by letting $z$ increase to one. On $0\le z\le1-g$ the discarded tail is at most $(1-g)^{J+1}\le e^{-gJ}$. Both the full square root and the truncated expression lie in $[0,1]$, so the spectral theorem gives
\[
                     \norm{Y^2-\Gamma}_{\op}\le2e^{-gJ}.
\]

\begin{claim}[Size of the test vectors]\label{claim:esize}
There is a polynomial $L$ determined by the original history circuit bounds and $E'$ for which every row of $Z_0=Y D_0^\T$ is $L$-explicit, uniformly over labels and frames.
\end{claim}
\begin{proof}
Call the summation index in Definition~\ref{def:explicit} a path. We construct a Boolean circuit that evaluates one summand given its path. We start with a check diagonal in a product basis whose Hadamard positions form the set $S_0$. Each entry of its violation projector is a sum over measurement strings $z$ of the product of the two basis coefficients and the violation indicator. At each standard basis position the circuit checks that both indices $u,u'$ agree with $z$. The remaining positions contribute the sign $(-1)^{(u+u')_{S_0}\cdot z_{S_0}}$ and the normalization $2^{-|S_0|}$. Thus every violation projector has a circuit of polynomial size for its summands. The average over $B$ checks has a dyadic denominator because $B$ is a power of two. The shift $g=1/(64B^3)$ is also dyadic, and the entries of a Pauli matrix lie in $\{0,1,-1\}$ with efficient tests for the value and sign.

For a product of two matrices, a path specifies an intermediate index and a path for each factor. The circuit adds the normalization exponents, multiplies the validity bits and takes the XOR of the sign bits. For a sum with dyadic coefficients, first express all summands over a common denominator. The path specifies a term index and a binary counter. Requiring the counter to be less than the absolute numerator gives that term its correct multiplicity. The circuit incorporates the sign of the numerator and requires unused path bits to be zero. Applying these rules to a product of $J$ factors contributes $m$ bits per intermediate index, and both the path length and the normalization exponent are bounded by $J$ times polynomial bounds for one factor and one index.

For clarity, suppose the representation of $I-\Gamma$ has denominator $2^d$. The coefficients $b_j$ have common denominator $2^{2J}$ with at most $2J+1$ numerator bits. We can therefore use $2^{Jd+2J}$ as the common denominator for $Y$. A path first selects $j\in\{0,\ldots,J\}$. For $j\ge1$ it specifies $j$ paths for $I-\Gamma$ together with their intermediate indices, and it has multiplicity $(2^{2J}b_j)2^{(J-j)d}$. The term at $j=0$ is the identity, with multiplicity $2^{Jd+2J}$ when the indices coincide. A counter of $Jd+2J+1$ bits suffices for either case. All integers involved have polynomial bit length in $J$ and the public bounds. Multiplying by $D_0^\T$ and fixing the row index now gives the desired representation. Counting the path bits, the normalization exponent and the Boolean gates gives a common polynomial bound $L$ without computing any eigenvectors of $\HH$.
\end{proof}

\begin{proof}[Completion of the proof of Lemma~\ref{lem:energy}]
Choose $E,J$ as above, then $L$ by Claim~\ref{claim:esize}. Fix
\[
   a=\max\{m,3L+1\},\qquad k=4L+m+E+5.
\]
These choices determine $N,S$ through the layout in Section~\ref{sec:measure}. We can now set the local precision so that $12S\tau\le 2^{-2k}$. By~\eqref{eq:ecor} we have $\zeta\le12\cdot2^{-k}$, which gives both $\zeta\le 2^{-E}$ and $2^{4L+m}\zeta\le2^{-E}$. Write $\epsilon_0=2^{m-E}$. Applying~\eqref{eq:epos} to each of the $2^m$ rows of $Z_0$ and summing yields $\tr(W Z_0^\T Z_0)\ge-\epsilon_0$. To control the approximation error, observe that for every real matrix $M'$,
\[
 |\tr(WM')|
 \le\sum_{u,u'}|W_{u,u'}|\max_{u,u'}|M'_{u,u'}|
 \le2^m\norm{M'}_{\op}.
\]
Since $D_0$ is real orthogonal, conjugation by $D_0$ preserves the operator norm. Using $Z_0=YD_0^\T$ and the approximation bound for $Y^2$, we obtain
\begin{align*}
  \tr(WD_0\HH D_0^\T)-g\tr(W)
   &=\tr(W Z_0^\T Z_0)-\tr\big(W D_0(Y^2-\Gamma)D_0^\T\big)\\
   &\ge-\epsilon_0-2^{m+1}e^{-gJ}\ge-3\epsilon_0 .
\end{align*}

\hd{Summing over frames}
Let $M_0$ be the joint probability of $\flag$ and successful calibration, and let $V_0$ be the probability of these two events together with a violation of the history check after frame correction. Both probabilities average over the uniform choice of check. For a fixed check $j$ with product basis $\theta(j)$, the joint probabilities of the flag, calibration and each uncorrected readout $z$ are $p_{\theta(j)}(z)$. Indeed, by the description of $\mathcal D_v$ in Section~\ref{sec:flag}, checks with identical bases give the same distribution before their predicates are applied.

Let $\mathcal V_j$ be the set of uncorrected outcomes that violate check $j$ after the frame flips are removed. The frame permutes the basis vectors up to phases, so
\[
    \sum_{z\in\mathcal V_j}\Pi_z^{\theta(j)}=D_0(I-P_j)D_0^\T .
\]
For each check we sum~\eqref{eq:ebasis} over all readouts to estimate $M_0$ and over $\mathcal V_j$ to estimate $V_0$, and then average over $j$. There are at most $2^m$ terms in each sum, with the same matrix $W$ for every check. Since $2^m\zeta\le\epsilon_0$, this gives
\[
  |M_0-\tr W|\le\epsilon_0,\qquad
  |V_0-\tr(W D_0\HH D_0^\T)|\le\epsilon_0 .
\]
Each check contributes its joint probability with weight $1/B$. This computation allows the flag to be correlated with the check. Combining the two estimates with the energy bound gives
\[
  V_0\ge\tr(W D_0\HH D_0^\T)-\epsilon_0
      \ge g\tr(W)-4\epsilon_0\ge g M_0-5\epsilon_0 .
\]
The mass of flagged passes is at most
\[
      M_0-V_0\le(1-g)\Pr[\flag]+5\epsilon_0 .
\]
Each of the $4^m$ frames may have its own comparison matrix. The events $\{\beta=1,D=D_0\}$ nevertheless partition $\{\beta=1\}$ in the same all-$Z$ experiment. Summing over frames and using $5\cdot4^m\epsilon_0\le2^{-E'}$ proves the lemma.
\end{proof}

\subsection{Iterating without postselection}

Return to the prefix experiments of Section~\ref{sec:extract}. Write $a_i$ for the probability of passing the prefix test in the all-$Z$ experiment for round $i$. The comparison in that section gives $p_i\le a_i+H\tau$. Moreover, $\Pr[\beta=1]=p_{i-1}$ in this experiment. Indeed, all target tap and phase instructions are zero from round $i$ onward, the measurement modes retain their original joint distribution, and the flag tests only the syntax and the earlier verdicts. The arbitrary mode vectors were used solely in the proof of the comparison. It follows from~\eqref{eq:prefix-flag} and Lemma~\ref{lem:energy} that
\[
 p_i\le a_i+H\tau\le(1-g)p_{i-1}+H\tau+e_K+2^{-E'}.
\]
Since $p_0\le1$, iteration gives
\[
 p_R\le (1-g)^R+
 (H\tau+e_K+2^{-E'})\sum_{i=0}^{R-1}(1-g)^i .
\]
Fix a polynomial size bound. Let $p_{\rm dis}$ be the supremum, over all fixed NO labels and selection procedures of that size, of the probability of returning an accepting proof for the chosen label with the original setup and the suppressed oracle. Set $p_{\rm dis}=0$ if there are no NO labels. The cost of replacing the target tape enters only once, in passing from the original expected score to $p_R$. Using $(1-g)^R\le e^{-gR}$ and bounding the geometric sum by $R$, we conclude that
\begin{equation}\label{eq:disabled}
 p_{\rm dis}\le H\tau+\xi_{\rm p}+e^{-gR}
             +R\bigl(H\tau+e_K+2^{-E'}\bigr).
\end{equation}
The bound holds uniformly over the target label and all procedures of the prescribed size. In particular, a selection procedure may stop a quantum algorithm at a designated query and measure its input registers. Both the target and the stopping index can be fixed independently of the setup coins. If the bound failed for some such choice at infinitely many lengths, nonuniform advice could specify a violating choice at each of those lengths. The reduction need never decide whether a given statement is a NO instance.

\nextsec{Restoring the verification oracle}\label{sec:restore}

It remains to allow queries at the target label and to let the prover choose its final statement after interacting with the verifier. For any fixed target, the two oracles differ only on accepting proofs for that label. A measurement of a query to the suppressed oracle converts the probability of reaching this subspace into the success probability of a selection procedure. This observation lets us use~\eqref{eq:disabled} for every query in the computation.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:compiler}]
Fix a NO label $y^*$. For a given setup, write $O=O_{\sk}$ for the verification oracle and $O'$ for the oracle with the answer at $y^*$ suppressed. Let $D_*$ be the projector onto query inputs $(y^*,\pi)$ satisfying $\ver(\sk,y^*,\pi)=1$, tensored with the identity on the answer and work registers. The oracles agree on the orthogonal complement of this subspace. Since both are unitary, every state vector $\psi$ satisfies
\[
              \norm{(O-O')\psi}\le2\norm{D_*\psi}.
\]

Consider a purified execution of the adversary, including a purification of its advice. We can pad the computation to $Q$ calls by making each unused call on a spare register with its answer bit in $\ket+$, on which either oracle acts trivially. Let $\psi'_j$ be the state immediately before call $j$ in the execution with $O'$.

A selection procedure can stop at this point and measure the label and proof registers. It returns the measured proof if the label is $y^*$ and abstains otherwise. The procedure needs no information about the verdict on this proof. Its expected score is exactly $\E\norm{D_*\psi'_j}^2$, where the expectation is over setup. Choose the polynomial size bound in~\eqref{eq:disabled} large enough to accommodate each of these procedures as well as the analogous procedure that measures the final output. Each expected score is then at most $p_{\rm dis}$.

Let $\psi,\psi'$ denote the final states with $O,O'$, respectively, and let $F_*$ project onto winning outputs at $y^*$. Starting with the suppressed execution, restore the calls in reverse order. When we restore call $j$, its input is still $\psi'_j$ because all preceding calls use $O'$. All subsequent operations coincide in the two executions being compared. Hence the final state vectors differ in norm by at most $2\norm{D_*\psi'_j}$.

To average this comparison over setups, take the direct sum of the state spaces over all choices of setup coins and weight each vector by the square root of the probability of those coins. In each summand apply the corresponding projector $F_*$. The triangle inequality gives
\[
 \left(\E\norm{F_*\psi}^2\right)^{1/2}
 \le\left(\E\norm{F_*\psi'}^2\right)^{1/2}
      +2\sum_{j=1}^{Q}\left(\E\norm{D_*\psi'_j}^2\right)^{1/2}
 \le (2Q+1)\sqrt{p_{\rm dis}}.
\]
The real execution on the left is the same for every choice of $y^*$. The events of outputting each of the at most $2^b$ different NO labels are disjoint. Squaring the last bound and summing over those labels therefore gives
\begin{equation}\label{eq:all}
       \Pr[\text{accepted NO output}]\le 2^b(2Q+1)^2p_{\rm dis}.
\end{equation}
The suppressed execution can be different for every target, which is why we account for the full label length $b$ when choosing the precision.

\hd{Choice of parameters}
Set $D_{\rm err}=b+3\lambda+8$, $R=\lceil D_{\rm err}/g\rceil$ and $E'=D_{\rm err}+\lceil\log_2 R\rceil+3$. Choosing $K=16(E'+1)$ makes each of the two terms in $e_K$ at most $2^{-(E'+1)}$, since $(3/4)^4<1/2$. We choose $E,J$ and then $L,a,k,N,S$ as in Lemma~\ref{lem:energy}. At this point the counts $H$ and $K_{\rm prep}$ of Section~\ref{sec:protocol} are fixed, including both alternatives for each tap and all phase layers. In particular, neither count depends on the lengths of the cryptographic records. We require
\[
 H\tau\le 2^{-E'},\qquad 12S\tau\le2^{-2k},\qquad
 \xi_{\rm p}\le2^{-E'},\qquad K_{\rm prep}\sqrt\nu+\epsilon_{\rm synth}\le2^{-6\lambda}.
\]
Recall that $\tau=(1+d_{\rm sw})^H\xi$. It suffices to instantiate both primitives at precision
\[
\begin{aligned}
 p={}& H\lgc{1+d_{\rm sw}}+2k+E'+12\lambda\\
   &+\lgc{12S+1}+\lgc{H+1}+2\lgc{K_{\rm prep}+1}+6 .
\end{aligned}
\]
Indeed, the first term in $p$ compensates for the factor $(1+d_{\rm sw})^H$ in $\tau$. The remaining terms ensure the desired bounds on $H\tau$ and $12S\tau$, and we have $\xi_{\rm p}\le 2^{-p}$. Finally $K_{\rm prep}2^{-p/2}\le 2^{-6\lambda-1}$, so we can meet the last requirement by implementing the remaining gates with total trace error at most $2^{-6\lambda-1}$.

In~\eqref{eq:disabled}, the term $e^{-gR}$ is at most $2^{-D_{\rm err}}$ and the remaining terms sum to at most $(2+3R)2^{-E'}<2^{-D_{\rm err}}$. Thus $p_{\rm dis}\le 2^{-b-3\lambda}$. Substituting into~\eqref{eq:all} bounds the soundness error by $(2Q+1)^2 2^{-3\lambda}$, which is at most $2^{-\lambda}$ for every polynomial $Q$ and all sufficiently large $\lambda$.

For completeness, substituting $\epsilon_{\rm amp}=2^{-12\lambda}$ in Lemma~\ref{lem:complete} gives $\eta\le(2R+1)2^{-6\lambda}$. Since $R$ is polynomially bounded, $\eta+2\sqrt\eta\le 2^{-\lambda}$ for all sufficiently large $\lambda$.

\hd{Efficiency}
We first fix the parameters of the tape generator and then those governing the security and repetition of each helper. A single polynomial in the latter parameters bounds the lengths of local records, replies and caches, as well as the time for a local decoding operation. Each controller computes each earlier mode once, retaining the result for subsequent uses. It consults at most $H$ earlier keys, using the supplied caches. Thus the private input length and the compiled program size are polynomial in the public bounds and local security parameters. The public computation also evaluates the caches once in dependency order. No controller needs to expand an earlier encrypted program.

Lemma~\ref{lem:prop} shows that each individual reduction has polynomial size. The precision chosen above absorbs the geometric factor in the number of comparisons. All parameters are uniform in the public bounds and independent of the number $Q$ of verification queries.
\end{proof}

\subsection{Simulating an honest proof with the setup coins}

We conclude with a consequence of the description of accepting branches in Section~\ref{sec:phase}. A party that knows the coins of an honest setup can sample the distribution of accepting records in the ideal execution without a witness. When the honest proof is likely to pass, this also gives a good approximation to its full distribution. The sampler requires private setup information, so the statement concerns honest proofs and gives no zero-knowledge guarantee against a malicious verifier.

\begin{corollary}[Simulation given honest setup coins]\label{cor:sim}
There is a quantum polynomial-time sampler whose only inputs are the setup coins and a label. For every supported setup, valid label and supplied state, the statistical distance between the distribution of the sampler's output and that of the honest classical proof is at most
\[
 \Pr[\text{honest rejection}]+2(K_{\rm prep}\sqrt\nu+\epsilon_{\rm synth})+\epsilon_{\rm sim},
\]
where $\epsilon_{\rm sim}$ is the sampler's gate synthesis error and can be made negligible.
\end{corollary}
\begin{proof}
Fix the setup coins and the label. In the ideal execution, the product of the pass projectors is fixed once we cancel the successive Pauli frames. By Lemma~\ref{lem:coherence}, every accepting branch applies this same product up to a final frame and a scalar. The squared moduli of the scalars define a common distribution $S$ on the records, independent of the supplied state.

To sample $S$, we reconstruct the keys from the setup coins and generate the records one round at a time. Within each round we follow the order of the honest prover's operations so that every required address is available when the sampler reaches it.
\begin{enumerate}
\item At each helper call, run the preparation at its prescribed address, discard the returned qubit and retain the reply and its prediction. For both the forward and the backward cubic gates, sample the Bell bits uniformly.
\item Draw the selected table values according to Lemma~\ref{lem:coherence} and convert them to the corresponding reported bits using the predictions. Draw the unselected reports, mask frequencies and Bell bits of the phase corrections uniformly.
\item To sample the auxiliary outcome $z$, write $o(r)+o(r')=(o_u,o_v)$ as in Lemma~\ref{lem:unread}. Prepare $\ket+^{\otimes(N-m)}$ on the auxiliary wires, apply the phase $(-1)^{o_v\cdot v+\diff_\phi F'(0,v)}$ and measure in the Hadamard basis. The Fourier calculation preceding~\eqref{eq:algback} shows that choosing $u=0$ gives exactly the same outcome distribution as every other data word.
\item Compute the outgoing frame from the sampled record and use it as the incoming frame of the next round.
\end{enumerate}
The sampler outputs the concatenation of the records. The normalization in Lemma~\ref{lem:coherence} ensures that the procedure defines a probability distribution even if the ideal acceptance probability is zero.

Let $a$ be the ideal acceptance probability, given for pure states by~\eqref{eq:alghonest}. By the branch formula for pure states and linearity for mixed states, the ideal transcript has distribution $aS+(1-a)R_0$ for a distribution $R_0$ on rejecting transcripts, chosen arbitrarily if $a=1$. Its statistical distance from $S$ is $(1-a)\operatorname{SD}(R_0,S)\le 1-a$.

Lemma~\ref{lem:ideal-distance} bounds the statistical distance between the actual and ideal transcripts by $K_{\rm prep}\sqrt\nu+\epsilon_{\rm synth}$. It also bounds the difference of the two rejection probabilities by the same quantity. Applying the first bound to the transcript distribution and the second to $1-a$, and adding the sampler's synthesis error $\epsilon_{\rm sim}$, proves the corollary.
\end{proof}

\clearpage
\part{Cryptographic constructions}
\section{Rows and puncturable tapes from the weak PRF}\label{sec:rows}

We first derive a common ingredient for both primitives in Theorem~\ref{thm:compiler}. We call a list of group elements a \emph{row}. To an observer, the entries of the row appear independent and uniform. The sampler, however, knows a character that takes a value close to zero on every entry and a value of $1/2$ on a distinguished public element. We use this character to bound the number of subset sums of a row when constructing puncturable tapes. In Section~\ref{sec:eval}, it will serve as a decryption key.

The length of the row can be much larger than the number of examples in Definition~\ref{def:weak}. We obtain this flexibility by evaluating independent keys on a common set of points. The points satisfy short linear relations that give rise to the private characters. The proof below shows both why these relations are hidden and how a deterministic check at setup enforces the required phase bound.

Throughout this and the next two sections, $m=M\ell$ denotes the bit length of an element of $G=\mathbb Z_q^M$. We write $\bits$ for the map that concatenates the $\ell$-bit expansions of the coordinates in a fixed order. We regard the elements of a list $A$ as columns, so that $Au$ denotes their linear combination with integer coefficients $u$. Each character $\theta\colon G\to\mathbb T=\mathbb R/\mathbb Z$ is specified by $M$ residues. Its value is the inner product modulo $q$ divided by $q$.

\begin{lemma}[Rows with a checked phase bound]\label{lem:rows}
Suppose Assumption~\ref{ass:weak} holds and let $k_0$ be either $1$ or $\lceil n^{1/4}\rceil$. For any polynomially bounded length $T$, an efficient sampler produces a public row $A\in G^T$ and private characters $\theta_1,\ldots,\theta_{k_0}$. The distribution of $A$ is subexponentially indistinguishable from uniform on $G^T$. There are public elements $\Delta_j$ of order two, called markers, and a fixed rational constant $\epsilon>0$ such that every output of the sampler satisfies
\[
       \theta_h(\Delta_j)=\mathbf{1}_{h=j}/2,\qquad
       \max_{h,i}\distc{\theta_h(A_i)}\le\tau_m=m^{-2-\epsilon}.
\]
\end{lemma}
\begin{proof}
By \eqref{eq:threshold} we may choose positive rationals $\beta,\kappa$ satisfying $c_0/\alpha<\beta$ and $\beta+d+5/2+3\kappa<c_0$. Let $W=2^{\lfloor\beta\log_2 n\rfloor}$ and $D=M-k_0-1$. For sufficiently large $n$ we have $2\le W<q$ and $D>n$. We sample $D+1$ independent uniform points $a_0,\ldots,a_D\in\mathbb Z_q^n$. For each $h\in[k_0]$ and $i\in[D]$, we independently choose a uniform integer in $[-W/2,W/2)$ and multiply it by an independent uniform sign to obtain $r_{hi}$. For each $h$ we append one more point
\[
                a_{*,h}=a_0+\sum_{i=1}^D r_{hi}a_i .
\]
The $j$-th column $A_j$ contains the evaluations of the weak PRF at all $M$ points under key $j$. We use independent keys for different columns and fresh randomness for every evaluation. Define
\[
 \theta_h(z)=\frac{z_{*,h}-z_0-\sum_{i=1}^D r_{hi}z_i}{q}\pmod1,\qquad
 \Delta_j=(q/2)e_{*,j}.
\]
Here $e_{*,j}$ is the unit vector at the $j$-th appended position. The identities for the markers follow immediately. The sampler keeps the points, coefficients, keys and characters private.

\paragraph{Pseudorandomness of the public row.}
We first analyze the sampler before it checks the phases. Consider one appended point and condition on the signs in its definition. To bound the collision probability given the base points, draw two independent coefficient vectors with those signs. Each coordinate is uniform on an interval of $W$ consecutive integers. The vectors agree with probability $W^{-D}$. If they differ, let $v$ be the smallest $2$-adic valuation of a nonzero coordinate difference. Then $v<\log_2 W$. Over the random base points, the difference of the two linear combinations is uniform in $2^v\mathbb Z_q^n$, since one coefficient difference is $2^v$ times a unit and all others are divisible by $2^v$.

For each $v<\log_2 W$, the probability that all coordinate differences are divisible by $2^v$ is $2^{-vD}$. Multiplying this bound by the probability $(2^v/q)^n$ of a collision for a fixed minimum valuation $v$, we obtain the following upper bound on the expected conditional collision probability
\[
 W^{-D}+q^{-n}\left(1+\sum_{v=1}^{\log_2 W-1}2^{-(D-n)v}\right).
\]
Cauchy--Schwarz now bounds the expected statistical distance from uniform by
\[
 \frac12\sqrt{q^nW^{-D}+\sum_{v\ge1}2^{-(D-n)v}}.
\]
This is $2^{-\Omega(n)}$ since $D=\alpha n-o(n)$, $\alpha\beta>c_0$ and $\alpha>1$. The appended points are independent conditional on the base points. We can therefore replace the entire list by $M$ independent uniform points at a cost of at most $k_0 2^{-\Omega(n)}$.

We next replace the $T$ columns one at a time. The reduction takes the $M$ inputs from its weak PRF challenge and uses the corresponding outputs for the column under consideration. It fills the preceding columns with independent uniform entries and evaluates fresh keys on the same inputs for all subsequent columns. The reduction uses exactly $M$ examples under the challenge key, regardless of $T$.

\paragraph{Bounding the phases.}
The defect bound of Definition~\ref{def:weak} lets us compare each randomized function with an additive map. To see this, fix a key and a reference random tape, and write $F$ for the resulting deterministic map. Let $u(x,y)$ be the centered integer representative of $F(x)+F(y)-F(x+y)$. Its absolute value is at most $E$. The identity
\[
       u(x,y)+u(x+y,z)=u(x,y+z)+u(y,z)
\]
holds modulo $q$ by cancellation, and hence over the integers since $4E<q$ for large $n$. Averaging over uniform $z$ and setting $\psi(x)=\mathbb E_z u(x,z)$ gives $u(x,y)=\psi(x)+\psi(y)-\psi(x+y)$. Thus $F-\psi$ is additive into $\mathbb R/q\mathbb Z$. Since $|\psi(x)|\le E$ and changing one tape in the defect inequality changes the evaluation by at most $2E$ in circular distance, every supported evaluation lies within $3E$ of this additive map.

We use the map only in the analysis. Condition on the base points, keys and evaluations at the base points, leaving the coefficients and their signs random. The additive terms cancel in the numerator of $\theta_h(A_j)$. The total error at $a_0$ and $a_{*,h}$ is at most $6E$, even though $a_{*,h}$ depends on the coefficients. The remaining error is a sum $\sum_i r_{hi}b_i$ with fixed $|b_i|\le3E$. Its summands are independent and centered, and each lies in an interval of length at most $3EW$. By Hoeffding's inequality~\cite{Hoe63}, the absolute value of this sum is at most $3EW\sqrt D\,n^\kappa$ except with probability $2\exp(-2n^{2\kappa})$. For $E=0$ the sum vanishes identically. Consequently, the distance of the phase from zero is bounded by
\[
          (6E+3EW\sqrt D\,n^\kappa)/q=O(n^{-2-2\kappa})
                        \le m^{-2-\epsilon}
\]
for sufficiently large $n$, where we take $\epsilon=\kappa$. A union bound over the $k_0T$ phases gives the desired probability estimate.

\paragraph{Enforcing the bound at setup.}
The sampler checks every phase and replaces the entire row by zeros if any check fails. It retains the same characters, which always satisfy the marker identities. For $\epsilon=u/v$ and centered phase numerator $z$, the check amounts to the integer inequality $|z|^v m^{2v+u}\le q^v$. In particular, the sampler runs in polynomial time on every tape. Coupling it to the unchecked sampler with the same coins shows that the replacement changes the distribution by at most the failure probability. The total distinguishing advantage is therefore at most the sum of the $T$ weak PRF advantages, $k_0 2^{-\Omega(n)}$ for replacing the points, and $2k_0T\exp(-2n^{2\kappa})$ for the check.
\end{proof}

We next use the private characters to construct puncturable tapes. The proof uses the following form of the leftover hash lemma, which accounts for the information revealed by a subset sum.
\begin{lemma}[Universal hashing]\label{lem:universal}
Let $(X,Z)$ be a pair of classical random variables. Independently sample a function $h$ into a set of size $N$, with collision probability at most $1/N$ on every two distinct inputs. The statistical distance between $(Z,h,h(X))$ and $(Z,h,U)$ for independent uniform $U$ in the range space is at most
\[
             \frac12\sqrt{N\,\mathbb E_z\max_x\Pr[X=x\mid Z=z]}.
\]
\end{lemma}
\begin{proof}
Condition on $Z=z$ and write $p_x=\Pr[X=x\mid Z=z]$. Two independent samples of this conditional law have equal hashes with probability at most $1/N+\sum_xp_x^2$, averaged over $h$. This probability equals the mean squared $\ell_2$ norm of the conditional output distribution for fixed $h$. Subtracting $1/N$ gives its mean squared distance from uniform. Cauchy--Schwarz bounds its $\ell_1$ distance by $\sqrt N$ times its $\ell_2$ distance. Averaging over $h,z$ and using $\sum_xp_x^2\le\max_xp_x$ proves the claim.
\end{proof}

\begin{lemma}[Puncturable tapes]\label{lem:tape}
The rows of \cref{lem:rows} yield puncturable tapes satisfying Definition~\ref{def:tape} with subexponentially small distinguishing advantage for arbitrary polynomial label and tape lengths.
\end{lemma}
\begin{proof}
We first construct a pseudorandom generator and then apply the tree construction of Goldreich, Goldwasser and Micali~\cite{GGM86} with puncturing as in~\cite{KPTZ13,SW14}. Let $k_0=\lceil n^{1/4}\rceil$, $L=\lfloor k_0/8\rfloor$ and $s_0=m+2L$. The public parameters consist of independent uniform $B\in G^{s_0}$ and $Y\in\mathbb F_2^{4L\times s_0}$. On a uniform binary seed $u$ of length $s_0$, the generator outputs
\[
                 (\bits(Bu),Yu)\in\{0,1\}^{s_0+2L},
\]
where the second product is over $\mathbb F_2$.

\paragraph{Security of the generator.}
We replace $B$ by a checked row, keeping its characters private. Let $\mathcal S$ be the set of binary subset sums of this row. The $2^{k_0}$ translates of $\mathcal S$ by subset sums of the markers are disjoint. Indeed, the difference of two distinct marker sums has phase $1/2$ under some character, whereas the phase of a difference of binary sums is at distance at most $s_0\tau_m<1/2$ from zero under every character. Consequently $|\mathcal S|\le 2^{m-k_0}$. For fixed $B$, the optimal probability of guessing $u$ given $Bu$ is $|\mathcal S|2^{-s_0}$, since each nonempty fiber contributes $2^{-s_0}$.

For distinct $u,u^{\prime}$ the vector $Y(u-u^{\prime})$ is uniform. Lemma~\ref{lem:universal} thus lets us replace $Yu$ by uniform at cost at most $2^{(4L+m-k_0-s_0)/2}/2$. We then restore uniform $B$. The map $u\mapsto Bu$ is universal for uniform $B$, since one coordinate of the difference of any two distinct binary seeds is a unit modulo $q$. A second application of Lemma~\ref{lem:universal} lets us replace $\bits(Bu)$ by uniform at cost at most $2^{(m-s_0)/2}/2$. Both statistical errors are subexponentially small, and each change of $B$ costs one application of Lemma~\ref{lem:rows}.

\paragraph{Expansion and puncturing.}
At every iteration we sample fresh public parameters, retain $2L$ bits and use the remaining $s_0$ bits as the next seed. To obtain $t$ bits we run $j=\max\{1,\lceil(t-s_0)/(2L)\rceil\}$ iterations, concatenate the retained blocks and the final seed, and take the first $t$ bits. Replacing the outputs of successive iterations by uniform strings in chronological order ensures that the seed at each comparison is uniform and independent of the earlier retained blocks.

For $b$-bit labels, we start with a uniform secret root seed of $s_0$ bits independent of all public parameters. At each internal node we expand the seed to twice its length and use the next label bit to choose a half. Nodes at the same depth share public parameters. Different depths and the final expansion at the leaf use independent parameters. A punctured key contains the public parameters, the target label and the sibling seeds along its path. Any other label diverges from this path at a unique first position, so the corresponding sibling seed suffices for exact evaluation.

In the punctured view we replace each expansion along the target path by a pair of uniform seeds, proceeding from root to leaf, and finally replace the target tape by a uniform string. At each step the path seed is uniform and independent of the siblings already released. We then reverse the internal replacements, keeping the target tape independent. The resulting distribution has the original sibling marginal. This proof uses at most $2b+1$ expansion comparisons, since the punctured view requires no other node at the challenged depth.

For precision $p$, take $n$ to be the next power of two above $(\lambda+p+1)^a$ for a sufficiently large fixed integer $a$. In fact, each single-step error is bounded by a fixed polynomial times $2^{-n^{\gamma_0}}$ for some $\gamma_0>0$, by Lemma~\ref{lem:rows} and the two distance bounds above. For any $a>1/\gamma_0$ the product of this error with the polynomial number of steps is at most $2^{-p}$ eventually. The exponent $a$ can be fixed independently of the degrees of the label and tape lengths.
\end{proof}

\section{Compact evaluation with deterministic correctness}\label{sec:eval}

We now use the private character from Lemma~\ref{lem:rows} to evaluate a hidden Boolean circuit. We first adapt the binary decomposition technique of~\cite{GSW13,BV14} to branching programs. Assigning a disjoint block of a row to every private vertex lets us hide all the tests in a single comparison. Correctness depends only on the length of a path, even when the graph has many more vertices. We then apply this construction to the decryption step at each gate of a circuit. This keeps the final decryption cost independent of the circuit size.

\subsection{One block for each private vertex}

Let $\Gamma$ be the list of the $m$ place values $2^b e_i$ of $G$ in the order of the binary expansion, so $\Gamma\bits(C)=C$. Consider a binary branching program with a public acyclic graph. Each internal vertex tests one public or private bit. Write $V$ for the set of vertices testing private bits and suppose that at most $D$ such vertices lie on any path.

We draw a checked row of length $m|V|$ with a single character $\theta$ and marker $\Delta$. We partition it into disjoint blocks $Z_u$ of $m$ columns, one for each $u\in V$. If vertex $u$ tests the private bit $b_u$, we publish only the shifted block
\begin{equation}\label{eq:block}
                     Q_u=Z_u+b_u\Gamma .
\end{equation}
The unshifted blocks remain private, and even vertices testing the same bit receive distinct blocks. Given a terminal value $\gamma\in G$, the evaluator assigns $0$ and $\gamma$ to the two sinks and proceeds in reverse topological order. At a public vertex it copies the value of the selected child. At a private vertex with child values $C_{u,0},C_{u,1}$ it computes
\begin{equation}\label{eq:select}
         C_u=C_{u,0}+Q_u\bits(C_{u,1}-C_{u,0}).
\end{equation}
The evaluator returns the value at the source.

\begin{lemma}[Path bound and hiding]\label{lem:block}
Suppose that the original branching program outputs $v$ on a given input. For every key in the support of setup and every $\gamma$, the value $C$ at the source satisfies
\[
                  \distc{\theta(C-v\gamma)}\le Dm\tau_m .
\]
If the reduction has no other use for the character, it can change all private bits at a cost of two applications of Lemma~\ref{lem:rows}. This holds jointly for polynomially many programs sharing one character and using disjoint blocks, even if the distinguisher knows both assignments. We require the assignments and auxiliary information to be independent of the row.
\end{lemma}
\begin{proof}
Substituting $d_u=\bits(C_{u,1}-C_{u,0})$ into \eqref{eq:select} and using $\Gamma d_u=C_{u,1}-C_{u,0}$ gives $C_u=C_{u,b_u}+Z_ud_u$. Let $I$ be the private vertices on the path taken by the original program. The identity
\[
                      C=v\gamma+\sum_{u\in I} Z_ud_u
\]
follows by telescoping along this path, even if multiple vertices share a child. Each $d_u$ is binary, so the triangle inequality on $\mathbb T$ bounds the contribution of each summand by $m\tau_m$. This estimate allows the digits to depend arbitrarily on the row.

For the hiding claim, the reduction first replaces the entire unshifted row by a uniform list and adds the prescribed shifts. Since the blocks are disjoint, they are now independent and uniform. Translating them by either set of shifts gives the same distribution. The reduction can therefore change the assignment and restore the original row distribution. Neither step requires the character or reveals the unshifted blocks.
\end{proof}

\subsection{Evaluating a private circuit}

\begin{lemma}[Compact evaluation]\label{lem:compact}
For every padded private circuit there is a public evaluation key with one private character per output bit. At scale $m_f$, each output bit is represented by an $m_f$-bit group element. For every key in the support of setup, decryption is correct simultaneously on all inputs. The decryption program for each output bit and its private input have size polynomial in $m_f$ alone. Given only the public evaluation key, distinguishing two private descriptions of identical padded dimensions reduces to a number of row comparisons linear in the size of the universal circuit.
\end{lemma}
\begin{proof}
The key idea is to place a small decryption program at every gate. We first describe the circuit and then prove correctness and security.

\emph{Construction.}
We give the private description as input to a universal NAND circuit whose layout depends only on the public size bounds. For each gate, two multiplexers select the operands from the inputs and earlier wires according to private indices. A NAND gate combines the selected operands. Further multiplexers select the designated outputs. Expanding all multiplexers into NAND gates gives a circuit of polynomial size.

Each private input wire uses a branching program with a single test, an independent checked row and terminal value $\Delta$. A public input bit $b$ has representation $b\Delta$ with the canonical character that divides the appended coordinate by $q$. At each gate we use a fresh row and apply \eqref{eq:block} to the fixed branching program that decrypts the two incoming ciphertexts and computes their NAND. The two incoming characters are its private inputs, and the new row supplies the terminal value $\Delta$. Two successive negations give a fresh copy of an output wire whenever needed. The public key specifies the layout and shifted blocks for all programs. The private key retains only the output characters.

\paragraph{Correctness.}
Decryption rounds the phase to the nearer of $0$ and $1/2$, breaking ties in favor of zero. A branching program computes the phase numerator by maintaining a running sum modulo $q$. For each coordinate, the program reads the private character coefficient one bit at a time. Whenever this bit is one, it scans the public coordinate and adds the corresponding place values modulo $q$. The register has $q$ possible values, polynomial in $m_f$. Two scans followed by rounding require at most $O(m_f\log m_f)$ private tests along any path and polynomially many vertices in all. By \cref{lem:block}, the phase error at each gate is at most
\[
                O(m_f^2\log m_f)\,m_f^{-2-\epsilon}=o(1)<1/4 .
\]
The bound holds simultaneously for every pair of incoming ciphertexts. Thus the new character correctly recovers the NAND of the two rounded inputs. Each gate starts with a fresh marker, so the phase errors do not accumulate with depth. Induction over the gates proves correctness.

\paragraph{Hiding the circuit.}
We replace the private choices at the gates and input wires by zeros in reverse topological order. By the time we reach a wire, every successor that used its character already has zero private choices. This remains true for a wire of arbitrary fan-out. The choices at the wire itself depend only on earlier characters or input bits. The reduction can therefore generate all other blocks without the challenged character and use \cref{lem:block} to set the choices at this wire to zero. The resulting key distribution is independent of the private description. Reversing the comparisons for the other description completes the proof.
\end{proof}

\subsection{A hash function that avoids prescribed values}

We follow the approach of~\cite{PS19,DSS26} and program a hash function to avoid a value computed from its input. In Section~\ref{sec:swaps}, the decoder will use the hash on a string supplied by the prover. We therefore need avoidance to hold simultaneously over the entire domain for each key that the programmed sampler can produce.

\begin{lemma}[Avoidance on all inputs]\label{lem:hash}
Fix a padded private function $g$ with $m_h$ output bits independently of the hash randomness. Suppose $m_f,m_h$ are polynomially related, $m_f\le m_h^\vartheta$ for $0<\vartheta<\min\{1,\epsilon\}$, and all circuit lengths are polynomial in $m_f$. There are two algorithms for generating public hash keys of the same length. The ordinary algorithm needs only the public lengths. The programmed algorithm takes $g$ and always produces a key such that $\mathcal H(z)\ne g(z)$ for every $z$. The two key distributions are indistinguishable even given $g$ and independent auxiliary data.
\end{lemma}
\begin{proof}
The programmed algorithm applies \cref{lem:compact} to $g$ at scale $m_f$. The ordinary algorithm uses a dummy function of the same padded dimensions. In either case, we use a single fresh checked row at scale $m_h$ for all $m_h$ output decryption programs and allocate disjoint blocks to all their private vertices. The hash key consists of the compact evaluation key and these shifted blocks. Let $C_i$ be the result of evaluating the $i$-th decryption program with terminal value $\Gamma_{h,i}$, the $i$-th place value at the new scale. The hash is
\[
                       \mathcal H(z)=\bits\left(\Delta_h+\sum_{i=1}^{m_h} C_i\right).
\]
For a programmed key, the $i$-th program decrypts to $g_i(z)$. With $D_f=O(m_f\log m_f)$ private tests per path, Lemma~\ref{lem:block} and the triangle inequality give
\[
 \distc{\theta_h\left(\sum_i C_i-\Gamma_h g(z)\right)}
     \le m_h^2D_f\tau_{m_h}
     = O(m_h^{\vartheta-\epsilon}\log m_h)<1/4
\]
for all sufficiently large dimensions. If $\mathcal H(z)=g(z)$, the expression inside the character would equal $-\Delta_h$ and its phase would be $1/2$ modulo one, a contradiction. This proof applies to all $z$ for the same key.

To compare the keys, we first replace the output row by a uniform list. Translation preserves the uniform distribution of the disjoint blocks, so the published blocks are independent of the output characters. We can now use \cref{lem:compact} to replace $g$ by the dummy description. Finally we apply the new shifts to uniform blocks and restore the row distribution. The cost is two row comparisons in addition to the comparison in \cref{lem:compact}. Since we have compared the entire public key, a reduction can also use this key to evaluate the hash inside a later circuit.
\end{proof}

\section{Programmable preparation from checked rows}\label{sec:graph}

We now construct the programmable preparation of Definition~\ref{def:prep}. Following Datta, Shmueli and Solomon~\cite{DSS26}, we first measure the image of a superposition under a linear map, certify this image and then measure frequencies to recover a phase. Our linear map is determined by two copies of the branching program that decrypts the output of Lemma~\ref{lem:compact}. Both copies share the qubit that the preparation will return.

The branching program serves two purposes. If it outputs zero, a sum of private characters applied to the image determines the first bit of every preimage in the support. If it outputs one, the structure of the graph lets us recover from the frequencies the outcome of a Hadamard measurement of the first qubit. We describe both procedures for one graph before combining two independently generated graphs. The second graph makes it possible to replace one private program at a time while preserving the decoded bit on \emph{every} reply, including strings that an honest preparation never produces.

\subsection{Recovering a character from noisy evaluations}\label{sec:graph-code}

The decryption procedure will need to recover a character from approximate evaluations on a short public list. We first specify the relative sizes of the three groups used in the construction, then construct a list with an efficient decoder and bound the perturbations that the decoder tolerates.

Let $\epsilon$ be the exponent in \cref{lem:rows} and choose a rational
$0<\vartheta<\min\{1/8,\epsilon/8\}$. We choose three group bit lengths, first $m_f$ for the compact evaluation, then $m_h$ for the hash of \cref{lem:hash}, and finally $m$ for the graphs. Let $J$ be the number of internal vertices of the fixed branching program that decrypts one output at scale $m_f$, with padding and an internal source. Its layout is independent of the private program and of the evaluation coins. By \cref{lem:compact}, $J$ is bounded by a polynomial in $m_f$ alone. We require
\begin{equation}\label{eq:graph-scales}
       m_f\le m_h^\vartheta,\qquad \max\{J,m_h\}\le m^\vartheta .
\end{equation}
Write $G=\mathbb Z_{2^\ell}^a$ for the last group, so $m=a\ell$ and $\ell=O(\log m)$. A character $h$ is a homomorphism from $G$ to $\mathbb T=\mathbb R/\mathbb Z$, with
$h(x)=2^{-\ell}\sum_i\widehat h_i x_i\bmod 1$
for residues $\widehat h_i$ modulo $2^\ell$. For a list $A$, write $A^*h$ for the vector of evaluations of $h$ on its entries. We take distances in $\mathbb T$ by using centered representatives of differences, also when taking Euclidean or maximum distances of vectors.

\paragraph{A binary code.}
We construct a constant-rate binary code with an explicit decoding radius. Let $j=\lceil\log_2(4a+4)\rceil$, $k_0=\lceil a/j\rceil$ and $e_0=\lfloor k_0/2\rfloor$. After padding an $a$-bit string with zeros, we interpret the resulting $k_0$ symbols over $\mathbb F_{2^j}$ as the coefficients of a polynomial of degree less than $k_0$. Its evaluations at $2k_0$ distinct field points form a Reed--Solomon codeword~\cite{RS60}. Since $2^j=O(a)$, we can find a field representation in polynomial time by enumerating monic binary polynomials of degree $j$ and testing for factors of degree at most $\lfloor j/2\rfloor$.

We encode each evaluation with a binary linear inner code of dimension $j$, length $8j$ and minimum distance at least $j$. Given an initial set of basis vectors, we choose the next vector to be the first word outside the Hamming balls of radius $j-1$ around their span. These balls exclude at most $2^{j+8jH_2(1/8)}<2^{8j}$ words, where $H_2$ denotes binary entropy. To obtain the bound on a ball, observe that under a product distribution with probability $1/8$ of a one, every word of weight at most $j$ has mass at least $2^{-8jH_2(1/8)}$. Both the search for basis vectors and nearest-word decoding of the inner code take polynomial time in $a$.

The resulting binary generator matrix $W$ has $a$ rows and $K_0=16jk_0\le64a$ columns. Suppose a fraction at most $\kappa_0=1/128$ of the bits are in error. An incorrect inner symbol requires at least $j/2$ erroneous bits, so at most $k_0/4$ symbols can be incorrect. Given the recovered symbols $y_x$ at evaluation points $x$, we solve the Berlekamp--Welch linear system~\cite{BW86}
\[
        Q(x)=E(x)y_x,\qquad \deg Q<k_0+e_0,\qquad
        E\text{ monic of degree }e_0 .
\]
For existence, choose $E$ vanishing at all erroneous points and multiply the transmitted polynomial by $E$ to obtain $Q$. Conversely, for any solution the two polynomials $Q$ and the product of $E$ with the transmitted polynomial agree at no fewer than $2k_0-e_0\ge k_0+e_0$ points. They are therefore identical, and division recovers the message. We fix deterministic rules for ties, multiple solutions and padding, returning a fixed message on decoding failure.

\paragraph{A list for decoding a character.}
In this section $P$ denotes the public list of $K_c=\ell K_0\le64m$ elements of $G$ given by
\[
       P_{i,j'}=2^{\ell-1-i} W_{\cdot,j'},\qquad
                0\le i<\ell,\quad 1\le j'\le K_0 .
\]
Let $\omega=1/64$. We can recover $h$ from any vector within centered Euclidean distance $\omega\sqrt{K_0}$ of $P^*h$. To see this, proceed in order of increasing $i$. An entry of $P^*h$ at level $i$ is
$\sum_d W_{d,j'}\widehat h_d/2^{i+1}$ modulo one. After subtracting the contribution of the previously recovered bits, the exact vector at this level is half the binary encoding of the $i$-th bits of the residues. We round the noisy entries to the nearer of zero and $1/2$, breaking ties in favor of zero, and apply the binary decoder. Each erroneous rounding contributes at least $1/16$ to the squared distance. There are at most $16\omega^2K_0<\kappa_0K_0$ such errors. Induction on $i$ thus recovers every bit. We denote this total algorithm by $\mathsf{Decode}$.

\paragraph{Checking the matrices.}
The graph construction uses random integer matrices to hide the choices at private vertices. A large operator norm could amplify a small frequency error beyond the decoding radius. To exclude this possibility at every key, we check the norm at setup.

Let $T=K_c+4m$ and $C_R=64$. We sample an $r\times K_c$ matrix $R$, with $r\le T$, by taking each entry to be the difference of two independent uniform bits, independently across entries. If $R$ fails the test
\begin{equation}\label{eq:cap}
                C_R^2m I-R^\top R\succeq 0 ,
\end{equation}
we replace it by zero. Every matrix in the support therefore satisfies $\|R\|_{\mathrm{op}}\le C_R\sqrt m$. The test is exact and takes polynomial time. Indeed, the roots of $\det(xI+C_R^2mI-R^\top R)$ are real, and the test asks whether they are all nonpositive. This is equivalent to nonnegativity of the coefficients, since a monic polynomial with nonpositive real roots is a product of factors $x+b$ with $b\ge0$. The determinant expansion gives a polynomial bound on the coefficient bit lengths, so we can compute the coefficients by interpolation.

Before replacement each fixed pair of unit vectors satisfies
$\Pr[|u^\top Rv|>z]\le2\exp(-z^2/2)$ by Hoeffding's bound, since $\sum_{i,j'}u_i^2v_{j'}^2=1$. A maximal $1/4$-separated subset of the unit sphere in dimension $d$ is a $1/4$-net of size at most $9^d$ by packing balls of radius $1/8$. Approximating the two maximizing vectors on these nets leaves a bilinear form of absolute value at least $\|R\|_{\mathrm{op}}/2$. Thus the probability of a replacement is at most
\[
       2\cdot 9^{T+K_c}\exp(-C_R^2m/8)=\exp(-\Omega(m)),
\]
since $T+K_c\le132m$. We use this sampler also for the auxiliary matrix in the proof of security.

\subsection{The graph and the two decoding procedures}\label{sec:graph-readings}

\paragraph{The linear map of one graph.}
Consider the branching program that decrypts the final ciphertext obtained by evaluating the private basis program $f$. At a given address, each internal vertex $v$ tests one bit of either the public ciphertext or the private terminal decryption key. For $j\in\{0,1\}$, let $n_j(v)$ denote the successor on edge $j$ and $b_{v,j}$ indicate whether the test selects that edge. We evaluate the subprogram rooted at every vertex, including those outside the selected path from the source $s_0$.

For the linear map alone, we identify sink zero with the source $s_0$ and sink one with a symbol $\bot$ that contributes zero. All Boolean evaluations continue to use the original acyclic graph. Write $\iota_v$ for the injection into block $v$ of $G^J$ and $\iota_\bot$ for the zero map.

We sample a fresh main row $(A,\theta)$ of length $T$ with marker $\Delta$ by \cref{lem:rows}. At each private vertex we draw independent checked $T\times K_c$ matrices $R_{v,0},R_{v,1}$ and publish the lists
\[
                  B_{v,j}=AR_{v,j}+b_{v,j}P .
\]
At a public vertex we set $R_{v,j}=0$, so the ciphertext determines both lists. We publish $A$ and keep its character and the private edge matrices secret. For integer vectors $u_v$ of length $T$ and $r_v$ of length $K_c$, define
\begin{equation}\label{eq:graph-map}
 F(u,r)=\sum_v\left(\iota_v(Au_v+Pr_v)-
        \sum_{j=0}^1\iota_{n_j(v)}(B_{v,j}r_v)\right).
\end{equation}
Each image has the form $y=F(u,r)+\alpha\iota_{s_0}(\Delta)$, with $\alpha$ the first bit of the preimage. The same expression makes sense for arbitrary integer $\alpha$.

\paragraph{Reading an image.}
Write $V_0$ for the internal vertices with subprogram value zero and define $\Theta(y)=\sum_{v\in V_0}\theta(y_v)$. When the source value is zero and all coordinates of $u$ and $r$ have magnitude at most $M_u$ and $M_r$, respectively,
\begin{equation}\label{eq:graph-phase}
   \distc{\Theta(y)-\alpha/2}
       \le J\tau_m\sqrt T\left(\sqrt T M_u+2C_R\sqrt{mK_c}\,M_r\right).
\end{equation}
To prove the bound, first observe that the source contributes $\alpha/2$. Each vertex and its selected successor agree on membership in $V_0$. This remains true with our convention for the sinks precisely because the source has value zero. Hence the two contributions of $Pr_v$ cancel when we sum over $V_0$. The remaining terms at $v$ pair the centered lift of $A^*\theta$ with $u_v$ and at most two vectors of the form $R_{v,j}r_v$, up to signs. The lift has norm at most $\sqrt T\,\tau_m$. Applying \eqref{eq:cap} to the latter vectors and summing the bounds proves \eqref{eq:graph-phase}.

\paragraph{Reading frequencies.}
When the source has value one, we use the Fourier measurements to recover characters at the vertices of the graph. Their evaluations give two sets of linear constraints, one for each type of frequency. The respective tolerances $T_u,T_r$ are the largest powers of two no greater than
\[
       \min\left\{\frac1{16},
       \frac{\omega\sqrt{K_0}}{8(1+C_R\sqrt m)\sqrt T}\right\},\qquad
       \min\left\{\frac1{16},\frac{\omega\sqrt{K_0}}{8\sqrt{K_c}}\right\}.
\]
These comparisons can be performed exactly by squaring nonnegative quantities. For frequency vectors $z_v\in\mathbb T^T$ and $z'_v\in\mathbb T^{K_c}$ call a tuple $(h_v)_v$ of characters feasible if, at each internal vertex,
\begin{equation}\label{eq:feasible}
 \|z_v-A^*h_v\|_{\mathbb T,\infty}\le T_u,\qquad
 \left\|z'_v-P^*h_v+\sum_j B_{v,j}^*h_{n_j(v)}\right\|_{\mathbb T,\infty}\le T_r .
\end{equation}
We set $h_\bot=0$ and $z_\bot=0$. Because sink zero is identified with the source, a direct traversal of the acyclic graph would require the source character in advance. The following two passes resolve this dependence. We call this algorithm the ordinary inversion.

\begin{enumerate}
\item If the source has value zero, return failure. Otherwise visit the vertices of value one in reverse topological order. At vertex $v$, write $j$ for the selected edge and $j'=1-j$ for the other edge. Compute
\[
 h_v=\mathsf{Decode}\left(z'_v+B_{v,j}^*h_{n_j(v)}
                              +R_{v,j'}^\top z_{n_{j'}(v)}\right).
\]
The selected successor is either sink one or a vertex already processed. Retain the candidate $h_{s_0}$ obtained at the source.
\item With that candidate assigned to sink zero, visit all vertices in reverse topological order. Set
\[
           h_v=\mathsf{Decode}\left(z'_v+\sum_j B_{v,j}^*h_{n_j(v)}\right).
\]
Check that the source agrees with the retained candidate and that \eqref{eq:feasible} holds everywhere. Return the tuple if so, and failure otherwise.
\end{enumerate}

\begin{lemma}[Inverting the frequencies]\label{lem:graph-invert}
If the source value is one and the edge matrices satisfy \eqref{eq:cap}, there is at most one feasible tuple. The ordinary inversion returns it if it exists and fails otherwise. Its private data consist only of the terminal key and the unselected private-edge matrices. Its second pass is public given the source character.
\end{lemma}
\begin{proof}
Fix a feasible tuple. In the first pass, induction gives the exact contribution from the selected successor. Since $B_{v,j'}=AR_{v,j'}$ on the unselected edge, we can approximate its contribution by $R_{v,j'}^\top z_{n_{j'}(v)}$. The error is at most $C_R\sqrt{mT}\,T_u$ in centered Euclidean distance. Indeed, the matrix is integral, so we may apply it to the centered lifts of the errors before reducing modulo one. Including the error in $z'_v$, the input to the decoder is within
\[
       \sqrt{K_c}T_r+C_R\sqrt{mT}\,T_u\le\omega\sqrt{K_0}
\]
of $P^*h_v$. We therefore recover $h_v$ exactly at each such vertex, in particular at $s_0$.

In the second pass both successor terms are exact by induction and the error is at most $\sqrt{K_c}T_r$. The algorithm thus recovers the tuple we fixed. As the procedure is deterministic and this argument applies to every feasible tuple, there can be at most one. The final check rejects when no tuple is feasible. Neither pass uses the private character of $A$.
\end{proof}

\subsection{Preparation with the two graphs}\label{sec:graph-protocol}

\paragraph{Setup and cache.}
We apply Lemma~\ref{lem:compact} twice independently to the same private basis program $f$ and generate a graph for each final decryption. We refer to these two graphs as the two sides. They share the dimensions, $G$, $P$ and $\Delta$. All main rows and edge matrices use independent coins, also independent of the two evaluations. At an address $x$ let $\gamma$ be the pair of compact output ciphertexts. The two sides use independent coordinates except for the first bit $\alpha$. In particular, we write
\[
  X=(\alpha,u_1,r_1,u_2,r_2)\in\mathbb Z^N,\quad
  N=1+2J(T+K_c),\qquad
  (LX)_i=F_i(u_i,r_i)+\alpha\iota_{s_0}(\Delta).
\]
Here $u_i,r_i$ are the concatenations of all corresponding vectors on side $i$. The map $L$ depends on $\gamma$ through the public vertices.

We generate an independent ordinary hash key by \cref{lem:hash} with input length $2m_hJm+2m_f$ and output length $m_h$. The layout is fixed in advance to accommodate the function in \cref{sec:swaps} and depends only on the local dimensions. We concatenate fixed-width encodings in argument order.

The public key consists of the two public evaluation keys, both main lists, the lists at private edges, the public layouts and the hash key. At each address, the cache algorithm computes $\gamma$ and returns it together with the main lists, edge lists, terminal layouts, dimensions and hash key. This is the only step that uses the long evaluation keys.

The private record specifies which side $i$ to use in the standard basis and includes its main character and terminal decryption key. Each side also has an inversion field. For ordinary inversion this field contains the terminal decryption key and matrices on the unselected private edges. For the alternative inversion of \cref{sec:swaps} it contains the matrix $R_*$. A selector identifies the procedure to use and unused fields are padded with zeros. Honest setup chooses side one for the standard basis and ordinary inversion on both sides.

\paragraph{Amplitudes.}
We choose amplitudes with two properties. The preimage must be sufficiently concentrated in frequency for the decoder to succeed, and the masks used to certify the image must change little under translations by differences of preimages.

We set $S_\alpha=2$ and prepare the first bit in $|+\rangle$. For each remaining coordinate of type $u$ or $r$, let $\sigma=T_u$ or $T_r$, respectively. Define
\[
     \Lambda=\lceil 4/\sigma\rceil,\qquad d_0=\lceil 2\log_2(m+2)\rceil ,
\]
and take $S$ to be the smallest power of two at least $d_0\Lambda$. Let $\phi$ be the probability mass function of the sum of $d_0$ independent uniform variables on $\{0,\ldots,\Lambda-1\}$. Use the amplitudes $\phi(b)/\|\phi\|_2$ for $0\le b<S$. Denote the resulting widths by $S_j$ for coordinate $j$, also writing $S_u,S_r$ by type. For the masks use
\[
       U_j=\left\lceil 1024 S_j\sqrt{Nm_h}\right\rceil,\qquad
       f_U(b)=\sqrt{\frac{2}{U+1}}\sin\frac{\pi(b+1)}{U+1}
                        \quad(0\le b<U)
\]
with $f_U(b)=0$ elsewhere. The sum of the squared sines is $(U+1)/2$ by the geometric sum, so $f_U$ has norm one. A mask is the product state with amplitude vector $f_{U_j}$ in coordinate $j$.

\paragraph{Preparation.}
Compute the public cache at the given address and perform the following operations.
\begin{enumerate}
\item Prepare the coordinates of $X$ independently with the prescribed amplitudes. Compute $y=LX$ into an image register and measure that register.
\item Prepare $m_h$ independent masks $\mu_k$. Coherently compute $y'_k=L\mu_k$, followed by $c=\mathcal H(y',\gamma)$ and $w_k=\mu_k+c_kX$ over the integers, allowing space for carries. Erase the masks using $\mu_k=w_k-c_kX$ and uncompute $c$ and the temporary registers. Measure $y'$ and $w$.
\item On each coordinate $j$ other than $\alpha$, apply the Fourier transform with matrix entries $S_j^{-1/2}\exp(-2\pi i b u/S_j)$ at output $b$ and input $u$. Measure the output and record the frequency $b/S_j$. Group these values as $z_v,z'_v$ on each side, in the order of the $u_v,r_v$ coordinates.
\item Return the first qubit and the reply consisting of $(y,y',w)$ and the frequency readouts.
\end{enumerate}

\paragraph{Local decoding.}
Each joint image occupies $2Jm$ bits, each response $w_{k,j}$ occupies $\lceil\log_2(2U_j)\rceil$ bits and each frequency numerator $b$ occupies $\log_2 S_j$ bits. The decoder returns zero on malformed encodings. The controller supplies the mode separately.

In the standard basis the decoder recomputes $c=\mathcal H(y',\gamma)$ and checks
\begin{equation}\label{eq:cert}
            0\le w_{k,j}<2U_j,\qquad Lw_k=y'_k+c_k y
\end{equation}
for all $k,j$. If a check fails the decoder returns zero. Otherwise, on the designated side $i$, it returns the bit $b$ for which $b/2$ is closest to $\Theta_i(y_i)$ modulo one, breaking ties in favor of zero.

In the Hadamard basis the decoder ignores the image and certificate. It applies the prescribed inversion on each side and returns zero if either inversion fails. On success it returns
\[
                   2h_{1,s_0}(\Delta)+2h_{2,s_0}(\Delta)\pmod 2 ,
\]
where $2h(\Delta)$ denotes the bit corresponding to $h(\Delta)\in\{0,1/2\}$.

\subsection{Prediction at a fixed key}

\begin{lemma}[Prediction at every key]\label{lem:pred}
For all sufficiently large dimensions, every key in the support of setup and every address, the prediction error with ideal gates is zero in the standard basis in mode zero and at most $1/32$ in the Hadamard basis in mode one.
\end{lemma}
\begin{proof}
Fix the keys and an arbitrary address. The source values are both $f(x)$ by \cref{lem:compact}, all main lists satisfy the phase bound, and every edge matrix satisfies \eqref{eq:cap}. Throughout the proof the hash can be any fixed deterministic function of its stated input.

\paragraph{The standard basis.}
The tolerances give $T_u^{-1}=O(\sqrt{m\ell})$, $T_r^{-1}=O(\sqrt{\ell})$. Consequently, writing $\widetilde O$ to suppress powers of $\log m$,
\[
 S_u=\widetilde O(\sqrt m),\quad S_r=\widetilde O(1),\qquad
 U_u=\widetilde O(m\sqrt{Jm_h}),\quad U_r=\widetilde O(\sqrt{mJm_h}).
\]
For any integer vector $w$ whose coordinates satisfy the bounds in \eqref{eq:cert}, and any side $i$ with source value zero, \eqref{eq:graph-phase} with $M_u=2U_u$ and $M_r=2U_r$ gives
\begin{equation}\label{eq:near}
  \distc{\Theta_i((Lw)_i)-w_\alpha/2}
   \le \widetilde O\!\left(m^2\tau_m J^{3/2}\sqrt{m_h}\right)
   \le\widetilde O(m^{-\epsilon+2\vartheta})<1/512 .
\end{equation}
The last inequality holds for all sufficiently large dimensions by \eqref{eq:graph-scales}. The same bound applies to $X$. In mode zero, the measured image therefore determines the first bit of every preimage in the support. By linearity and the support bounds, honest openings always satisfy \eqref{eq:cert}. The remaining operations preserve the first bit in the computational basis. This proves exact prediction in mode zero.

\paragraph{Disturbance caused by the certificate.}
To analyze mode one, we first bound how much information the certificate reveals about the choice of preimage within a fiber of $L$. Regard a mask coordinate as a unit vector on $\mathbb Z$ with zero amplitudes outside its support. For an integer $b$ let $T_b$ denote translation by $b$. The sine addition formula, with zero boundary values at $-1$ and $U$, gives
\[
   \langle f_U,T_1 f_U\rangle=\cos\frac{\pi}{U+1},\qquad
   \|f_U-T_b f_U\|_2\le\frac{\pi|b|}{U+1}.
\]
Indeed, on the support the sum of the two neighboring entries is twice the displayed cosine times the central entry. Taking the inner product with $f_U$ yields the identity. The norm bound follows by telescoping unit translations.

For a fixed preimage $X$ let $\chi_X$ be the unit vector on the registers $y',w$ immediately before their measurement. Given $X,X'$ in the support with $LX=LX'$, set $b=X-X'$. Write $f_{\rm mask}=\bigotimes_j f_{U_j}$, and $v_z$ for its projection onto the fiber $\{\mu:L\mu=z\}$. Translation by $b$ preserves each fiber. The law of the mask images $y'$ has weights $\prod_k\|v_{y'_k}\|_2^2$ for both preimages. Conditional on such images of positive probability the challenge is fixed, and the overlap in response register $k$ is one for $c_k=0$, and otherwise equals
\[
              \frac{\langle v_{y'_k},T_b v_{y'_k}\rangle}
                   {\|v_{y'_k}\|_2^2}.
\]
The ratios lie in $[0,1]$ by nonnegativity and Cauchy--Schwarz. The loss in a product of such ratios is at most the sum of the individual losses. We may upper bound this sum by including the loss from the displayed ratio even at positions where $c_k=0$. This step removes the dependence on the challenge function. Averaging over the images and using the fact that translation by $b$ preserves the fibers gives
\begin{align*}
 1-\langle\chi_{X'},\chi_X\rangle
 &\le m_h(1-\langle f_{\rm mask},T_b f_{\rm mask}\rangle)
 \le \frac{m_h}{2}\sum_{j=1}^N\|f_{U_j}-T_{b_j} f_{U_j}\|_2^2 \\
 &\le \frac{\pi^2 m_h}{2}\sum_{j=1}^N\frac{S_j^2}{(U_j+1)^2}
 \le \frac{\pi^2}{2\cdot1024^2}.
\end{align*}
For each image $y$ of positive probability, fix a representative $X_y$ in the support and replace $\chi_X$ throughout its fiber by $\chi_{X_y}$. The preimage registers corresponding to different $X$ are orthogonal. The squared norm of the change is therefore an average of $2(1-\langle\chi_{X_y},\chi_X\rangle)$, which is at most $(\pi/1024)^2$ by the preceding bound. This argument applies with measurements deferred, so the probability of any subsequent event changes by at most $\pi/1024$.

\paragraph{The Hadamard basis.}
In the modified experiment the certificate depends only on the image, and the Hadamard decoder uses only frequencies. Tracing out the image and certificate therefore removes precisely the matrix entries between distinct fibers of $L$. Character orthogonality gives another description of the resulting state. Choose a uniform character $h=(h_1,h_2)$ of $G^{2J}$ and multiply the original amplitude at $X$ by $\exp(2\pi i h(LX))$. Averaging over $h$ multiplies the entry indexed by $X,X'$ by the average phase of $L(X-X')$, which is one if $LX=LX'$ and zero otherwise.

Condition on $h$ in this mixture. Since $L$ is linear, the state factors across coordinates. Its first qubit is
\[
       \frac{|0\rangle+
            \exp\!\left(2\pi i(h_{1,s_0}(\Delta)+h_{2,s_0}(\Delta))\right)
            |1\rangle}{\sqrt2}.
\]
The slopes on the other coordinates are exactly the entries of $A^*h_v$ and $P^*h_v-\sum_j B_{v,j}^*h_{n_j(v)}$ on the appropriate side by \eqref{eq:graph-map}. 

For one such coordinate of width $S$, tolerance $\sigma$ and slope $\psi$, consider any frequency $b/S$ with $\distc{\psi-b/S}>\sigma$. The convolution formula gives its probability as
\[
     \frac{1}{S\|\phi\|_2^2}
     \left|\frac1\Lambda\sum_{v=0}^{\Lambda-1}
                           e^{2\pi i v(\psi-b/S)}\right|^{2d_0}
        \le (2\Lambda\sigma)^{-2d_0}\le 8^{-2d_0}.
\]
Here $\|\phi\|_2^2\ge1/S$ by Cauchy--Schwarz, and we used the geometric sum and $|\sin\pi t|\ge2\distc{t}$. Summing over the frequencies and coordinates bounds the probability of exceeding any tolerance by $N\max_j S_j\,8^{-2d_0}<1/100$ for large $m$, since $N\max_j S_j=\widetilde O(m^{3/2+\vartheta})$. Otherwise, both tuples are feasible and both sources have value one, so \cref{lem:graph-invert} recovers their characters. The decoder then knows the relative sign of the first qubit and predicts its Hadamard measurement exactly. Restoring the original certificate gives total error at most $1/100+\pi/1024<1/32$.
\end{proof}

\paragraph{Uniform finite-gate implementation.}
All register widths are polynomial. We embed each mask in the corresponding response register by padding the amplitude vector with zeros. A controlled addition modulo the power-of-two capacity of this register is a permutation on every basis state. It agrees with integer addition on the ideal support because $U_j+S_j\le 2U_j$. The same reversible operations therefore work in the exact and approximate circuits.

For a convolution vector, we tabulate the numbers of representations of the possible sums by repeated convolution of integer tables. Each count uses at most $d_0\lceil\log_2\Lambda\rceil+1$ bits. At each binary prefix of the output index we rotate a fresh qubit with amplitudes equal to the square roots of the fractions of squared weight in the two child subtrees. We use the identity at nodes of weight zero. Induction on the levels gives the desired amplitudes. The same procedure prepares the sine vectors on their known support. Every nonzero sine amplitude is at least inverse polynomial in $U$, and every nonzero normalized convolution amplitude is at least $\Lambda^{-d_0}$. Thus the arithmetic for the rotations takes polynomial time in the parameters and precision. For example, we can compute sines by the Taylor series on $[0,\pi]$ and square roots by bisection.

Each prefix condition is computed reversibly into one bit and uncomputed, leaving a controlled rotation of bounded arity. The dyadic Fourier transform decomposes into Hadamards, controlled phases and reversal of the wire order by expanding $bu/S$ in binary in the matrix entry above. To synthesize a constant-arity complex operation $D+iE$, use the real gate $D\otimes I+E\otimes XZ$ with an auxiliary qubit in $(|0\rangle-i|1\rangle)/\sqrt2$, a $+i$ eigenvector of $XZ$. This state is prepared by a Hadamard and an inverse phase gate. The real synthesis in \cref{sec:history} gives any desired inverse exponential isometry error in polynomial time in the precision parameter. For $M$ such operations target error $\delta/M$ each with fresh auxiliary wires. Telescoping gives Euclidean error at most $\delta$, and hence trace distance at most $\delta$ for the joint output of the preparation and its classical reply.

\subsection{Comparisons for every reply}\label{sec:swaps}

\begin{lemma}[Six decoder switches]\label{lem:swaps}
For two programs agreeing on the permitted addresses, the preceding setup admits the comparisons of \cref{def:prep} with six decoder switches, each exact. The total cost $\xi$ is subexponentially small in the least dimension.
\end{lemma}
\begin{proof}
Fix the permitted set, the two programs, the circuit for their common output on this set, and the prior auxiliary data as in \cref{def:prep}. The mode supplied to the decoder remains this common bit during the entire comparison. The decoder's private fields are those specified in \cref{sec:graph-protocol}. Our strategy is to transfer responsibility for standard-basis decoding to one side while we replace the private program on the other. We first justify this transfer and then describe how to perform the replacement without access to the old decryption key.

\paragraph{Changing the standard side.}
With the two terminal keys and main characters define $g(y',\gamma)$ as follows. If either decryption outputs one take $g=0^{m_h}$. Otherwise put $g_k=0$ exactly when some $e\in\{0,1\}$ satisfies
\[
             \max_{i\in\{1,2\}}\distc{\Theta_i(-y'_{k,i})-e/2}\le 1/16 .
\]
The terminal keys and $\gamma$ determine the values of the subprograms and hence the sets defining $\Theta_i$. Thus the circuit for $g$ uses only local data fixed before the fresh hash coins are drawn. By \cref{lem:hash}, we may program the hash to avoid $g$. At this point both private records are available. We change the designated side, then apply the same lemma to restore the ordinary hash.

Consider any permitted address in mode zero. Both decryptions equal zero by \cref{lem:compact}. If the certificate fails, both decoders return zero. Otherwise \eqref{eq:cert} and \eqref{eq:near} show that $c_k=0$ implies $g_k=0$, since negation fixes both $0$ and $1/2$ modulo one. As $c\ne g$, there must be an index $k$ with $c_k=1$ and $g_k=0$. For this index $y=Lw_k-y'_k$. The two phases of $y$ are within $1/512+1/16<1/4$ of the same element of $\{0,1/2\}$ and thus round to the same bit. In mode one the decoder ignores the choice of standard side. This proves equality for all replies simultaneously.

\paragraph{Changing the evaluation on the other side.}
Fix the side $i$ that is inactive for standard-basis decoding. Its ordinary inversion still needs the terminal key in mode one. We introduce a different way to recover the source character so that this inversion, too, can proceed without the key. The other side stays fixed throughout.
\begin{enumerate}
\item The record no longer needs the main character of side $i$. By \cref{lem:rows}, we may replace its main row by a uniform list. The reduction samples the edge matrices itself, so it knows the terminal key and all unselected matrices required by ordinary inversion.
\item Replace the uniform list by
\[
                        A=[D\mid DR_*+P]
\]
where $D$ is uniform of length $T-K_c$ and $R_*$ is an independent $(T-K_c)\times K_c$ matrix sampled and checked using \eqref{eq:cap}. We retain the ordinary record. The comparison reveals $A$ alone, but the joint sampler for the next change also knows $R_*$.

For an unchecked matrix, the statistical cost is at most $K_c 2^{(m-T+K_c)/2}/2$. To see this, fix the second binary vector in a column of differences. What remains is the hash $u\mapsto Du$ of a fresh binary vector, translated by a known function of $D$. This family is universal since any two distinct binary vectors differ by a unit modulo $q$ in at least one coordinate. The expected collision probability of $Du$ conditioned on $D$ is thus at most $2^{-m}+2^{-(T-K_c)}$. By Cauchy--Schwarz, the expected statistical distance of one column from uniform is at most $2^{(m-T+K_c)/2}/2$. Summing over the conditionally independent columns gives the stated bound even when $D$ is retained. Coupling the checked and unchecked samples adds at most $\exp(-\Omega(m))$.
\item Change the private inversion of this side to the alternative one with $R_*$. Split $z_{s_0}=(z_{s_0,0},z_{s_0,1})$ along the blocks of $A$ and decode
\[
                        z_{s_0,1}-R_*^\top z_{s_0,0}
\]
to recover the source character. Use the common public second pass and feasibility test of \cref{lem:graph-invert}. For any feasible tuple the displayed vector is within $(1+C_R\sqrt m)\sqrt T\,T_u$ of $P^*h_{s_0}$ by the form of $A$, within the decoding radius. By \cref{lem:graph-invert} the ordinary first pass in mode one recovers this same character. With the source fixed both second passes coincide. If no feasible tuple exists both final tests fail. This proves equality for every frequency string in mode one. In mode zero neither inversion is used.
\item Replace the private-edge lists on this side by uniform lists. The active record uses $R_*$ and no edge matrix on this side. For each column of an unchecked edge matrix fix its last $K_c$ entries and condition on $R_*$. The remaining contribution is the hash by $D$ of independent differences of bits. Indeed, for last entries $v$ and first entries $u$ the corresponding column of $AR_{v',j}$ at vertex $v'$ is $Du+(DR_*+P)v$. Condition on the terminal key to fix the selector shift. As in step~2 the cost over at most $2JK_c$ columns is at most $JK_c 2^{(m-T+K_c)/2}$. Here $D,R_*$ are retained. Couple the checked edge matrices to the unchecked ones first, at cost at most $2J\exp(-\Omega(m))$. This comparison does not change the inversion.
\item We can now change the compact evaluation by \cref{lem:compact}. The record omits the decryption key on side $i$, every private edge list on that side is uniform and the hash is ordinary. The ciphertext determines all choices at public vertices. Since the alternative inversion is defined even on arbitrary edge lists, the reduction can supply the entire active record and public data without the output character.
\item Reverse steps 4 through 1 with the new program. Draw genuine edge lists before changing back to the ordinary inversion. Keep the new matrices private and inactive until the comparison is complete. Switch the inversion with both records present, remove the structured row, then restore a genuine main row. Its character is unused until the restoration is complete.
\end{enumerate}

We start with side one designated for the standard basis. We transfer this role to side two, replace the program on side one, transfer the role back to side one and replace the program on side two. At both transfers the main rows are genuine checked rows. At each of the four changes of inversion the compact evaluations agree on the permitted set, even when their descriptions differ. This gives six decoder switches in total. Only these six switches require equality of the decoded bits. The remaining steps incur polynomially many row comparisons and statistical errors bounded by polynomial multiples of $\exp(-\Omega(m))$, since $T-K_c=4m$. This proves the claimed bound on $\xi$.
\end{proof}

\subsection{Amplification and lengths}

\begin{lemma}[Programmable preparation]\label{lem:prep}
Under \cref{ass:weak}, the construction realizes \cref{def:prep} with $d_{\rm sw}=6$ at any requested polynomial precision.
\end{lemma}
\begin{proof}
Let $r$ be the least odd integer at least $p+3$. We perform $r$ independent preparations at the same key and address. For $i=2,\ldots,r$ we apply a controlled $X$ from qubit $i$ to the first qubit. We measure all but the first in the Hadamard basis, record their outcomes $\beta_i$ and put $\beta_1=0$. We return the first qubit and include the individual replies and measured bits in the combined reply. Given predictions $e_i$ for the individual trials, the decoder outputs their parity in mode zero and the majority of $e_i\oplus\beta_i$ in mode one.

The observable $Z_1$ pulls back to $\prod_i Z_i$, so \cref{lem:pred} implies zero standard-basis error with ideal gates. In the other mode, $X_1$ pulls back to $X_1$ and $X_i$ to $X_1X_i$. These observables commute. If $x_i$ denote the hypothetical input outcomes, then $\beta_i=x_1\oplus x_i$. The majority therefore fails only if at least half of the individual predictions fail. By \cref{lem:pred} and independence at a fixed setup and address, the probability of this event is at most $2^r32^{-r/2}=2^{-3r/2}$.

The error in predicting the measurement equals the mean infidelity in \cref{def:prep}. Allowing trace distance $2^{-p-2}/r$ per call for gate synthesis and telescoping over the calls gives $\nu\le 2^{-p}$. The comparisons of \cref{lem:swaps} apply once to the common setup, since equality of the individual decoded bits implies equality after deterministic combination.

Before repetition the reply length in bits is
\[
  (1+m_h)2Jm+m_h\sum_j\lceil\log_2(2U_j)\rceil
                 +\sum_{j\ne\alpha}\log_2 S_j .
\]
Repetition uses $r$ such replies and $r-1$ more bits. The two main lists occupy $2Tm$ bits, and the edge lists occupy at most $4JK_cm$ bits. The two inversion fields together need at most $2JTK_c$ ternary entries for the matrices, in addition to selectors and terminal keys. The other local data are the group characters, the $2m_f$ ciphertext bits, public layouts and hash key. The hash circuit size bound depends on $J,m_f,m_h,m$ alone, even after the change to disjoint blocks. Its description of $g$ takes the ciphertexts directly and does not evaluate the private basis program. All honest and intermediate decoders use a single fixed circuit with selectors and a common cache algorithm.

Choose the least underlying dimension as a sufficiently large fixed polynomial power of $\lambda+p$ and raise the next dimensions by fixed powers to meet \eqref{eq:graph-scales}. Round dimensions upwards to powers of two. At each scale a dimension $n$ gives bit length $\lceil\alpha n\rceil\ell=\Theta(n\log n)$, so fixed powers suffice and all scales are polynomially related. The comparison cost is at most a polynomial times $2^{-n^{\gamma'}}$ for the least dimension $n$ and some fixed $\gamma'>0$ by \cref{lem:rows,lem:swaps}. Taking the first power strictly larger than $1/\gamma'$ gives $\xi\le 2^{-p}$ for every fixed polynomial size bound and all sufficiently large $\lambda$. The powers needed for the scale inequalities depend on the size of the fixed final decryption graph and the row constants alone. This proves the precision convention.
\end{proof}

\section{Instantiation of the weak PRF from decision LWE}\label{sec:lwe}

A noisy inner product gives an approximately additive weak PRF~\cite{Reg05,AMPR19,Ala20}. To apply Assumption~\ref{ass:weak}, we need a bound on the defect for every possible choice of evaluation coins. We therefore truncate the error distribution and verify that the resulting statistical distance is small enough for our reductions.

\begin{corollary}\label{cor:lwe}
Let $n$ range over powers of two and set $q=n^{32}$ and $M=\lceil9n/8\rceil$. Suppose the following two distributions are subexponentially indistinguishable in the sense of \cref{def:weak},
\[
                 (A,As+e\bmod q)\qquad\text{and}\qquad (A,u),
\]
where $A\in\mathbb Z_q^{M\times n}$, $s\in\mathbb Z_q^n$ and $u\in\mathbb Z_q^M$ are independent and uniform. The error vector $e$ is independent of these variables and has independent entries with probability mass proportional to $\exp(-\pi z^2/n^2)$ for $z\in\mathbb Z$. Then the conclusions of \cref{thm:main,thm:kc} hold.
\end{corollary}
\begin{proof}
Let $s$ be a uniformly random key and $B_0=\lceil n^{41/40}\rceil$. On input $a$, the evaluation algorithm outputs
\[
                      F_s(a)=\langle a,s\rangle+e'\pmod q
\]
where $e'$ is a fresh sample from a distribution supported on $[-B_0,B_0]$. We specify this distribution by giving a sampler that uses $2n$ random bits.

First truncate the Gaussian to the indicated interval and compute its normalized cumulative probabilities to absolute error at most $2^{-3n}$. The normalizing sum has $2B_0+1$ terms and is at least one. It suffices to approximate each weight to absolute error $2^{-3n}/(16(2B_0+1))$ and to perform division with $3n+3$ fractional bits. For example, we can reduce the exponent by a power of two to the interval $[-1,0]$, evaluate the exponential series there and recover the desired weight by repeated squaring with $O(\log n)$ guard bits. These computations take polynomial time.

Next round the cumulative probabilities to the nearest multiple of $2^{-2n}$, clip them to $[0,1]$ and take running maxima. The running maxima preserve the uniform error bound because the exact cumulative probabilities are nondecreasing. With initial cutoff zero and final cutoff one, successive cutoffs partition $[0,1)$ into half-open intervals indexed by the possible errors. The sampler divides a uniform $2n$-bit integer by $2^{2n}$ and returns the index of the interval containing the resulting fraction.

The linear terms cancel in the additive defect. Hence the defect is at most $3B_0$ for every triple of samples. To bound the cost of truncation, we use monotonicity of the Gaussian density on $[0,\infty)$ and the lower bound on the normalizing sum. The omitted mass is at most
\[
 2\int_{B_0}^{\infty}\!\!e^{-\pi x^2/n^2}\,dx
 \le \frac{n^2}{\pi B_0}e^{-\pi B_0^2/n^2}
 =\exp(-\Omega(n^{1/20})).
\]
For the inequality we have inserted the factor $x/B_0\ge 1$ in the integrand. Approximating the cutoffs contributes another $O(B_0 2^{-2n})$ to the statistical distance. Summing over $M$ evaluations with independent coins, the distance between the weak PRF samples and the LWE samples is at most
\[
       M\left(\exp(-\Omega(n^{1/20}))+O(B_0 2^{-2n})\right)
\]
whereas the uniform distributions in the two problems coincide. Thus the distinguishing advantage for the weak PRF is at most $2^{-n^{\gamma'}}$ for any fixed $\gamma'>0$ below both $1/20$ and the assumed LWE exponent, for all sufficiently large $n$. It remains to check \eqref{eq:threshold}. For $(c_0,\alpha,d)=(32,9/8,41/40)$ we have
\[
    c_0(1-1/\alpha)-d-5/2
       =32/9-141/40=11/360>0.
\]
For example, the choices $\beta=569/20$ and $\kappa=1/200$ in \cref{lem:rows} give $\beta-32/\alpha=1/180$ and $\beta+d+5/2+3\kappa=31.99<32$. This verifies Assumption~\ref{ass:weak}. The construction of long rows uses polynomially many independent keys, and the reduction for each key requires only $M$ samples. The result follows by \cref{thm:main,thm:kc}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:mainlwe}]
The first assertion follows from Corollary~\ref{cor:lwe}. For the second, Datta, Shmueli and Solomon~\cite[Assumption~3.6]{DSS26} assume security for $M_0=n\log_2 q+4n+1$ samples at the same modulus and Gaussian width against circuits of size up to $2^{n^\gamma}$ with advice. Projecting either distribution onto the first $M$ samples gives precisely the corresponding distribution in Corollary~\ref{cor:lwe}. A polynomial-size test composed with this projection meets the assumed size bound for sufficiently large $n$, so the corollary applies.

\end{proof}

\section{A direct instantiation using the four-cell construction}\label{sec:switch}

We now prove the LWE corollary directly from the construction of Datta, Shmueli and Solomon~\cite[Section~7]{DSS26}. They give the preparation, the two decoding procedures and the sequence of comparisons that we use below. To apply Theorem~\ref{thm:compiler}, we must verify one further point about their reductions. A later program can contain the private record of an earlier decoder. A reduction that generates such a program must be able to supply the record itself, even in an intermediate distribution where some ciphertexts have no valid opening. Access to a decoding oracle alone would leave the reduction without the bits it needs to write the program.

We first identify the subset of private data that suffices to decode in each mode. We then check that the reductions can generate these data at every computational step and that the decoder switches preserve the answer on every permitted input, including replies that an honest preparation never produces.

\subsection{Public evaluation and the compact record}

We use the LWE assumption of Datta, Shmueli and Solomon~\cite[Assumption~3.6]{DSS26}. For every sufficiently large power of two $d$, let
\[
 q=d^{32},\qquad \ell=\log_2 q,\qquad M=d\ell+4d+1,\qquad D=M\ell .
\]
With uniform $A\in\mathbb Z_q^{M\times d}$ and $s\in\mathbb Z_q^d$, the assumption bounds the distinguishing advantage between $(A,As+e)$ and $(A,u)$ by $2^{-d^\gamma}$ for some fixed $0<\gamma<1$. Here $u$ is uniform in $\mathbb Z_q^M$ and the independent error entries have mass proportional to $\exp(-\pi j^2/d^2)$ at $j\in\mathbb Z$. The circuit size bound is $2^{d^\gamma}$, counting gates, hardwired bits and qubits of advice independent of the fresh coins~\cite[Definition~3.1]{DSS26}. All setup encryptions use the finite sampler of~\cite[Lemma~3.8]{DSS26}. Write $\nu_{\rm G}$ for its statistical error on a column of $M$ entries. Every sampled entry has magnitude at most $d^2$ and $\nu_{\rm G}=2^{-\Omega(d)}$.

\hd{The four cells}
Fix a Boolean circuit layout with private input $z$ of length $p_0$, public address $x$ and output $b=f_z(x)$. In Construction~7.11 of~\cite{DSS26}, the same function is evaluated in a two-by-two array of cells. Each row will suffice for decoding in mode zero, and one cell from each row will suffice for decoding in mode one. The layout includes a final copy gate even for a constant function. Let $h_0\ge1$ be the number of transitions including this copy, and define
\[
 G=[I_M\mid 2I_M\mid\cdots\mid(q/2)I_M],\qquad
 \Delta=(q/2)e_M .
\]
We work over $\mathbb Z_q$. The two cells of row $i\in\{1,2\}$ share a terminal matrix $A_i$ and a binary projection $a_i$ satisfying $a_i^\T A_i=0$ and $a_i^\T\Delta=q/2$. To sample this pair, the setup algorithm chooses the first $M-1$ rows of $A_i$ and the first $M-1$ bits of $a_i$ uniformly and independently. It sets the last bit of $a_i$ to one and chooses the last row of $A_i$ to enforce the first identity.

Each cell $(i,j)$ has an independently generated leveled evaluation circuit, called the front end in what follows~\cite[Construction~7.8]{DSS26}. Its last projection $s_{ij}\in\{0,1\}^M$ is the \emph{front secret}. Setup encrypts each bit of $s_{ij}$ independently under $A_i$. We call these ciphertexts terminal selectors. The selector for bit $\theta$ has the form $C=A_iR_C+E_C+\theta G$, where $R_C\in\mathbb Z_q^{d\times D}$ is uniform and $E_C$ contains independent samples from the error sampler. Setup publishes the layout and parameters, both $A_i$, all four public front ends, the terminal selectors and an independent ordinary hash key from~\cite[Section~7.5]{DSS26}.

\hd{The cache}
At address $x$, public evaluation of each front end yields the last column $v_{ij}$ of the wire entering the final copy gate. These four columns form the cache, which occupies $4M\ell$ bits. The final gate rounds $s_{ij}^\T v_{ij}$ to the nearer of $0$ and $q/2$ in circular distance, breaking ties in favor of zero, and returns the corresponding bit. The branching program of~\cite[Section~7.4]{DSS26} implements this operation in $D$ selector reads. It processes the bits of the column one place value at a time, accumulating the selected bits and carrying into the next position. Its size therefore depends only on $d$. For every front end in the support of setup the result is $b$ by~\cite[Lemma~7.9]{DSS26}.

To evaluate the branching program publicly, the evaluator assigns matrix $\beta G$ to a leaf labeled $\beta$. At an internal node with child matrices $B_0,B_1$, it computes $P=\bits(B_1-B_0)$, expanding each column in order of increasing place value, so that $GP=B_1-B_0$. The parent matrix is $B_0+CP$. If the children have openings $R_0,R_1$ and errors $E_0,E_1$, the opening and error at the parent are respectively
\[
                  R_\theta+R_CP,\qquad E_\theta+E_CP .
\]
Indeed, substituting the expression for $C$ selects the child matrix $B_\theta$ and adds $A_iR_CP+E_CP$. The leaves have zero openings and errors. Each read adds at most $Dd^2$ to the maximum absolute entry of the error. Hence $E_*=2D^2d^2$ bounds this quantity along any path of at most $2D$ reads, and each honest cell produces
\[
                 B_{ij}=A_i R_{ij}+E_{ij}+bG,
                 \qquad \|E_{ij}\|_\infty\le E_* .
\]
The distinction between evaluating the matrix and recovering its opening will be important. The public column and selectors determine $B_{ij}$. Given these data, the recurrence above additionally needs only $s_{ij}$ and the selector openings to reconstruct $R_{ij}$~\cite[Lemma~7.7]{DSS26}. In particular, it never needs an opening from the front end. The recurrence also defines a candidate opening on arbitrary inputs, even when the resulting matrix fails to encode the intended bit.

\hd{The record}
Let $\mathcal D(r,c_1,c_2)$ denote the record that uses row $r$ in mode zero and column $c_i$ of row $i$ in mode one. The record contains the indices, local parameters, both $A_i$, all public terminal selectors, the public hash key and the projection $a_r$. For each $i$ it also contains $s_{i,c_i}$ and the selector openings of cell $(i,c_i)$. All unused fields are padded with zeros. The ordinary record is $D_0=\mathcal D(1,1,1)$, and the mode is supplied separately. This choice of private data follows~\cite[Remark~7.18]{DSS26} and omits both $z$ and the front ends. Excluding parameters, indices and padding, the record occupies
\[
                 (3Md+6M^2D+2MdD)\ell+3M
\]
bits. The three matrices include the hash matrix, and the $6M$ selectors include $2M$ for the hash. The decoder retains openings for only $2M$ selectors.

\subsection{Decoding arbitrary replies in both bases}

We use the procedures of Datta, Shmueli and Solomon~\cite[Sections~7.7--7.9]{DSS26} up to their final Clifford gate. In this convention, mode zero predicts a $Z$ measurement and mode one predicts an $X$ measurement. For $d\ge2^{17}$, both types of bounded registers use widths $L=d^{11}$ and $U=d^{16}$ and cutoff $T=d^{24}$. Write $[V]_0=\{0,\ldots,V-1\}$. Let $w$ consist of a bit $\alpha$ and residue vectors $s_i',r_{ij},e_i$ of lengths $d,D,M$, respectively. Define
\[
 F_i(w)=A_i s_i'+B_{i1}r_{i1}+B_{i2}r_{i2}+e_i+\alpha\Delta,\qquad
 F=(F_1,F_2).
\]
The map $F$ is additive, with addition modulo two in the shared bit because $2\Delta=0$.

A trial begins with a uniform superposition over $w$ in which the $r,e$ entries range over $[L]_0$ and all other inputs are unrestricted. After measuring $y=Fw$, the prover prepares $D$ independent uniform mask registers $v_k$ of the same form with width $U$. It coherently computes
\[
        P_k=Fv_k,\qquad c=\mathcal H(P),\qquad w'_k=v_k+c_kw
\]
using the public hash $\mathcal H$. The prover erases the masks by computing $w'_k-c_kw$, uncomputes $c$ and measures $P,w'$. It can now erase each $e_i$ using $y_i$ and the remaining inputs. Finally, it measures $s_i',r_{ij}$ in the Fourier basis with character $\exp(2\pi i h^\T v/q)$, records the negatives of the frequency labels as $z_i',t_{ij}$ and retains the qubit $\alpha$. The classical record of the trial is $(y,P,w',z',t)$. Both decoders reconstruct the four matrices $B_{ij}$ publicly from the cache.

\hd{Mode zero}
The decoder recomputes $c=\mathcal H(P)$, checks $Fw'_k=P_k+c_ky$ for every $k$ and verifies that each $r,e$ entry of the responses lies in $[2U]_0$. If a check fails, the decoder returns zero. Otherwise it rounds $a_r^\T y_r$. No opening is needed.

To prove that the decoder can switch rows, suppose all four cells validly encode zero. For any passing response, its projections in the two rows are both within
\[
              B_Z=4MDE_*U+2MU<q/8
\]
of the same bit center by the response bounds and~\cite[Lemma~7.1]{DSS26}. Define $g_k(P)=0$ precisely when the projections of the two components of $P_k$ are both strictly within $q/8$ of a common center. The programmed hash of~\cite[Lemma~7.10]{DSS26} satisfies $\mathcal H(P)\ne g(P)$ simultaneously for all $P$.

Suppose that the two projections of $y$ round differently. If $c_k=0$, the response equation immediately gives $g_k(P)=0$. If $c_k=1$ and $g_k(P)=0$, the projections of $P_k+y$ are near one common center, and those of $P_k$ are near another. Subtraction puts both projections of $y$ strictly within $q/4$ of the same center, contradicting the assumption. We would therefore have $c=g(P)$, contrary to the property of the programmed hash. Thus the two choices of row agree even on dishonest replies~\cite[Lemma~7.12]{DSS26}.

\hd{Mode one}
This decoder ignores $y,P,w'$. In each row it seeks a vector $h_i\in\mathbb Z_q^M$ satisfying
\[
 \|h_i\|_\infty\le T,\qquad A_i^\T h_i=z_i',\qquad
 \|t_{ij}-B_{ij}^\T h_i\|_\infty\le T\quad(j=1,2),
\]
where the norms use centered residues. The decoder reconstructs the opening of cell $(i,j)$ for $j=c_i$. If this cell validly encodes one, every solution satisfies
\[
 \|t_{ij}-R_{ij}^\T z_i'-G^\T h_i\|_\infty
        \le T+ME_*T<q/4
\]
by~\cite[Lemma~7.1]{DSS26}. This inequality determines each coordinate of $h_i$ one bit at a time, starting at the least significant bit. Given the low $a$ bits as an integer $u$, the decoder subtracts $2^{\ell-1-a}u$ from the corresponding entry of block $\ell-1-a$ of $t_{ij}-R_{ij}^\T z_i'$, numbering blocks from zero. Higher bits vanish modulo $q$, so rounding gives the next bit.

The decoder checks the resulting candidate against all the constraints, including the residual in the other column. If either row fails it returns zero. Otherwise it returns $(h_{1,M}+h_{2,M})\bmod 2$. Whenever the selected encoding is valid, each row has at most one solution regardless of the other matrix. Consequently, two valid choices either recover the same solution or both fail~\cite[Lemma~7.13]{DSS26}.

\hd{Repetition and defaults}
The prover performs an odd number $n_{\rm rep}$ of independent trials at the same key and address. It applies a controlled $X$ from each later qubit to the first, measures the controls in the $X$ basis with results $\beta_j$ and sets $\beta_1=0$. It returns the first qubit and the ordered trial records followed by $\beta_2,\ldots,\beta_{n_{\rm rep}}$. Given individual decoded bits $e_j$, the decoder returns their parity in mode zero and the majority of $e_j\oplus\beta_j$ in mode one.

A reply of incorrect total length gives zero. An invalid trial contributes a zero bit to the combination, and the decoder checks ranges only in the mode that uses the field. For restricted access, it returns zero outside the permitted set. The same computations apply to arbitrary cache columns and intermediate public matrices. The resulting circuits are total and have size polynomial in $d,n_{\rm rep}$ independently of the address length and layout~\cite[Lemma~7.17]{DSS26}.

At every supported key and address, the zero-mode trial prediction is exact and the one-mode trial error is at most $1/4$ by~\cite[Lemma~7.14]{DSS26}. In mode zero the retained bit is the parity. In mode one, pulling the $X$ measurements back through the controlled gates gives hypothetical initial outcomes $o_j$ with $\beta_j=o_j\oplus o_1$. Thus the majority errs only if at least half of the independent predictions err. Hoeffding's inequality gives error at most $\exp(-n_{\rm rep}/8)$, as in~\cite[Lemma~7.15]{DSS26}. We omit the final Clifford of that construction. This prediction error equals the mean infidelity in Definition~\ref{def:prep}.

\subsection{Generating the compact record during the comparison}

\begin{lemma}[Availability of the compact record]\label{lem:local}
Fix two padded descriptions that agree on a set of permitted addresses. Fix efficient circuits for membership and for the common mode on this set, and fix any auxiliary data independently of the fresh setup coins. There is a sequence of comparisons between the two setups with total computational loss $\xi$ as in~\cite[Lemma~7.16]{DSS26} and at most eight decoder switches. At each computational step the reduction can supply the entire active compact record to a program generator. At each decoder switch both records are available with the same public data, and their outputs agree on all replies at every permitted address in the common mode.
\end{lemma}
\begin{proof}
We follow the comparison of Datta, Shmueli and Solomon~\cite[Lemma~7.16]{DSS26}, using the reduced records described above. We change one cell $(i,j)$ at a time. During its replacement we use $D_*=\mathcal D(3-i,c_1,c_2)$ with $c_i=3-j$ and $c_{3-i}=1$. This record omits the projection of row $i$ and all private data of the cell under consideration. For each cell we start with the ordinary hash, the record $D_0$ and the old description in that cell.

For an encryption of $m$ plaintext bits let
\[
       \Gamma(m)=2^{-2d}+2mD\big(2^{-d^\gamma}+\nu_{\rm G}\big).
\]
This is the bound of~\cite[Lemma~7.2]{DSS26}. Replacing the public matrix that satisfies the hidden row relation by a uniform matrix and then restoring the relation costs $2\cdot 2^{-2d-1}$. With a uniform matrix, each direction of the comparison replaces $mD$ columns at cost $2^{-d^\gamma}+\nu_{\rm G}$ per column. In the table, equality refers to the decoded bits in the permitted mode.
\begin{center}\small
\begin{tabularx}{\linewidth}{@{}cXlc@{}}
\toprule
Step & Change & Record after & Cost\\
\midrule
1 & Program the public hash. & $D_0$ & $\Gamma(2M)$\\
2 & Switch to the record omitting cell $(i,j)$. & $D_*$ & equality\\
3 & Restore the ordinary hash. & $D_*$ & $\Gamma(2M)$\\
4 & Encrypt zeros in the cell's terminal selectors. & $D_*$ & $\Gamma(M)$\\
5 & Replace its encrypted front program. & $D_*$ & $\epsilon_{\rm front}$\\
6 & Encrypt its new front secret in its selectors. & $D_*$ & $\Gamma(M)$\\
7 & Program the public hash. & $D_*$ & $\Gamma(2M)$\\
8 & Restore the canonical decoder choices. & $D_0$ & equality\\
9 & Restore the ordinary hash. & $D_0$ & $\Gamma(2M)$\\
\bottomrule
\end{tabularx}
\end{center}

\paragraph{Computational comparisons.}
In steps 1, 3, 7 and 9, the reduction knows both projections and all cell data. Programming and restoring the hash amounts to switching between encryptions of zeros and encryptions of the two $M$-bit projections under an independent matrix~\cite[Lemma~7.10]{DSS26}. The only hash fields in the record are public, so the reduction does not need the secret corresponding to that matrix.

In steps 4 and 6, the reduction receives the public matrix of row $i$ and the challenged selectors. It generates the sibling's selectors under that matrix with independent openings of its own. It knows the other row projection, both required front secrets and all required openings. In step 5, neither the record nor the terminal plaintexts contain the challenged front secret. The reduction receives the public front end and simulates every other field. Thus the reductions of~\cite[Lemmas~7.2, 7.9 and 7.16]{DSS26} can supply the active record to a circuit generating new keys without the missing projection or an opening for the challenged cell.

\paragraph{Decoder switches.}
In steps 2 and 8 all four cells encode the common bit at every permitted address. With the programmed hash, the two records give the same answer on every reply in that mode, including failed checks and defaults~\cite[Lemmas~7.12 and 7.13]{DSS26}. The equality holds separately in every trial and hence survives the deterministic combination of the trials. A joint sampler can form both records using the same coins. The records themselves may differ, so a later program containing one of them may have a different encryption distribution when the decoder changes. Section~\ref{sec:replay} accounts for those changes separately.

\paragraph{Total loss.}
For step 5 we first replace the encrypted links between successive levels by encryptions of zeros, working backwards. At each level the reduction knows the preceding projection. The current projection is unused because the next link or the terminal selectors already encrypt zeros. The reduction can now change the encrypted description at level zero and restore the links in forward order. This gives $\epsilon_{\rm front}=2(h_0-1)\Gamma(M)+\Gamma(p_0)$ by~\cite[Lemma~7.9]{DSS26}. The two replacements of terminal selectors add $2\Gamma(M)$ per cell. Summing over the four cells yields
\[
             \xi=4\big(4\Gamma(2M)+2h_0\Gamma(M)+\Gamma(p_0)\big).
\]
For a family of padded layouts we take the maximum of this expression over the layouts. Each reduction includes the program generator and the entire test in its circuit size. The four cells require two decoder switches each, for a total of eight.
\end{proof}

\begin{theorem}[Direct instantiation]\label{thm:direct}
Suppose that the decision LWE assumption in~\cite[Assumption~3.6]{DSS26} holds. Then the four-cell preparation and puncturable function of Datta, Shmueli and Solomon satisfy Definitions~\ref{def:prep} and~\ref{def:tape} with $d_{\rm sw}=8$. They therefore yield the conclusion of Theorem~\ref{thm:main}.
\end{theorem}
\begin{proof}
Lemma~\ref{lem:local} gives the comparisons. The local lengths are polynomial in the cryptographic dimension and repetition count by \cite[Lemma~7.17]{DSS26}. For precision $p$, take an odd $n_{\rm rep}\ge8(p+1)$ so that the ideal error is at most $e^{-(p+1)}\le2^{-p-1}$. Allocate trace distance $2^{-p-1}$ in total to finite gate synthesis in this preparation. The probability of the disagreement event changes by at most this trace distance. Thus $\nu\le2^{-p}$. This budget can be implemented by dividing it among the elementary rotations as in Section~\ref{sec:graph-protocol} and the synthesis argument following Lemma~\ref{lem:pred}.

For the puncturable tapes we use the binary tree of~\cite[Constructions~5.1 and~5.2]{DSS26} with independent setup coins. Puncturing retains the target label and the sibling seeds along its path. At any other label, the first differing bit identifies the sibling from which evaluation resumes, giving exact evaluation there.

We check that the parameters suffice even after the factor $9^H$ in the comparison of later keys. Choose a polynomially bounded integer $U_*$ dominating $p$, $\lambda$, $H$, $k$, $E'$, $S$, $n_{\rm rep}$, the public logical lengths and the tape length. Fix an integer $a_*>1/\gamma$ and use the smallest power of two at least $\max\{2^{17},U_*^{a_*}\}$ for both dimensions with independent coins. Let $I_*$ bound the number of generator iterations needed to produce either a pair of child seeds or one full tape. For labels of length $b$, Datta, Shmueli and Solomon~\cite[Lemma~5.3]{DSS26} obtain
\[
 \xi_{\rm p}\le (2b+1)I_*
 \big(2^{-2d-1}+\nu_{\rm G}+2^{-d^\gamma}\big).
\]
Here $I_*$ is polynomial in $d$ and the tape length, and $\nu_{\rm G}=2^{-\Omega(d)}$ by \cite[Lemma~3.8]{DSS26}. The excess of $d^\gamma$ over any fixed multiple of $U_*$ eventually dominates all logarithms of fixed polynomial prefactors. In particular it covers $H\log_2 9$ and both required precision exponents. Each individual test, with advice and all coherent oracle simulations, has polynomial size for each polynomial-size adversary, hence fits $2^{d^\gamma}$ eventually.

Thus both $\xi$ and $\xi_{\rm p}$ are at most $2^{-p}$ for all sufficiently large $\lambda$. Theorem~\ref{thm:compiler} applies.
\end{proof}

\clearpage
\part{Amplification and lower bounds}
\nextsec{Completeness with independent witness copies}\label{sec:copies}

So far we have used one copy of the witness. We now consider a prover who is given $k$ independent copies of a state $\sigma$ and wants to minimize the probability of rejection. We use the single-copy theorem once, on a verifier that takes all $k$ registers as its witness. There are two advantages to this order of operations. We pay the additive error of classical verification only once, and we can analyze soundness on an arbitrary joint state of the registers.

Fix a statement and write $A$ for the acceptance operator of the original quantum verifier. Let $0\le s<c\le1$ have inverse-polynomial separation, and put $p=\tr(A\sigma)$. Throughout Part~IV, $k$ denotes the number of copies. We use the functions
\[
 q_s(p)=\min\left\{1,\frac{1-p}{1-s}\right\},
      \qquad F_k(p,s)=1-q_s(p)^k .
\]
The quantity $q_s(p)$ bounds the mass that a state of acceptance $p$ can assign to eigenvalues at most $s$. A filter with a finite query budget needs a small interval above $s$ in which it can behave arbitrarily. We choose the width of this interval so that the effect on the rejection probability is small even after taking the $k$-th power.

\begin{theorem}[One proof from $k$ copies]\label{thm:kc}
Assume the conclusion of Theorem~\ref{thm:main}. Let $k\ge1$ be a polynomially bounded, efficiently computable integer, and let $0<\delta\le1$ be efficiently specified with $1/\delta$ polynomially bounded. There is a reusable protocol with the soundness guarantee of Theorem~\ref{thm:main} in which the prover, given $\sigma^{\otimes k}$, sends one classical proof. For every key pair in the support of setup and all sufficiently large $\lambda$, the honest rejection probability is at most
\[
                 (1+\delta)\,q_s(p)^k + 2^{-\lambda}.
\]
The prover needs neither the value of $p$ nor a description of $\sigma$.
\end{theorem}

\begin{proof}
Let $g=\min\{(c-s)/2,(1-s)\delta/(2k)\}$ and $t=s+g$. By Lemma~\ref{lem:filter}, we can implement an in-place test with acceptance operator $D=f(A)$ satisfying
\[
  a\le s\ \Longrightarrow\ f(a)\le\frac{1}{10k},
  \qquad
  a\ge t\ \Longrightarrow\ f(a)\ge 1-\frac{1}{10k}\ge\frac9{10}.
\]
We apply the test to each register using disjoint work and decision qubits. We compute the disjunction of the decision bits into a fresh output qubit, retaining all work registers. The resulting quantum verifier uses $O(k\log(2k)/g)$ calls to the original circuit and its inverse.

\paragraph{The acceptance operator of the enlarged verifier.}
The verifier rejects exactly when all $k$ tests reject. Since the tests act on disjoint registers, its acceptance operator is
\[
                    B=I-(I-D)^{\otimes k}.
\]
This identity holds on the full tensor product space. In particular, it applies when the input registers are entangled. On a tensor product of eigenspaces of $A$ with eigenvalues $a_1,\ldots,a_k$, the eigenvalue of $B$ is
\[
                  1-\prod_{i=1}^k(1-f(a_i)).
\]
On a NO instance this expression is at most $\sum_i f(a_i)\le1/10$, so $B\preceq I/10$. If at least one $a_i$ is at least $t$, the expression is at least $9/10$. Such an eigenspace exists on every YES instance since $t<c$. Writing $L_t=\id_{[0,t)}(A)$, we obtain
\[
                 \id_{[1/2,1]}(B)\succeq I-L_t^{\otimes k}.
\]

\paragraph{A single application of the verification protocol.}
We apply Theorem~\ref{thm:main} to this circuit with soundness threshold $1/10$, completeness threshold $9/10$ and cutoff $1/2$. For any joint input $\Sigma$ the resulting rejection probability is at most
\begin{equation}\label{eq:joint-rejection}
                  \tr(\Sigma L_t^{\otimes k})+2^{-\lambda}.
\end{equation}
Here $B$ is the acceptance operator of the ideal finite phase estimation circuits. When applying Section~\ref{sec:history}, we compile the entire amplified circuit, including the filters and their inverses, within the stated operator norm error. This order allows us to use the spectral projection of the ideal operator $B$ directly. We need no perturbation bound for spectral projections near the cutoff.

\paragraph{The role of independence.}
It remains to evaluate~\eqref{eq:joint-rejection} on $\Sigma=\sigma^{\otimes k}$. This is the only step that uses independence. Put $u=\tr(\sigma L_t)$. Then $\tr(\Sigma L_t^{\otimes k})=u^k$. Since the eigenvalues on the range of $L_t$ are at most $t$ and all eigenvalues are at most one, we have $p\le tu+1-u$. For $p\ge s$ it follows that
\[
 u^k\le\left(\frac{1-p}{1-t}\right)^k
       =q_s(p)^k\left(1-\frac{g}{1-s}\right)^{-k}
       \le (1+\delta)q_s(p)^k .
\]
For the last step, Bernoulli's inequality gives
\[
       \left(1-\frac{g}{1-s}\right)^k
       \ge\left(1-\frac{\delta}{2k}\right)^k
       \ge 1-\frac{\delta}{2}
       \ge\frac{1}{1+\delta},
\]
where the final inequality uses $0<\delta\le1$. For $p<s$ the bound follows from $q_s(p)=1$. Substitution in~\eqref{eq:joint-rejection} completes the proof.
\end{proof}

The following corollary expresses the result entirely in terms of the original acceptance probability $p$, the original soundness bound $s$ and the number of copies. The additive form is useful for comparing protocols at fixed witness quality. The multiplicative estimate of Theorem~\ref{thm:kc} gives a stronger guarantee when the witness or the number of copies already makes the rejection probability small.

\begin{corollary}[Completeness and soundness in terms of the original verifier]\label{cor:original-parameters}
Under either LWE assumption in Corollary~\ref{cor:mainlwe}, fix an efficiently specified polynomially bounded integer $k\ge1$ and a positive integer $d$ independent of $\lambda$. Put $\epsilon=\lambda^{-d}$. There is a reusable protocol with the following guarantees for all sufficiently large $\lambda$.
\begin{enumerate}
\item Suppose the original quantum verifier accepts the supplied witness on a YES instance with probability $p\ge s$. For every key pair in the support of setup, our honest prover uses $k$ independent copies of this witness to convince the classical verifier with probability at least
\[
           1-\left(\frac{1-p}{1-s}\right)^k-\epsilon .
\]
For $k=1$ this is $(p-s)/(1-s)-\epsilon$. If $1-p$ is negligible, our honest prover succeeds with overwhelming probability using just one copy.
\item On NO instances the original verifier accepts every witness with probability at most $s$. In the classical protocol, the probability that any given polynomial-size quantum adversary wins the game of Definition~\ref{def:nicv} is at most $2^{-\lambda}$ for all sufficiently large $\lambda$, even with coherent verification queries.
\end{enumerate}
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:kc} with $\delta=\epsilon/2$. The excess over $q_s(p)^k$ in the rejection bound is at most $\delta q_s(p)^k+2^{-\lambda}\le\epsilon$ for all sufficiently large $\lambda$. With one copy the stronger estimate gives
\[
       \Pr[\text{honest rejection}]\le
         (1+\epsilon/2)\frac{1-p}{1-s}+2^{-\lambda}.
\]
Since $1-s\ge c-s$ is at least inverse polynomial, this is negligible whenever $1-p$ is negligible. Soundness follows from the soundness statement of Theorem~\ref{thm:kc} for the enlarged circuit, without any restriction on the adversary's input state.
\end{proof}

\paragraph{Examples at $s=1/3$.}
If $p=1-\eta$, one copy gives rejection probability at most $\tfrac32(1+\epsilon/2)\eta+2^{-\lambda}$. In particular, for negligible $\eta$ the prover needs only one copy. If instead the only promise is $p\ge2/3$, the acceptance probability is at least $1-2^{-k}-\epsilon$. For one, two and three independent copies this gives $1/2-\epsilon$, $3/4-\epsilon$ and $7/8-\epsilon$, respectively. In every case the prover sends one message and the computational soundness bound remains $2^{-\lambda}$.

\paragraph{Dependence on the accuracy.}
In the proof above the filter uses a gap $g=\min\{(c-s)/2,(1-s)\epsilon/(4k)\}$. Its query complexity is polynomial in $1/\epsilon$ for fixed polynomial bounds on $k$ and $1/(c-s)$. Thus increasing $d$ changes the circuit that the protocol verifies. The dependence on precision is inherent for black-box amplification in the sense of Corollary~\ref{cor:queries}.\par

\nextsec{A lower bound for black-box amplification}\label{sec:converse}

The bound in Theorem~\ref{thm:kc} comes from the event that every input register lies below the spectral cutoff. We show that a black-box amplifier cannot in general recover the missing acceptance probability from this part of the state. The proof uses two facts. First, the amplifier cannot reliably find a single accepting direction hidden among exponentially many possibilities. Second, a suitable choice of relative phase prevents the amplifier from relying on interference between the hidden direction and its orthogonal complement.

\begin{definition}[Black-box amplifier]\label{def:black}
An amplifier receives $k\ge1$ registers of $n\ge1$ qubits each in state $\sigma^{\otimes k}$, together with oracle access to a verifier unitary and its inverse, and outputs one bit. It receives no classical description of the state or the verifier. The public parameters may specify $n$, $k$, the oracle interface, the promise thresholds and the target errors. All advice and initial auxiliary registers are independent of the oracle and the supplied state.

We count a controlled choice among a forward query, an inverse query and the identity as one query. We write $T$ for the maximum number of queries. A soundness error bound $\nu$ means that for every oracle whose maximum acceptance probability is at most $s$, the amplifier accepts with probability at most $\nu$ on every supplied input.
\end{definition}

The oracles include arbitrary real rotations of one qubit controlled by a computational basis string. In particular, we can vary the rotation angle continuously in the interpolation argument of Section~\ref{sec:query}. We may purify an adaptive algorithm by retaining its branch labels, routing the active query to a common register and padding shorter branches with identity queries. For the rotation family each controlled call is then a direct sum of rotations, their inverses and identity blocks. The lower bound will use soundness only on $\ket{0^n}^{\otimes k}$.

These oracle calls are queries to a quantum circuit during amplification. The coherent verification queries in Definition~\ref{def:nicv} instead evaluate the classical decision rule under a secret key. The lower bounds in this part are independent of any cryptographic assumption.

\subsection{A verifier with a hidden accepting direction}

For $0\le t<1$, put $\theta(t)=\arcsin\sqrt t$ and let
\[
 R_\theta=\begin{pmatrix}\cos\theta&-\sin\theta\\
                  \sin\theta&\cos\theta\end{pmatrix}.
\]
The verifier $V_t$ leaves the witness unchanged and applies $R_{\theta(t)}$ to a decision qubit initialized to zero. It accepts every witness with probability $t$. For $z\ne0^n$, define $V_{t,z}$ by replacing this rotation with $R_{\pi/2}$ on the basis vector $\ket z$. Its acceptance operator is
\[
               t I+(1-t)\ket z\!\langle z|.
\]
In particular, $V_{t,z}$ is a YES verifier for every $t$.

\begin{lemma}[A single marked direction]\label{lem:mark}
Suppose that on $\ket{0^n}^{\otimes k}$ an amplifier with access to $V_t$ accepts with probability at most $\nu_t$. There exists a string $z\ne 0^n$ such that on the same input, with access to $V_{t,z}$, its acceptance probability is at most
\[
                 \left(\sqrt{\nu_t}+\frac{2T}{\sqrt{2^n-1}}\right)^2.
\]
The estimate holds for every $t\in[0,1)$, including values above the soundness threshold.
\end{lemma}
\begin{proof}
We use the quantum search hybrid of Bennett, Bernstein, Brassard and Vazirani~\cite{BBBV97}. In the purified computation with $V_t$, let $\phi_i$ denote the state just before query $i$. Write $P_{i,z}$ for the projection onto $z$ in the witness portion of the query register. The two oracle calls agree on the orthogonal complement of this subspace, including for inverse and controlled calls. Since the difference of two unitaries has norm at most two, replacing the call changes the state by at most $2\norm{P_{i,z}\phi_i}$.

Replace the calls in reverse order. Then both computations in the $i$-th comparison have state $\phi_i$ at the time of the replacement and use the same unitaries thereafter. The distance between the final vectors is at most $2\sum_i\norm{P_{i,z}\phi_i}$. Its average over $z\ne0^n$ is at most
\[
    2\sum_{i=1}^T
       \left(\frac{1}{2^n-1}\sum_{z\ne0^n}\norm{P_{i,z}\phi_i}^2\right)^{1/2}
       \le \frac{2T}{\sqrt{2^n-1}},
\]
by Cauchy--Schwarz and the orthogonality of the projections for a fixed $i$. Choose $z$ attaining at most this average. The accepting component of the original vector has norm at most $\sqrt{\nu_t}$. Projecting the modified vector onto acceptance and applying the triangle inequality gives the result.
\end{proof}

\subsection{Averaging the phase of the witness}

The preceding lemma bounds acceptance on an input orthogonal to the marked direction. To obtain a witness of arbitrary prescribed acceptance $p$, we add a component in that direction and vary its phase. The phase must be the same in all $k$ registers, since the amplifier is promised identical copies.

\begin{theorem}[Worst-case rejection for a supplied witness]\label{thm:mark}
Fix $p\in[s,1]$. For every black-box amplifier that uses $k$ copies and at most $T$ queries and has soundness error at most $\nu$, there exist a YES verifier and a pure witness $\ket{\psi}$ with original acceptance probability $p$ such that the amplifier rejects $\ket{\psi}^{\otimes k}$ with probability at least
\[
  q_s(p)^k\left[1-\left(\sqrt{\nu}+\frac{2T}{\sqrt{2^n-1}}\right)^2\right].
\]
For polynomial $T$ and negligible $\nu$, the worst-case acceptance probability is therefore at most $F_k(p,s)$ up to a negligible additive term.
\end{theorem}
\begin{proof}
Apply Lemma~\ref{lem:mark} with $t=s$ and $\nu_s=\nu$, and fix a string $z$ given by the lemma. Set $b=q_s(p)$. For each complex number $\omega$ of modulus one, consider the witness
\[
          \ket{\psi_\omega}=\sqrt b\ket{0^n}+\omega\sqrt{1-b}\ket z .
\]
The verifier $V_{s,z}$ accepts this witness with probability $bs+1-b=p$, independently of $\omega$.

Expand the tensor power as a polynomial in $\omega$,
\[
          \ket{\psi_\omega}^{\otimes k}=\sum_{j=0}^k\omega^j\ket{v_j}.
\]
The vector $\ket{v_j}$ collects the terms with exactly $j$ occurrences of $\ket z$. In particular, $\ket{v_0}=b^{k/2}\ket{0^n}^{\otimes k}$. Taking $\omega$ uniformly among the $(k+1)$-st roots of unity gives $\mathbb E[\omega^{i-j}]=\id_{i=j}$ for $0\le i,j\le k$. Hence
\begin{equation}\label{eq:phase-average}
    \mathbb E_\omega\big[(\ket{\psi_\omega}\!\langle\psi_\omega|)^{\otimes k}\big]
    =\sum_{j=0}^k\ket{v_j}\!\langle v_j|
    \succeq b^k(\ket{0^n}\!\langle0^n|)^{\otimes k}.
\end{equation}
For the fixed oracle $V_{s,z}$, the amplifier's rejection operator is positive semidefinite. Taking its trace against~\eqref{eq:phase-average} shows that the average rejection probability is at least $b^k$ times the rejection probability on $\ket{0^n}^{\otimes k}$. The latter is bounded below by Lemma~\ref{lem:mark}. At least one phase attains the average or more, as required.
\end{proof}

For this same verifier, $V_{s,z}$ accepts $\ket z$ with probability one. Theorem~\ref{thm:main} therefore gives exponentially small rejection for the proof generated from one copy of $\ket z$. The lower bound arises because the amplifier must also work on $\ket{\psi_\omega}$, which the original verifier accepts with probability $p$. At $s=1/3$ and $p=2/3$, half the squared norm of this second witness lies along $\ket{0^n}$. This accounts for the factor $2^{-k}$ in the rejection bound.\par

\nextsec{Exact copy counts and the cost of amplification}\label{sec:query}

Theorem~\ref{thm:mark} bounds the rejection probability from below by $q_s(p)^k$ times a factor slightly below one. At the standard thresholds and with $k=r$, this estimate is consistent with a rejection probability of exactly $2^{-r}$. For fixed $0<s<p<1$, we now prove that a polynomial-query amplifier with negligible soundness error must sometimes reject with probability strictly greater than $q_s(p)^k$. The size of this strict improvement determines the exact copy count.

\subsection{Acceptance just above the soundness threshold}

Let $\theta_0=\theta(s)=\arcsin\sqrt{s}$. Consider the computation of the amplifier on $\ket{0^n}^{\otimes k}$ when every oracle call uses the same unmarked rotation $R_\theta$ of Section~\ref{sec:converse}. For angles in $[0,\theta_0]$, the verifier is a NO verifier. We use the resulting bounds on the accepting amplitudes at several angles in this interval to control the amplitudes at a nearby angle above $\theta_0$.

\begin{lemma}[Extrapolation beyond the soundness threshold]\label{lem:extra}
Fix $0<s<1$. Suppose that an amplifier makes at most $T=T(n)$ queries and has negligible acceptance probability uniformly over all NO verifiers of each length. Let $a=a(n)>0$ tend to zero and satisfy $Ta=O(\log n)$. Then the amplifier accepts $\ket{0^n}^{\otimes k}$ with negligible probability when the oracle applies $R_{\theta_0+a}$ on every input. The conclusion also holds along any subsequence on which the stated bounds hold.
\end{lemma}

\begin{proof}
Let $v(\theta)$ be the projection onto acceptance of the final state of the purified computation. Throughout the proof we keep the input and advice fixed. Each oracle call is block diagonal with blocks $R_\theta$, $R_\theta^{-1}$ or the identity. Every derivative of each block has norm at most one. The interleaved unitaries and final projection are independent of $\theta$. Distributing $j$ derivatives among the $T$ calls by the product rule gives
\[
     \|v^{(j)}(\theta)\|
       \le \sum_{j_1+\cdots+j_T=j}\frac{j!}{j_1!\cdots j_T!}=T^j.
\]
If $T=0$, the vector is constant and the result follows directly.

Fix a constant $C>0$ to be chosen and put $m=\lceil C\log n\rceil$. We interpolate $v$ at $m$ equally spaced angles
\[
       \theta_i'=\theta_0-\frac{ia}{m}\quad(0\le i<m)
\]
and evaluate the interpolant at $\theta_*=\theta_0+a$. For large $n$ all the interpolation nodes lie in $[0,\theta_0]$, so the norms $\|v(\theta_i')\|$ are bounded by the square root of the uniform soundness error. The Lagrange coefficient of the $i$-th node at $\theta_*$ has absolute value
\[
 \prod_{\substack{0\le j<m\\j\ne i}}
       \frac{|\theta_*-\theta'_j|}{|\theta'_i-\theta'_j|}
 =\prod_{\substack{0\le j<m\\j\ne i}}\frac{m+j}{|i-j|}
 \le \frac{(2m)^{m-1}}{i!(m-1-i)!}.
\]
Consequently, the sum of the absolute coefficients is at most
\[
    \sum_{i=0}^{m-1}\frac{(2m)^{m-1}}{i!(m-1-i)!}
     =\frac{(4m)^{m-1}}{(m-1)!}\le(8e)^m .
\]
This factor is polynomial in $n$ for every fixed $C$. The interpolant at $\theta_*$ therefore has negligible norm.

It remains to control the error of interpolation. Let $w$ be the difference between $v(\theta_*)$ and the interpolant. If $w\ne0$, apply the scalar interpolation remainder formula to the real-valued function $\theta\mapsto\operatorname{Re}\langle w/\|w\|,v(\theta)\rangle$. The coefficients of interpolation are real, so the remainder for this function equals $\|w\|$. Using the derivative estimate and $|\theta_*-\theta_i'|\le2a$, we obtain
\[
                  \|w\|\le \frac{(2aT)^m}{m!}
                          \le \left(\frac{2eaT}{m}\right)^m .
\]
Choose $A$ with $aT\le A\log n$. For each desired $D>0$ we can fix $C$ sufficiently large that $(2eA/C)^{C\log n}\le n^{-D}$. The bound on the interpolant remains negligible for this choice of $C$. Since $D$ was arbitrary, $\|v(\theta_*)\|$ and hence the acceptance probability are negligible.
\end{proof}

\subsection{An exact criterion for the number of copies}

We use $n$ for the witness length. In the cryptographic construction we may increase the internal security parameter as a polynomial function of $n$ to meet a prescribed error. The exponent $r$ in the target $2^{-r}$ need not equal $n$.

\begin{theorem}[Exact criterion]\label{thm:criterion}
Fix efficiently computable constants $0<s<c<1$ and set $q=(1-c)/(1-s)$. Let $r=r(n)$ and $k=k(n)$ be polynomially bounded, efficiently computable positive integers.

There exists a polynomial-query black-box amplifier with negligible soundness error that, for all sufficiently large $n$, rejects with probability at most $2^{-r}$ on $k$ copies of every pure witness that the original verifier accepts with probability at least $c$ on a YES instance if and only if there is a polynomial $P$ with $P(n)\ge2$ such that, for all sufficiently large $n$,
\begin{equation}\label{eq:slack}
                  q^k\le 2^{-r}\big(1-1/P(n)\big).
\end{equation}
Whenever~\eqref{eq:slack} holds, the same guarantee applies to independent copies of a mixed witness. Under Assumption~\ref{ass:weak}, the reusable classical protocol also achieves this guarantee with a single proof.
\end{theorem}

\begin{proof}
We first show that the relative margin in~\eqref{eq:slack} suffices and then prove that the query bound forces such a margin.

\paragraph{Sufficiency.}
We may increase $P$ to a polynomial with nonnegative integer coefficients, since this only weakens the condition. Set $\eta=1/P(n)$ and choose $\delta=\eta/2$ in Theorem~\ref{thm:kc}. Take the internal security parameter to be at least $n+r+\lceil\log_2(2P(n))\rceil$. The additive error is then at most $2^{-r}\eta/2$. For every $p\ge c$, we have $q_s(p)\le q$, so the rejection probability is at most
\[
          2^{-r}\big((1+\eta/2)(1-\eta)+\eta/2\big)\le 2^{-r}.
\]
This proves the claim for the reusable protocol.

For the quantum amplifier alone, use the same cutoff as in Theorem~\ref{thm:kc}. Apply the independent filters and accept if any filter accepts. By the median procedure in Section~\ref{sec:history}, we can reduce the error of each filter to at most $2^{-n-r}\eta/(2k)$ with polynomially many queries. On a NO instance the acceptance operator has norm at most $2^{-n-r}\eta/2$ by the union bound on the commuting effects. On every joint eigenspace for which at least one eigenvalue reaches the cutoff, the probability of rejection is at most the error of that filter. The mass of the remaining eigenspaces is bounded by $(1+\eta/2)q^k$ as in Theorem~\ref{thm:kc}. These bounds give the same target for the amplifier.

\paragraph{Necessity.}
Let $T=T(n)$ be the query bound of an amplifier with the stated guarantee. Set
\[
                a=\frac{1}{100n(T+1)},\qquad t=\sin^2(\theta_0+a).
\]
Since the derivative of $\sin^2\theta$ at $\theta_0$ is positive, for some constant $\kappa>0$ and all sufficiently large $n$ we have $s<t<c$ and $t-s\ge\kappa a$. Lemma~\ref{lem:extra} applies because $aT\le1/(100n)$. Thus on $\ket{0^n}^{\otimes k}$ the amplifier still accepts with negligible probability when the verifier is $V_t$. Lemma~\ref{lem:mark} gives a choice of $z$ for which the same holds with $V_{t,z}$, since $T$ is polynomial. Let $\nu'$ be this last acceptance probability.

In~\eqref{eq:phase-average} take $b=(1-c)/(1-t)$. Each witness in the average has original acceptance probability exactly $c$ under $V_{t,z}$. For at least one phase the amplifier therefore rejects with probability at least
\[
   b^k(1-\nu')=
      q^k\left(1-\frac{t-s}{1-s}\right)^{-k}(1-\nu')
          \ \ge\ q^k(1+\kappa a)(1-\nu').
\]
The shift $a$ is at least inverse polynomial, whereas $\nu'$ is negligible. Hence the multiplier of $q^k$ is at least $1+\kappa a/2$ for all sufficiently large $n$. The assumed upper bound $2^{-r}$ now implies
\[
                  q^k\le\frac{2^{-r}}{1+\kappa a/2}
                       \le 2^{-r}(1-\kappa a/4),
\]
using $1/(1+x)\le1-x/2$ for $0\le x\le1$. Taking $P$ to be a polynomial upper bound on $4/(\kappa a)$ proves~\eqref{eq:slack}.
\end{proof}

\paragraph{Rounding the copy count.}
Put $z=r/\log_2(1/q)$. The condition $q^k<2^{-r}$ is equivalent to $k>z$, so the first possible integer is $\lfloor z\rfloor+1$. If this integer exceeds $z$ by at least an inverse polynomial, it satisfies~\eqref{eq:slack}. Indeed, $1-q^x\ge(1-q)x$ for $0\le x\le1$ by concavity. One further copy always gives a constant relative margin. At the standard thresholds $z=r$ is an integer and the first admissible count is exactly $r+1$. We next show that the same rule of taking the first integer strictly above $z$ works whenever $q$ is algebraic.

\begin{corollary}[Exact copy count]\label{cor:exact-algebraic-copies}
Let $0<s<c<1$ be fixed efficiently computable constants such that
$u=(1-c)/(1-s)$ is algebraic. In particular, $s$ and $c$ may be any
fixed rational thresholds. Let $n$ be the witness length, and let
$r=r(n)\ge 1$ be an efficiently computable, polynomially bounded integer.
Put
\[
       k_{\min}(r;c,s)=
       \left\lfloor\frac{r}{\log_2((1-s)/(1-c))}\right\rfloor+1 .
\]
For all sufficiently large $n$, this many independent copies suffice to
achieve rejection probability at most $2^{-r}$ on every supplied state
accepted with probability at least $c$ on a YES instance. This holds
both for polynomial-query black-box amplification with negligible soundness
error and, under the hypothesis of Theorem~\ref{thm:main}, for the
reusable non-interactive protocol with one classical proof.

Conversely, any polynomial-query black-box amplifier with negligible soundness error that meets this target for all pure witnesses that the original verifier accepts with probability at least $c$ must use at least $k_{\min}(r;c,s)$ copies for all sufficiently large $n$.
In particular, for $s=1/3$ and $c=2/3$ the exact black-box count is $r+1$.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:criterion}, a polynomially bounded, efficiently specified copy count
$k$ suffices in both settings if, for some polynomial $P(n)\ge 2$,
\[
                 2^r u^k \le 1-1/P(n)
\]
for all sufficiently large $n$. This condition is necessary in the
black-box model. We show that the strict inequality $2^r u^k<1$ already
implies the required margin.

Apply the lower bound for products of fixed algebraic numbers with integer
exponents, a consequence of Baker's theorem~\cite[Corollary~1.6]{Evertse},
to $2,u$ and $r,k$. For a constant $C$ depending only on $u$, whenever
$2^r u^k\ne 1$ we have
\[
               |1-2^r u^k|\ge(e\max\{r,k\})^{-C}.
\]
This is at least inverse polynomial in $n$. Hence the smallest admissible
integer is the first $k$ strictly larger than $r/\log_2(1/u)$, giving
the stated formula. It can be computed without rounding logarithms by
comparing $2^r u^k$ with one in the fixed number field $\mathbb Q(u)$
with its specified real embedding. There are only $O(r)$ candidate
integers to check and the coefficient bit lengths are polynomial in $r$.

For the standard thresholds $u=1/2$, so $k=r$ gives equality and $k=r+1$
gives $2^r u^k=1/2$. This case needs no number-theoretic estimate.
\end{proof}

\paragraph{Example.} For $s=1/3$, $c=2/3$ and $r=n=\lambda$, we can take $\delta=1/2$ in Theorem~\ref{thm:kc} and run it at internal security parameter $\lambda+2$. Its rejection bound is then
\[
                  \frac32\,2^{-(\lambda+1)}+2^{-\lambda-2}=2^{-\lambda}.
\]
With $k=\lambda$, the value of $q^k$ is exactly $2^{-\lambda}$. Theorem~\ref{thm:criterion} rules out this choice because equality leaves no margin in~\eqref{eq:slack}.

\paragraph{Negligible error.} If the goal is simply to make rejection negligible, the exact rounding of the copy count no longer matters. The following characterization applies even when $s=0$.

\begin{corollary}[Copies needed for negligible error]\label{cor:negligible-copies}
Let $n$ be the witness length and set $\lambda=n$. Fix constants $0\le s<c<1$ and an efficiently specified, polynomially bounded number of copies $k=k(n)\ge 1$.
\begin{enumerate}
\item If the original verifier rejects a supplied witness with negligible probability, one copy suffices for negligible rejection in our reusable protocol.
\item To guarantee negligible rejection on \emph{every} supplied witness accepted with probability at least $c$, the condition $k=\omega(\log n)$ suffices for our reusable protocol and is necessary and sufficient for polynomial-query black-box amplification with negligible soundness error.
\end{enumerate}
The claims for the reusable protocol assume the hypothesis of Theorem~\ref{thm:main}. Both use a single classical proof and retain negligible soundness error under key reuse.
\end{corollary}
\begin{proof}
Let $p$ be the probability that the original verifier accepts the supplied witness. For one copy, Theorem~\ref{thm:kc} with $\delta=1$ bounds rejection by $2(1-p)/(1-s)+2^{-n}$, which is negligible if $1-p$ is negligible. For $p\ge c$, put $q=(1-c)/(1-s)\in(0,1)$. The same theorem bounds rejection on $k$ independent copies by $2q^k+2^{-n}$. Since $q$ is a fixed constant less than one, $q^k=2^{-k\log_2(1/q)}$ is negligible whenever $k=\omega(\log n)$. A quantum amplifier with black-box access achieves the same bound by using the independent filters in the proof of Theorem~\ref{thm:kc} with error at most $2^{-n}/k$ per register, so that NO acceptance is at most $2^{-n}$.

Conversely, if $k$ is not superlogarithmic, then $k\le C\log_2 n$ for some constant $C$ along an infinite subsequence. Theorem~\ref{thm:mark} with $p=c$ gives a pure witness on which the amplifier rejects with probability at least
\[
          (1-\mathrm{negl}(n))q^k
          \ \ge\ \tfrac12 n^{-C\log_2(1/q)}
\]
for all sufficiently large $n$ on this subsequence. This rules out a negligible worst-case error.
\end{proof}

\subsection{The query complexity of single-copy amplification}

The same extrapolation argument determines the cost of approaching the limiting acceptance probability $F_1(p,s)$ with a single witness. Here the resource is the number of calls to the original quantum verifier and its inverse.

\begin{corollary}[Query complexity of one-copy amplification]\label{cor:queries}
Fix efficiently computable constants $0<s<p<1$. Let $T=T(n)$ be a polynomially bounded, efficiently specified query budget. Let $\epsilon=\epsilon(n)>0$ be efficiently specified, tend to zero and have polynomially bounded reciprocal. Consider black-box amplifiers using a single witness copy and at most $T$ queries. We require negligible soundness error. On a YES instance, whenever the original verifier accepts the supplied witness with probability at least $p$, we require the amplifier to accept with probability at least
\[
                    F_1(p,s)-\epsilon-\mathrm{negl}(n).
\]
Such an amplifier exists if and only if $T\epsilon=\omega(\log n)$.
\end{corollary}
\begin{proof}
Suppose first that $T\epsilon=\omega(\log n)$. Set $g=(1-s)\epsilon/2$. The in-place phase test of Section~\ref{sec:history}, with threshold $s+g/2$, distinguishes eigenvalues at most $s$ from those at least $s+g$ with constant error using at most $C_0/g$ queries per trial for a fixed constant $C_0$. As in the proof of Lemma~\ref{lem:filter}, we may use a dyadic lower bound within a constant factor of $g$, increasing $C_0$ if necessary. The largest odd number of trials at most $Tg/C_0$ is $\Theta(Tg)$ for all sufficiently large $n$. The median test therefore has error $\exp(-\Omega(Tg))$ on each of the two spectral intervals. This is negligible by hypothesis.

If the original verifier accepts the supplied witness with probability at least $p$, the spectral mass on eigenvalues at least $s+g$ is at least
\[
 \frac{p-s-g}{1-s-g}
   = F_1(p,s)-\frac{(1-p)g}{(1-s)(1-s-g)}
   \ge F_1(p,s)-\frac{g}{1-s}.
\]
The last inequality uses $s+g\le p$, which holds for all sufficiently large $n$. Since $g/(1-s)=\epsilon/2$, the median test meets the required completeness bound.

Conversely, suppose that $T\epsilon=O(\log n)$ along an infinite subsequence. Put $a=C\epsilon$, where $C$ is a sufficiently large constant depending only on $s$ and $p$, and set $t=\sin^2(\theta_0+a)$. On this subsequence, Lemma~\ref{lem:extra} gives negligible acceptance on $\ket{0^n}$ for the verifier $V_t$. By Lemma~\ref{lem:mark} we may choose $z$ so that acceptance on the same input is still negligible for $V_{t,z}$. Denote this probability by $\nu'$.

For all sufficiently large $n$ in the subsequence we have $s<t<p$. Applying~\eqref{eq:phase-average} with $k=1$ and $b=(1-p)/(1-t)$ gives a witness that the original verifier accepts with probability $p$ and that the amplifier rejects with probability at least $b(1-\nu')$. Since the derivative of $\sin^2\theta$ at $\theta_0$ is positive, choosing $C$ large enough gives
\[
               b-q_s(p)=\frac{(1-p)(t-s)}{(1-s)(1-t)}
                         \ge 2\epsilon .
\]
Thus the rejection probability exceeds $q_s(p)+\epsilon$ by at least $\epsilon-\nu'$. This contradicts the claimed guarantee, since $\epsilon$ is at least inverse polynomial along the subsequence.
\end{proof}

\subsection{An inverse-polynomial loss for every fixed number of copies}

For each fixed positive integer $d$, Corollary~\ref{cor:queries} allows a one-copy loss of $n^{-d}$ with $\lceil n^d(\log n)^2\rceil$ queries. We now fix the amplifier and exhibit a witness on which it falls short of $F_k(p,s)$. The bound holds at every sufficiently large witness length, even for pure witnesses.

\begin{corollary}[Loss for a fixed amplifier]\label{cor:loss}
Fix $0<s<p<1$ and put $q=(1-p)/(1-s)$. Consider any black-box amplifier with negligible soundness error that uses $k=k(n)\ge1$ copies and at most $T=T(n)$ queries, where both $k$ and $T$ are polynomially bounded. For every sufficiently large $n$, one can choose a YES verifier and a pure $n$-qubit witness such that the verifier accepts the witness with probability $p$ and the amplifier accepts the $k$ copies with probability at most
\[
            F_k(p,s)-q^k\sqrt{\frac{s}{1-s}}\,\frac{k}{n+T}.
\]
In particular, if $k=1$, $p=2/3$ and $s=1/3$, the acceptance probability on this witness is at most $1/2-1/(4(n+T))$.
\end{corollary}
\begin{proof}
Take $a=1/(n+T)$ and $t=\sin^2(\theta_0+a)$, where $\theta_0=\arcsin\sqrt{s}$. For all sufficiently large $n$ we have $s<t<p$. Since $Ta\le1$, Lemma~\ref{lem:extra} gives negligible acceptance on $\ket{0^n}^{\otimes k}$ for $V_t$. By Lemma~\ref{lem:mark}, we can choose $z$ so that the acceptance probability $\nu'$ on the same input remains negligible for $V_{t,z}$.

Put $b=(1-p)/(1-t)$. The verifier $V_{t,z}$ accepts each state $\sqrt b\ket{0^n}+\omega\sqrt{1-b}\ket z$ with probability $p$ for $|\omega|=1$. By~\eqref{eq:phase-average}, for some phase the amplifier rejects $k$ copies of this state with probability at least $b^k(1-\nu')$. Write $h=\sqrt{s/(1-s)}$. Expanding at $a=0$ gives
\[
        \frac{b}{q}=\frac{1-s}{1-t}
          =\frac{\cos^2\theta_0}{\cos^2(\theta_0+a)}
          =1+2ha+O(a^2).
\]
Thus $b/q\ge1+3ha/2$ for all sufficiently large $n$. Bernoulli's inequality yields
\[
 b^k(1-\nu')\ge q^k(1+3kha/2)(1-\nu')
                  \ge q^k(1+kha).
\]
The last step holds because $\nu'(1+3kha/2)$ is negligible and $kha/2$ is at least inverse polynomial. The claim follows since $F_k(p,s)=1-q^k$. For $p=2/3$ and $s=1/3$, the coefficient of $1/(n+T)$ in the one-copy bound is $qh=1/(2\sqrt2)>1/4$.
\end{proof}

For fixed $s$ and $p$ in this range, the loss is at least inverse polynomial when $k=O(\log n)$. When $k=\omega(\log n)$, the factor $q^k$ is negligible and our protocol achieves negligible rejection by Corollary~\ref{cor:negligible-copies}. If the original verifier already accepts the supplied state with overwhelming probability, Corollary~\ref{cor:original-parameters} gives negligible rejection with one copy.\par

\clearpage
\phantomsection
\addcontentsline{toc}{section}{References}
\begingroup
\interlinepenalty=10000

\endgroup

\fi

\bibliographystyle{alpha}
\end{document}